\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,array,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hmargin=1.15in,vmargin=1.11in]{geometry}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\normalfont\small\authors}{}{\PackageError{author}{The author block could not be set}{}}
\makeatother
\usepackage[hidelinks,bookmarksnumbered,linktocpage=true]{hyperref}
\hypersetup{pdftitle={Jantzen filtrations at critical parameters in type B},
  pdfauthor={Yifeng Zhang},
  pdfsubject={Unequal-parameter Hecke algebras and canonical bases},
  pdfkeywords={Jantzen filtration, Kazhdan-Lusztig cells, type B, Smith exponents}}
\allowdisplaybreaks[2]
\newcommand{\roomfor}[1]{\par
 \ifdim\pagetotal<\pagegoal
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip\relax
    \newpage
  \fi
 \fi}
\newcommand{\id}{\mathrm{id}}
\newcommand{\vv}[1]{\lvert #1\rangle}
\newcommand{\G}{\mathsf G}
\newcommand{\pow}[1]{\mathsf F_{#1}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\mathcal H}
\newcommand{\HHt}{\mathcal H^{\mathrm A}}
\newcommand{\RR}{\mathscr R}
\newcommand{\WW}{\mathfrak S}
\newcommand{\cc}{\mathfrak c}
\newcommand{\mm}{\mathfrak m}
\newcommand{\pr}{\mathfrak p}
\newcommand{\Dc}{\mathscr D}
\newcommand{\B}{\mathscr B}
\newcommand{\dA}{d^{\mathrm A}}
\newcommand{\ep}{\varepsilon}
\newcommand{\emp}{\varnothing}
\newcommand{\one}{\mathbf 1}
\newcommand{\tr}{\mathrm{tr}}
\newcommand{\ii}{\mathrm i}
\newcommand{\red}[1]{\overline{#1}}
\newcommand{\la}{\lambda}
\newcommand{\Dl}{\Delta}
\newcommand{\Ga}{\Gamma}
\newcommand{\onwall}{\mathrm{w}}
\newcommand{\grJ}{\operatorname{gr}_{J}}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Bip}{Bip}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Frac}{Frac}
\title[Jantzen filtrations at critical parameters]{Jantzen filtrations at critical parameters in type $B$}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}

\date{}
\subjclass[2020]{Primary 20C08, Secondary 05E10, 16G99, 17B67}
\keywords{Kazhdan--Lusztig cells, unequal parameters, Jantzen filtration, cellular forms, canonical bases, elementary divisors}
\begin{document}
\begin{abstract}
At an integral weight ratio in type $B$, a Kazhdan--Lusztig left cell
can contain several generic simple constituents.
Its character does not determine the relative scales of their
cellular forms, which affect the Jantzen filtration.
Under the stated cell and affine comparison hypotheses, we use
multiplication in the two-sided cell quotient to fix these scales,
compute the wall layers by canonical bases and give a sharp
localization criterion for comparing chamber pairings.
We compute labelled Jantzen sums from contact orders and, for
a fixed cell lattice with simple generic fibre at a complex wall point,
prove that rank six is minimal for equal contacts to allow different
layer multiplicities, with a nonsemisimple layer in our example.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

The Hecke algebra of the signed permutation group $W_n$ has a
weight $a$ for adjacent transpositions and a weight $b$ for a
change of sign.  Its Kazhdan--Lusztig (KL) basis partitions $W_n$
into cells \cite{KL,LusztigBook}.  For $a>0$ and $b\ge0$ the possible changes in
this partition occur at $b=ra$ with integral $0\le r<n$
\cite{BonnafeSemi,TangDomino,ZS}.  In an open chamber
$da<b<(d+1)a$, a left cell affords one generic simple module.
On a wall several such modules may occur in the same left cell.
What filtration on the entire cell recovers the correctly
normalized Jantzen filtrations of its constituents?

Bonnaf\'e and Iancu \cite{BI} described the asymptotic left cells
by bitableaux.  The two-sided description and parabolic restriction
were developed in \cite{BonnafeAsym,GeckRelative}.  The domino
insertion conjectures of Bonnaf\'e, Geck, Iancu and Lam \cite{BGIL}
relate the other chambers to tableaux of varying rank.
Pietraho \cite{PietrahoRelation,PietrahoConstruct,PietrahoModules}
related consecutive ranks and described the ordinary left-cell
characters under the cell hypotheses.  Bonnaf\'e's semicontinuity
conjectures \cite{BonnafeSemi} concern the passage from chambers to
walls.  We use Tang's positive-weight results \cite{TangP,TangDomino}
and the integral cell filtrations of \cite{ZS}.
The chamber order is compared with recursive induction in
\cite[Theorem~4.4]{ZOrder}.  At $b=a$, the incidence of the two
partitions into molecules, obtained by retaining bidirected edges,
is described in \cite[Theorem~11.5]{ZDomino}.
A related use of dominance ideals for a different based module is
the filtration of the Gelfand graphs of \cite{MZ} by insertion
shapes \cite[Theorems~4.8 and~5.12]{ZRows}.

The cellular structure of Graham and Lehrer \cite{GL} attaches a
form to a cell module by multiplication.  In type $A$ Geck
\cite{GeckMurphy} compared the KL and Murphy bases.
In the cyclotomic setting, Brundan and Kleshchev \cite{BK}
computed graded decomposition numbers, Hu and Mathas \cite{HM}
constructed a homogeneous cellular basis, and Bowman
\cite{Bowman} constructed integral graded cellular bases for
different charges.  For positive weights a
decomposition of the two-sided quotients after the bad primes
are inverted follows from Geck's cellular construction
\cite{GeckFiniteCellular,GeckLeading}.  In type $B$ only
the prime $2$ can intervene \cite[Proposition~22.14]{LusztigBook}.
Lusztig's symbols, the description of families in
\cite{GeckIancu} and the constructible characters in \cite{LM}
explain which labels can occur together.  We compare the
\emph{integral forms} on both sides of the wall, including the
wall of weight zero.  The filtration records orders of a contravariant form,
as in Jantzen's construction \cite[pp.~144--181]{Jantzen}.
Even for a simple generic constituent, multiplying the form
by a uniformizer moves all its layers up by one.
The character and the abstract lattice alone cannot detect this change.

For an open chamber Bonnaf\'e and Jacon (BJ) \cite[\S4]{BJ} specify
the cellular basis itself.  Their Conjecture~C \cite[\S4.5]{BJ} asks for the
successive quotients of its valuation filtration in terms of
canonical vectors.  The chamber hypotheses in \cite[\S4.2]{BJ}
exclude $b=ja$ for $1\le j<n$ and require positive weights.
On a critical wall we must first define a filtration of the
original cell.  The type $A$ work of Lascoux, Leclerc and Thibon
\cite{LLT}, Ariki's decomposition theorem \cite{Ariki} and
Uglov's canonical bases \cite{Uglov} provide the background for
the multiplicity formula.  We use the affine highest-weight
categories of \cite{RSVV}, their Koszul gradings \cite{SVV}
and the relative-direction comparison of \cite{ZJ}, following
the approach to Jantzen gradings in \cite{Shan}.
The open-interval formula for a fixed chamber, including integral
slopes, is also given in \cite[Theorem~1.1(2)]{ZJfull}.
Here the comparison takes place over the two-parameter ring
before choosing a direction.  It identifies subspaces of one
residual module even when simple constituents occur repeatedly.

In the asymptotic chamber the Specht lattices of \cite{DJM} and
the cell lattices are compared in \cite[Theorem~3.6]{GIP}.
The cyclotomic basis of \cite{DJMSchur} and the seminormal
formulas of \cite{MathasUnits,MathasSeminormal} will allow us
to calculate small matrices inside much larger lattices.
For separated cyclotomic roots we use the Morita equivalence
of Dipper and Mathas \cite{DM} and compare the resulting forms
with Wada's product formula \cite{WadaJantzen}.
The low-weight decomposition numbers of Fayers
\cite{FWeight,FTwo} and Fayers and Putignano \cite{FP}
will be used to locate the first rank in which the individual
layers can vary with all labelled sums fixed.

There is a second question even after the normalization is fixed.
How much of a filtration is determined by the orders of contact
with the locus of nonsemisimple specializations?
James and Mathas \cite{JM} obtained a cyclotomic Jantzen sum
formula.  Yvonne \cite[Theorem~2.8]{Yvonne} related the sum
matrix to derivatives of canonical coefficients.  Mathas
\cite[Corollaries~4.15, 4.21 and~4.24]{Mathas} expressed positive
sums through derivatives and reductions of simples.
For individual layers the smaller Gram minors enter, as in the
study of elementary divisors of Specht forms \cite{KN}.
In a Verma module for $\mathfrak{sl}_4$, Williamson
\cite[\S8.4]{Williamson} found two copies of a simple moving
from degrees one and three to a nonsemisimple second layer.
For the degenerate affine Hecke algebra in type $A$,
Suzuki \cite{Suzuki} related Jantzen filtrations of standard
modules to those of Verma modules.  For a graded affine
Hecke algebra Ciubotaru
\cite[Appendix~A, Lemma~A.2 and Theorem~A.4]{Ciubotaru}
found Smith exponents $(3,5)$ and $(4,4)$ in two regular
directions.  We will see the phenomenon for a finite cyclotomic
Hecke algebra with the entire matrix of Jantzen sums fixed.

We state our results.  Use Hecke parameters $v,V$ for the two
weights and set $q=v^2$, $\rho=-V^2$.  The cyclotomic roots are
$\rho,1$.  On the weight wall $V=v^r$ one has
\begin{equation}\label{eq:sign}
                         \rho=-q^r.
\end{equation}
In particular the collision $\rho=q^r$ does not occur there
in characteristic zero.  For a wall left cell $\Ga$ contained
in a two-sided cell $\cc$, let $M_\Ga$ and $A_\cc$ be the
corresponding quotients of KL ideals by the strictly lower
ideals.  Multiplication gives an action of $A_\cc$ on $M_\Ga$.
Let $R=\C[[u]]$ and write a bar for reduction modulo $u$.  We use the same symbols
for the lattices after extending scalars to $R$.
For $i\ge0$ define $J^i\red M_\Ga$ and $J^i\red A_\cc$
as the images under reduction of the respective lattices
\[
 \{x\in M_\Ga\mid A_\cc x\subseteq u^i M_\Ga\},
 \qquad
 \{x\in A_\cc\mid A_\cc x A_\cc\subseteq u^i A_\cc\}.
\]
For a chamber lattice $\Dl_\la$ use the elements pairing into
$u^iR$ with the whole lattice under its cellular form.
Put $\grJ^i=J^i/J^{i+1}$.  For a simple $D$ and a filtered
module $\red U$ let
\[
 p_{U,D}(z)=\sum_{i\ge0}[\grJ^i\red U:D]z^i,\qquad
 \mathcal J(U)=\sum_{i>0}[J^i\red U].
\]
The brackets in the first expression denote composition
multiplicity.  The second expression is a class in the
Grothendieck group, with coefficient $p_{U,D}'(1)$ at $[D]$.

Generic simples $E_\la$ are indexed by bipartitions $\la$ of $n$.
Let $m_{\Ga\la}$ be the multiplicity of $E_\la$ in the generic
$M_\Ga$, and $\Lambda_\cc$ the labels of the generic matrix
blocks of $A_\cc$.  Write $D_\mu$ for the nonzero simple
quotients by the radicals of the residual chamber forms, and
$D_\mu^\circ$ for the corresponding right modules via
$T_w^*=T_{w^{-1}}$ on the standard Hecke basis.
Take $q=\zeta(1+u)$ on the wall, with $\zeta$ a primitive
$e$th root of unity, and choose the square root $v$.
For even $e$ let $P_{\la\mu}(z)$ be the coefficient of $\la$
in the canonical vector $\mu$ of charge $(r-e/2,0)$ in
the convention of \cite{BJ}.  At odd $e>1$ take the product
of the two level-one coefficients, zero for incompatible
component sizes.  Set $P=I$ at $e=1$.

At the same closed point allow formal curves $\gamma$ in
the two independent coordinates
\[
          X=\log(q/\zeta),\qquad Y=\log(\rho/(-\zeta^r)).
\]
A curve is admissible if the generic algebra on it is split
semisimple.  Its multiplicity is $h=\min(\ord_u X,\ord_u Y)$,
and its direction is given by the coefficients of $u^h$.
The distinct local branches of the nonsemisimple locus are
called the singular lines.  Write $h_L=\ord_u\gamma(L)$
for the order of a linear equation $L$ of such a line.
The upper incident chamber has $d=r$, and for $r>0$ the
lower one has $d=r-1$.  Fix one such chamber and set
$p^\gamma_{\la\mu}=p_{\Dl_\la,D_\mu}$ along the curve.
A \emph{split lift} of a wall quotient means the deformation
obtained by lifting its separate summands in part~(1) below
using the corresponding chamber lattices and forms.

\begin{theorem}[Main results]\label{thm:main}
Let $a>0$, $b=ra$, $0\le r<n$.  For the wall and chamber
assertions assume the cell and affine comparison results
specified in Section~\ref{sec:pre}.
\begin{enumerate}
\item Over $\Z[1/2,v^{\pm1}]$ the intersections of two
oppositely ordered chamber filtrations split each wall
quotient into its generic isotypic lattices.  Multiplication
on each summand recovers the cellular form from either side.
The two split lifts become isomorphic after inverting $2$
and $\rho-q^r$, by maps restricting to the identity on the wall.
More generally, over $\Z[v^{\pm1},V^{\pm1}]$ the pairings for
chambers $0\le d<d'$ can be identified up to units for every
label precisely in localizations in which
$\prod_{d<j\le d',\,j<n}(\rho-q^j)$ is invertible.
\item On the wall all layers are semisimple.  Their polynomials are
\begin{equation}\label{eq:intro-sums}
 \begin{aligned}
 p_{M_\Ga,D_\mu}(z)&=\sum_\la m_{\Ga\la}P_{\la\mu}(z),\\
 p_{A_\cc,D_\mu\otimes D_\nu^\circ}(z)
       &=\sum_{\la\in\Lambda_\cc}P_{\la\mu}(z)P_{\la\nu}(z).
 \end{aligned}
\end{equation}
On the split lifts these polynomial identities hold with
$p^\gamma$ in place of $P$.  Semisimplicity on a general
curve is a separate question.
\item Outside finitely many directions in each rank,
$J^i_\gamma=J^{\lceil i/h\rceil}_{\onwall}$ as subspaces,
where $\onwall$ denotes the unramified wall.  The wall direction
is among these good directions.  There are nonnegative integer
matrices $C^L$ determined by canonical coefficients such that
\[
                 (p^\gamma)'(1)=\sum_L h_L C^L
\]
on every admissible curve.  After finitely many point blowups
the contact orders with the transformed and exceptional
divisors determine the individual layer multiplicities.
\item In rank six at $r=4$, $e=2$ take
$\la=((2,1),(2,1))$, $\mu=((4),(2))$ in the upper chamber.
If all $h_L=k\ge1$, the possible values of this entry are
exactly
\[
            p^\gamma_{\la\mu}(z)=z^{k+j}+z^{3k-j},
                     \qquad j=0,\ldots,k.
\]
The curves $(X,Y)=(u,4u)$ and $(u,0)$ give $z+z^3$ and $2z^2$.
On the second curve the degree-two layer is not semisimple.
Six is the smallest rank at a complex wall point for a
generically simple cell lattice to have different layer
multiplicities with the same labelled Jantzen sum.
\item At $n=8$, $r=4$, $e=2$ a wall left cell with two
generic constituents has, for a simple common to both
reductions, polynomials $2z^2+z^4$ and $z^2+2z^3$ on the same
two curves.  On the second curve the split lifts of the left
cell and its two-sided quotient have nonsemisimple layers in degrees
three and six, respectively.
\end{enumerate}
The existence and minimality in part~(4) for a Murphy
cell lattice are independent of the wall and affine hypotheses.
\end{theorem}

Section~\ref{sec:pre} fixes the conventions and records the
results used in the proofs.  Sections~\ref{sec:split}
and~\ref{sec:intrinsic} establish the splitting and the two
action tests.  Sections~\ref{sec:even} and~\ref{sec:odd}
compute the chamber filtrations at even and odd root order.
Section~\ref{sec:lattices} proves the sharp localization
criterion and compares the lifts.  Section~\ref{sec:arcs}
determines the common residual flags.
Section~\ref{sec:single} separates the contributions of
the singular lines and bounds partial sums of exponents.
Section~\ref{sec:all} gives the formula on a resolution and
examines variation in a single row.  Section~\ref{sec:first}
finds the least rank with varying multiplicities for fixed
sums.  Section~\ref{sec:merged} computes both filtrations
for the rank-eight cell.  Section~\ref{sec:axis} treats
the axis $a=0$ and changes of signs.

\section*{Declaration of AI use}
\begingroup\small
\interlinepenalty=10000
During the preparation of this work, OpenAI ChatGPT and Codex were used to assist with literature searches, proof drafting and revision, the development of computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.
\par\endgroup

\section{Preliminary}\label{sec:pre}

Unless a different base is specified, special fibres are over
$\C$.  The two inputs for the statements about wall cells are
the chamber and wall results listed in
Section~\ref{subsec:cellinput} and the affine comparisons in
Section~\ref{subsec:affinput}.  We keep track of them separately.
The argument for the Murphy form in Section~\ref{sec:first}
only uses the elementary-divisor, seminormal and decomposition
results below.  We use $\doteq$ for equality up to a unit in
the ring under discussion and write $\ii$ for the imaginary unit.

\subsection{Generators and labels}
Let $W_n$ be the group of signed permutations on $n$ letters.
Its simple reflections are $t$, changing the sign of $1$, and
$s_i=(i,i+1)$ for $1\le i<n$. The universal Hecke algebra
$\HH=\HH_n$ over $\RR=\Z[v^{\pm1},V^{\pm1}]$ has the braid
relations of $W_n$ and the relations
\[
 (T_{s_i}-v)(T_{s_i}+v^{-1})=0,\qquad
 (T_t-V)(T_t+V^{-1})=0 .
\]
Here $n\ge1$, $t^2=s_i^2=1$ in $W_n$, $t$ and $s_1$ have
braid length four, and consecutive $s_i$ have braid length
three.  Nonadjacent generators commute.  Write $\ell$ for
Coxeter length.  The products $T_w$ along reduced expressions
are a basis \cite[\S3]{LusztigBook}.
Write $*$ for the linear anti-involution $T_w^*=T_{w^{-1}}$.
We write $\HH_S$ for extension of scalars to a parameter ring
$S$ and $\HHt_j$ for the type $A$ algebra of $\WW_j$ with
generators $g_i$ of roots $q,-1$, taking $\HHt_0$ to be the
ground ring.  Throughout $q=v^2$, $\rho=-V^2$ and
$[j]_q=1+q+\cdots+q^{j-1}$ for $j\ge1$. The cyclotomic presentation \cite{AK} is given by
\[
 g_i=vT_{s_i},\qquad Y_1=-VT_t,\qquad
 Y_{i+1}=q^{-1}g_iY_i g_i,\qquad (Y_1-\rho)(Y_1-1)=0 .
\]
The $Y_i$ commute and are fixed by $*$. For $j\ne i,i+1$,
$g_iY_j=Y_jg_i$. In addition
\begin{equation}\label{eq:mixed}
 g_iY_i=Y_{i+1}g_i-(q-1)Y_{i+1},\qquad
 g_iY_{i+1}=Y_i g_i+(q-1)Y_{i+1}.
\end{equation}
One has the Ariki--Koike basis $Y_1^{a_1}\cdots Y_n^{a_n}g_w$
with $a_i\in\{0,1\}$ and $w\in\WW_n$. Over a field with
invertible parameters, split semisimplicity is equivalent to
the nonvanishing of
\begin{equation}\label{eq:semisimple}
 \prod_{i=1}^n [i]_q\prod_{-n<j<n}(\rho-q^j),
\end{equation}
by \cite{ArikiSS} and \cite[(2.4)]{MathasUnits}.

A partition $\alpha$ is a weakly decreasing finite sequence of
nonnegative integers, padded by zeros, with size
$|\alpha|=\sum_i\alpha_i$. Its diagram has boxes $(i,j)$ for
$1\le j\le\alpha_i$, numbered from $1$. Transposition is denoted
by $\alpha^\tr$. The ordinary content of $(i,j)$ is $j-i$.
A bipartition $\la=(\alpha,\beta)\in\Bip(n)$ has total size $n$.
A box $A=(i,j,p)$ belongs to component $p=p(A)$, where
$p=1$ for $\alpha$ and $p=2$ for $\beta$. Put
\[
 n_1(\la)=|\alpha|,\qquad c_x(A)=j-i+x\one_{p=1},\qquad
 F_x(\la)=\sum_{A\in\la}c_x(A)=c(\la)+xn_1(\la),
 \quad c(\la)=F_0(\la).
\]
Standard bitableaux are fillings with $1,\dots,n$, each used
once, increasing in rows and columns in each component.
If $f^\alpha$ counts standard tableaux of $\alpha$, the number
of bitableaux of shape $\la$ is
$N_\la=\binom n{|\alpha|}f^\alpha f^\beta$.

We label the split generic simples $E_\la$ by these shapes.
The first component has cyclotomic root $\rho$ and specializes
at $v=V=1$ to the positive coordinate character in the
wreath-product convention. On the seminormal line of a tableau
the eigenvalue of $Y_k$ is $\rho q^{j-i}$ or $q^{j-i}$ according
as $k$ lies in $(i,j,1)$ or $(i,j,2)$. When $q$ is transcendental
and $\rho\notin q^\Z$, the eigenvalue sequences distinguish the
tableaux. The joint projectors are products of one-variable
Lagrange projectors, and the sum over a shape is the corresponding
central idempotent \cite{AK,GeckJacon},
\cite[Example~2.16 and Theorem~3.16]{MathasSeminormal}.
In particular the central element
\begin{equation}\label{eq:omega}
       \Omega=\prod_{k=1}^nY_k
       \quad\text{acts on }E_\la\text{ by }\quad
       \omega_\la=\rho^{n_1(\la)}q^{c(\la)} .
\end{equation}
Also $\sum_kY_k$ is central, acting by the sum of the
respective eigenvalues.  This follows on the generic fibre,
hence over the universal ring by freeness.

When the second product in \eqref{eq:semisimple} is a unit,
the separation theorem \cite[Theorems~1.6 and~4.7]{DM} gives
a Morita equivalence with
$\bigoplus_{j=0}^n\HHt_j\otimes\HHt_{n-j}$.
The corresponding Specht decomposition numbers are products
in matching component sizes and zero otherwise
\cite[\S4]{DM}.  Wada \cite[Theorem~3.5]{WadaJantzen}
obtains the product of the Specht layer polynomials in the
matching case when the simple labels survive in the factors.
In Section~\ref{sec:odd} we will need the restriction of the
original Bonnaf\'e--Jacon form over a common base.

\subsection{Cell quotients}
A weight assigns $a$ to the $s_i$ and $b$ to $t$ in a totally
ordered abelian group. The parameters are the corresponding
group monomials. The bar involution inverts monomials and sends
$T_w$ to $T_{w^{-1}}^{-1}$. Use the bar-invariant basis $C_w$
with leading term $T_w$ and strictly negative exponents on
lower terms in Bruhat order, the subword order on reduced
expressions \cite{KL,LusztigBook}. Throughout,
\[
 c_w=C_w^\dagger,\qquad T_s^\dagger=-T_s^{-1}
 \quad(s\text{ simple}),
\]
where $\dagger$ is a linear algebra automorphism commuting
with $*$. In particular $c_s=v-T_s$ for a generator of
positive weight $a$, whereas $c_s=-T_s$ at weight zero.

Write $x\le_L y$ if $x$ is obtained from $y$ by successive
passages to nonzero coefficients in left products with basis
vectors, allowing the empty chain. Use right products for
$\le_R$ and both for $\le_{LR}$. The equivalence classes of
mutual comparability in the two directions of a preorder
are its cells. We always compute these before reduction of
coefficients. For a cell $C$ write $I_C^+$ and $I_C^-$ for
the spans of the weak and strict lower sets, for the relevant
preorder. Thus $M_\Ga=I_\Ga^+/I_\Ga^-$ is a left module and
$A_\cc=I_\cc^+/I_\cc^-$ a bimodule and possibly nonunital
algebra. For a left module $U$, write $U^\circ$ for the
right module with action $x\cdot h=h^*x$ on the same space.
Inversion exchanges left and right cell quotients. For
nonnegative weights let $W_0$ be generated by the simple
reflections of weight zero. The conjugates under $W_0$
of the remaining generators generate a reflection subgroup
$\widetilde W$. For $x\in\widetilde W$, $y\in W_0$, one has
$C_{xy}=\widetilde C_x T_y$ by
\cite[Proposition~2.10 and Corollary~2.12]{BonnafeSemi},
where $\widetilde C_x$ is the corresponding KL element
of the reflection subgroup. The dagger convention contributes
the sign of $y$. Changing the sign of the weight on a
conjugacy class is implemented by negating its generators
\cite[Proposition~2.4 and Corollary~2.5]{BonnafeSemi}.

\subsection{Cellular forms and their filtrations}\label{subsec:form}
A cellular basis for $*$ consists of elements $b^\la_{ST}$
in a finite poset of labels, with $S,T$ in a common index
set for each $\la$, interchanged by $*$. Modulo the span of
strictly smaller labels, left multiplication changes the
first index by a matrix independent of the second. It defines
the left cell lattice $\Dl_\la$. Each lower ideal is a
two-sided ideal of the algebra when we take its basis span.
The section for one label is $\Dl_\la\otimes\Dl_\la^\circ$.
Its product and involution are
\begin{equation}\label{eq:tensor}
 (x\otimes y)(z\otimes w)=\phi_\la(y,z)x\otimes w,\qquad
 (x\otimes y)^*=y\otimes x .
\end{equation}
Here $\phi_\la$ is the symmetric cellular form and
$\phi_\la(hx,y)=\phi_\la(x,h^*y)$. Over a field the nonzero
quotients $D_\la=\Dl_\la/\rad\phi_\la$ give the simples.
With lower ideals first one has
$[\Dl_\la:D_\mu]\ne0\Rightarrow\la\le\mu$ and
$[\Dl_\mu:D_\mu]=1$ if $D_\mu\ne0$.
All the forms are nonsingular over a split semisimple fibre.
These facts follow from \cite[\S\S2--3]{GL}.

Over a discrete valuation ring (DVR) $R$ with uniformizer $u$,
let $L,L'$ be free lattices of the same finite rank and
$\phi:L'\times L\to R$ a generically perfect pairing. Put
\begin{equation}\label{eq:preimage}
 L(i)=\{x\in L\mid\phi(L',x)\subseteq u^iR\},\qquad
 J^i\red L=(L(i)+uL)/uL,\qquad i\ge0 .
\end{equation}
For a matrix $G$ of $\phi$, the elementary exponents are the
integers $a_1\le\cdots\le a_N$ in its Smith form
$\diag(u^{a_1},\ldots,u^{a_N})$. In a right Smith basis
$J^i\red L$ is spanned by the reductions with $a_j\ge i$.
In particular its $i$th layer has dimension $\#\{j:a_j=i\}$.
For the valuation filtration see
\cite[pp.~144--181]{Jantzen}. We follow the normalization of
\cite[\S4.5]{BJ} and \cite[\S2.1]{ZJ}. We keep the full cellular form, including
any common factor. For the determinant identity see also
\cite[Lemma~4.1]{Mathas}. On tensor products the Smith
exponents add pairwise, giving the convolution of filtrations
as in \cite[Proposition~2.11 and Lemma~2.13]{WadaJantzen}.
A basis of eigenvectors in the fraction field need not be
a basis of the given lattice.

We record two consequences used repeatedly.  An idempotent $f$
of a finite-dimensional algebra $B$ is \emph{full} if $BfB=B$.
The functor $U\mapsto fU$ to $fBf$-modules is exact and takes
a simple to a simple or zero.  Indeed, for $0\ne x=fx$ in
a simple $D$, $fBfx=fD$.  For full $f$, writing
$1=\sum_i b_i f c_i$ identifies
$Bf\otimes_{fBf}fU$ with $U$ by multiplication, with inverse
$x\mapsto\sum_i b_i f\otimes f c_i x$.  In particular fullness
detects submodules and semisimplicity.  We also use the right
module version.  For split finite-dimensional algebras the
simple bimodules are the outer tensor products of a left and
a right simple.  This follows by passing to the two semisimple
quotients, since the ideal generated in the tensor product by
the two radicals is nilpotent.

For an algebra over a local domain, a lattice means a finite free
module with its integral action.  If two lattices afford the
same generic module, their traces on each algebra element
agree over the domain.  On a split special fibre of characteristic
zero this determines all composition multiplicities.  Indeed a
primitive idempotent lifting a diagonal matrix unit of a simple
block of the semisimple quotient has trace one on that simple
and zero on every other one.  For lifts through a nilpotent
ideal, or over a complete local ring, one may start with any
lift $a$ and iterate $a\mapsto3a^2-2a^3$.  The new idempotency
error is divisible by the square of the old one.  We write
$\rad U$ for the intersection of all maximal submodules of $U$
and $\rad^j U$ for the iterated radicals.

\subsection{Ordered 2-quotients and the cell hypotheses}\label{subsec:cellinput}
A domino consists of two boxes sharing an edge. Successively
removing boundary dominoes while retaining a partition leaves
its $2$-core, a staircase $\delta_d=(d,d-1,\ldots,1)$.
A standard domino tableau of rank $d$ is a chain from $\delta_d$
adding one domino at a time. The insertion correspondence
$w\mapsto(P^d(w),Q^d(w))$ gives pairs of standard tableaux
of the same shape and interchanges the two on inversion.
For a shape $\xi$ of core $\delta_d$ its beta numbers at
length $l$ are $\xi_i+l-i$ for $1\le i\le l$, with $l$ large.
Take $l=2N+d+1$. The even numbers divided by two and the odd
numbers rounded down after division by two are beta lists of
lengths $N+d+1$ and $N$. They define, in this order, the two
components of the quotient $q_d(\xi)$. Increasing $l$ by one
interchanges the roles of odd and even. Each added domino
corresponds to a single added box in the ordered quotient.
See \cite[\S3]{BJ} and \cite[\S\S2.3--2.4]{ZS}.

Write $\xi\unlhd\eta$ for dominance of partitions of the same
size, meaning $\sum_{i\le j}\xi_i\le\sum_{i\le j}\eta_i$ for
every $j$. Write $\la\unlhd_d\mu$ if
$q_d^{-1}(\la)\unlhd q_d^{-1}(\mu)$, using core $\delta_d$.
In the chamber $da<b<(d+1)a$ with $a>0$ we use the
Bonnaf\'e--Jacon (BJ) basis $c_w$ with indices obtained from
the two tableau chains. We denote its cell lattices and forms
by $\Dl^d_\la,\phi^d_\la$.  The integer $d$ is the domino
rank, whereas $n$ is the Coxeter rank. We may realize the open chamber
over $\RR$ by independent weights in the indicated interval.
The common wall algebra is obtained by $V\mapsto v^r$.
In taking a chamber towards this wall we use the ordered
pair consisting of the wall weight and a smaller perturbation,
with lexicographic order, and forget the perturbation in
the specialization. We recall the precise cell hypotheses from \cite{TangP,TangDomino,ZS}.

\begin{enumerate}
\item[(i)] This is a cellular datum for $\unlhd_d$ with
generic labels $E_\la$ \cite[Theorem~6.9]{ZS}. The fine left,
right and two-sided cells are the recording, insertion and
shape fibres. The fine two-sided preorder implies the
corresponding dominance inequality
\cite[Theorem~6.7]{ZS}. A matching of all boxes with
$c_x$ weakly increasing for some $d<x<d+1$ implies
$\la\unlhd_d\mu$ \cite[Lemma~6.5]{ZS}. For $d\ge n-1$ this
order is ordinary bipartition dominance
\cite[Remark~3.2]{BJ}. In particular the labels with second
component empty form an upper set.
\item[(ii)] At $b=ra$, $1\le r<n$, the wall equivalences are
the joins of the incident chamber equivalences. The recording
tableaux of rank $r-1$ in a wall left cell are connected by
noncore open-cycle moves (moving a chain of dominoes
to its alternate positions without changing the core),
with one recording tableau of each occurring shape \cite[\S2.6, (H2)]{ZS}.
Such a move removes a boundary
box and adds a boundary box, both with $i+j\equiv r-1\bmod 2$.
We use the wall
description of \cite[Theorem~1.1 and Proposition~3.1]{TangDomino},
the moving-through convention of
\cite[\S2.2]{PietrahoRelation} and \cite[p.~417]{PietrahoConstruct},
and the comparison in \cite[\S2.6 and Theorem~4.3]{ZS}.
The positive-weight input uses Lusztig's properties for
type $B$ from \cite{TangP}.
\item[(iii)] For $b=0$ take rank zero. For $n\ge4$ the
recording tableaux in a wall left cell are connected by the
type $D$ moves keeping the even coordinate sums fixed, so
the two changed boxes have odd coordinate sum. The left cells
contain whole recording fibres. The two-sided equivalence is
generated by the left and right ones. For $n=2,3$ each
left-cell support is a pair of interchanged components or a
singleton. See \cite[\S1.5]{GarfinkleI} and
\cite[Lemma~2.1, Proposition~4.7 and \S4.5]{ZS}.
For $n=1$ the assertion about a pair is immediate.
\item[(iv)] In the common wall algebra let $H_j$ be the
specialized chamber ideals in a linear extension of
$\unlhd_d$, beginning with the least labels. For a wall
quotient $U=I_C^+/I_C^-$, the filtration
\begin{equation}\label{eq:flag}
  F_j U=((I_C^+\cap H_j)+I_C^-)/I_C^-
\end{equation}
has free sections. For $M_\Ga$ the section at $\la$ is one
copy of the specialized $\Dl^d_\la$ for each fine left cell
of that shape in $\Ga$. For $A_\cc$ it is zero or the whole
fine layer \eqref{eq:tensor}, via projection into
$H_j/H_{j-1}$. All these assertions commute with base change.
This is the coordinate transfer of
\cite[Theorems~3.3, 5.2, 5.5, 5.7 and Corollary~6.13]{ZS}.
Part (i) allows any of the stated linear extensions. The
basis change between the specialized chamber basis and the
wall basis has constant integral entries
\cite[Lemma~5.1]{ZS}. Applying $\dagger$ to both leaves that
matrix unchanged.
\end{enumerate}

\subsection{Symbols and positive-weight cell characters}\label{subsec:symbol}
For $b=ra>0$ take $a=1$ after rescaling.  A symbol of
defect $r$ for $\la=(\alpha,\beta)$ has rows
\begin{equation}\label{eq:symbolrows}
 (\alpha_i+N+r-i)_{1\le i\le N+r},\qquad
 (\beta_i+N-i)_{1\le i\le N}
\end{equation}
with $N$ large enough for both partitions.  Increasing $N$
adds one to the old entries and appends zero to both rows.
An entry in one row only is a single, and an entry in both
rows is a double.  The union with multiplicity determines
the family of the ordinary irreducible character
\cite[\S23.1]{LusztigBook}, \cite[Proposition~7.4]{GeckIancu}.
Our first component is the one on which the sign-change
subgroup has trivial coordinate character.

We need the following case of the constructible-character
formula \cite[\S\S22.19--22.24]{LusztigBook},
\cite[Theorem~8]{LM}.  An involution on the ordered singles
is $r$-admissible if it has $r$ fixed points and its pairs
can be removed successively, each pair being consecutive
at the time of removal.  Keep one copy of each double in
each row, place one member of each pair in the short row,
and put the remaining singles in the long row.  The sum of
the irreducible characters for all these choices is constructible.
Under Lusztig's properties P1--P15 every such character is a
left-cell character \cite[Lemma~22.2]{LusztigBook}.
Those properties hold here by the positive-weight input
\cite[Theorem~1]{TangP}.  The change of KL convention
amounts to a sign twist on ordinary modules.  Constructible
characters are stable under this twist by their definition
\cite[\S22.1]{LusztigBook}.  A fixed generic irreducible
belongs to just one two-sided cell, since a filtration of
the split semisimple regular bimodule by the two-sided
ideals contains its matrix block once.

\subsection{The Murphy datum}\label{subsec:murphy}
We use a second cellular presentation for an explicit
calculation. For a bipartition $\xi=(\xi^{(1)},\xi^{(2)})$ we use the
cyclotomic convention of \cite{DJMSchur} and
\cite[Example~2.16]{MathasSeminormal}. Write $t^\xi$
for the tableau filled along the rows of the first component
and then the second. The element
\[
 m_\xi=\prod_{i=1}^{|\xi^{(1)}|}(Y_i-1)
                \sum_{\sigma\in\WW_\xi}g_\sigma
\]
uses its row stabilizer $\WW_\xi$. With $d(t')$ the
permutation taking $t^\xi$ to $t'$, the Murphy basis is
$g_{d(s)}^*m_\xi g_{d(t')}$. Its ideals take larger
bipartitions first in ordinary bipartition dominance
\cite[Theorem~3.26]{DJMSchur}. Here $(\alpha,\beta)$ is
dominated by $(\gamma,\delta)$ when the partial sums of
$\alpha$ are at most those of $\gamma$, and the partial
sums of $\beta$ plus $|\alpha|$ are at most those of
$\delta$ plus $|\gamma|$. We use the right module with
basis $m_{t'}=m_\xi g_{d(t')}$ modulo higher labels,
turning it into a left module by $*$ as needed.

Over the generic field the orthogonal seminormal basis
$u_{t'}$ is obtained by unitriangular change towards
more dominant tableaux. Tableau dominance compares the
shapes of all initial subtableaux. Its first vector is
$m_{t^\xi}$. Write $\gamma_{t'}$ for a squared norm.
We use the seminormal action of
\cite[Propositions~3.4--3.5]{MathasUnits} for
$(g_i-q)(g_i+1)=0$. For the exact norms we use
\cite[(3.7) and Remarks~3.8(i)--(ii)]{MathasUnits},
which fixes the power of $q$ and corrects the missing
factor in \cite[Lemma~3.17]{JM}. The initial norm is
\[
 \gamma_{t^\xi}=
  \prod_{p=1}^2\prod_{i\ge1}\prod_{k=1}^{\xi_i^{(p)}}[k]_q
       \ \prod_{(i,j)\in\xi^{(1)}}(\rho q^{j-i}-1).
\]
If swapping $i,i+1$ in $s$ gives a less dominant standard
tableau $t'$ and the two eigenvalues in $s$ are $x,y$, then
\begin{equation}\label{eq:norm}
 u_{t'}=u_s\Big(g_i-\frac{(q-1)y}{y-x}\Big),\qquad
 \frac{\gamma_{t'}}{\gamma_s}
       =R(x,y)=\frac{(qx-y)(x-qy)}{(x-y)^2}.
\end{equation}
The diagonal coefficient follows also from \eqref{eq:mixed},
and the ratio from self-adjointness and $g_i^2=(q-1)g_i+q$.
Projections to a prescribed sequence of residual Murphy
eigenvalues are defined over a complete local parameter ring
by grouping the generic eigenvalues at each position
according to their reductions and applying the Chinese
remainder theorem. The projection is self-adjoint and
preserves the triangular comparison over the generic field.

For a fixed word of residual Murphy eigenvalues let $e(\mathbf i)$
denote the corresponding product of projections.  At the point
$q=\rho=-1$ a word in $0,1$ represents the eigenvalues
$(-1)^{i_j}$.  On a cellular lattice the rank of this summand
is the number of generic standard bitableaux with this residual
word.  In the Murphy lattice project just the basis vectors
with these indices.  Their coordinate matrix has a unit
minor of full rank, because the triangular transition above
makes the projection triangular with diagonal entries one
on the chosen indices and zero elsewhere.  They therefore
form a basis of the image over the local ring.  For a right
lattice $M$ the projected pairing is its restriction to
$M e(\mathbf i)$, since $e(\mathbf i)^*=e(\mathbf i)$.

The automorphism
\begin{equation}\label{eq:twist}
        g_i\longmapsto -qg_i^{-1},\qquad
        Y_j\longmapsto\rho Y_j^{-1}
\end{equation}
preserves $*$ and interchanges and transposes the two
components on generic simples.  Indeed it respects the
defining relations, interchanges the two cyclotomic roots
and negates ordinary contents in the eigenvalue sequences.
At $\rho=-1$ it complements binary words.  When converting
between left and right modules we always use $*$.

\subsection{Canonical coefficients}
At root order $e\ge2$ take an integer $m$ and charge $s=(m,0)$.
In the level-two Fock space a node $A$ has residue $c_m(A)$
modulo $e$. Nodes are ordered by increasing charged content,
then by decreasing component number, as in \cite{BJ,Jacon}.
A node is addable or removable when the stated change leaves
a diagram. The Chevalley operator $f_i$ adds a node of residue
$i$ with coefficient $z$ raised to the number of greater
addable nodes minus the number of greater removable nodes of
that residue. The bar sends $z$ to $z^{-1}$, fixes the empty
vector and commutes with the $f_i$ on the vacuum module.
Its canonical vectors are bar invariant and unitriangular,
with off-diagonal coefficients in $z\Z[z]$. Write
\[
 G^s_\mu=\sum_{\la\in\Bip(n)}d^s_{\la\mu}(z)|\la,s\rangle,
 \qquad \mu\in\B_e^s(n),
\]
where $\B_e^s(n)$ consists of the leading labels of the
canonical vectors in degree $n$ of the vacuum module. We use
the convention of \cite[Proposition~4.12 and the discussion following it]{Uglov} translated
as in \cite[\S7.3]{ZJ}. For the one-component construction
with charge zero use $\B_e(j)$ and $\dA_{\alpha\gamma}$.
At size zero the coefficient is $1$. In either level the
reduction of the canonical vectors at $z=0$ is a family of
distinct standard vectors.

For the wall \eqref{eq:sign} put $\rho_0=-\zeta^r$. The label
set $\Dc$ and the matrix $P$ used in the introduction are
given by the following table. Here $\mu=(\gamma,\delta)$.
\[
\begin{array}{@{}lll@{}}
\toprule
 &\Dc & P_{\la\mu}(z)\\
\midrule
 e\text{ even} & \B_e^{(r-e/2,0)}(n) &
          d^{(r-e/2,0)}_{\la\mu}(z)\\
 e>1\text{ odd}&
 \displaystyle\coprod_{j=0}^n\B_e(j)\times\B_e(n-j)&
 \one_{|\alpha|=|\gamma|}\dA_{\alpha\gamma}(z)\dA_{\beta\delta}(z)\\
 e=1&\Bip(n)&\delta_{\la\mu}\\
\bottomrule
\end{array}
\]
A coefficient with incompatible sizes is zero. For even $e$,
$\rho_0=\zeta^{r-e/2}$. For odd $e$, $\rho_0\notin\zeta^\Z$.
The parameter $z$ records the layer degree and is independent
of the Hecke parameter $q$.

\subsection{Canonical columns and small block weights}\label{subsec:small}
Let $[a]^{\rm sym}_z=(z^a-z^{-a})/(z-z^{-1})$ and use
$[a]^{\rm sym}_z!=\prod_{b=1}^a[b]^{\rm sym}_z$.
Write $\pow{w}$ for the vector obtained from the empty
bipartition $\vv{\emp}$ by reading the residue word $w$
from left to right.  Replace a run of $a$ letters $i$
by the divided power $f_i^{(a)}=f_i^a/[a]^{\rm sym}_z!$.
We use the node rule above with the following recurrence.
For a vector $V$ in the standard basis let $[\eta]V$ denote
its coefficient at $\eta$.  If $a_i^{>A}(\nu)$ and
$r_i^{>A}(\nu)$ count the addable and removable $i$-nodes
of $\nu$ greater than $A$, then
\begin{equation}\label{eq:wordrule}
 [\eta](f_iV)=
 \sum_{\substack{A\ {\rm removable\ in}\ \eta\\
                   \operatorname{res}(A)=i}}
 z^{a_i^{>A}(\eta-A)-r_i^{>A}(\eta-A)}[\eta-A]V.
\end{equation}
At $z=1$ an undivided word counts standard tableaux with
that residue sequence.  For $q=\zeta$ and $\rho=\zeta^m$
a residue word $\mathbf i$ denotes the eigenvalue sequence
$(\zeta^{i_1},\ldots,\zeta^{i_n})$ in $e(\mathbf i)$.
To obtain the divided word divide by the product of the ordinary
factorials of the run lengths.  The accompanying
\emph{Calculation Tables} give the standard coefficients
before evaluation at $z=1$ for the blocks and words used
in Sections~\ref{sec:all}--\ref{sec:merged}.

We abbreviate $G^s_\eta$ by $\G_\eta$ when the charge is fixed.
The divided-power vectors belong to the integral vacuum
module with canonical basis, as in \cite{Uglov,Fayers}.
A bar-invariant linear combination in this module with
standard coefficients in $\Z[z]$ is determined by its
constant terms.  In fact, expand it in the canonical basis
over $\Z[z,z^{-1}]$.  A negative lowest degree would survive
in the standard basis, since the reductions of the canonical
vectors modulo $z$ are distinct standard vectors.  The
canonical coefficients thus belong to $\Z[z]$ and bar
invariance makes them constant.  We use this criterion
for the short words in Sections~\ref{sec:all}--\ref{sec:merged}.

Ariki's theorem \cite{Ariki}, with the labelling convention
of \cite[Theorem~4.5]{BJ}, gives the decomposition matrix at
$q=\zeta$, $\rho=\zeta^m$ by evaluating the vacuum canonical
columns at $z=1$.  Its rows are read by generic simple labels.
The trace argument above permits a change of integral lattice
in these ungraded rows.  The surviving cellular columns are
identified by triangularity as in \cite[\S8]{ZJ}.  In particular,
if an undivided word gives a linear combination of these
columns at $1$, the coefficient of the column of $D_\mu$
equals $\dim e(\mathbf i)D_\mu$.  Indeed both sides give the
same vector of tableau counts, and the columns are independent.
For decomposition numbers alone an unlabelled permutation
of the simple columns makes no difference.

Let $c_i$ count the nodes of residue $i$ in a bipartition
at charge $(m,0)$, with subscripts read modulo $e\ge2$.
The weight of its block is
\begin{equation}\label{eq:blockweight}
            w=c_0+c_m-\tfrac12\sum_{i\in\Z/e\Z}(c_i-c_{i+1})^2
\end{equation}
by \cite{FWeight,FTwo}.  If $m\equiv0\pmod e$, the first
two terms both equal $c_0$.  For $w\le3$ all decomposition
numbers of the block are zero or one
\cite[Theorems~1.1 and~2.7]{FP}.  In type $A$ the weight is
the number of removable rim $e$-hooks stripped to reach the
$e$-core, hence at most $\lfloor n/e\rfloor$ in size $n$.
We use the same multiplicity bound in type $A$ for weights
zero and one \cite[Theorems~4.1 and~4.2]{FWeight}.

\subsection{Pairing comparison and affine hypotheses}\label{subsec:affinput}
We specify which facts about highest weights we use. A finite
split highest-weight category here is given by a finite free
split quasi-hereditary algebra over a local base. A heredity
chain removes maximal weights successively. For a label $\xi$
its section is the tensor product of a standard $\mathsf
\Delta_\xi$ and the linear dual of a costandard $\mathsf
\nabla_\xi$, with multiplication given by the canonical map
$\mathsf\Delta_\xi\to\mathsf\nabla_\xi$. We normalize that map
by a generator of the rank-one Hom space. Write $\mathsf L_\xi$
for the residual simple head. A corner is $\ep B\ep$ for an
idempotent in an algebra $B$, and $F=\ep(-)$ is exact.
It takes a simple to zero or to a simple. We use the
split highest-weight conventions of \cite{Rouquier,RSVV}.

The following two comparisons will be used for generically
split semisimple algebras over a DVR.
\begin{enumerate}
\item If two cellular chains have the same generic blocks
in the same order, their corresponding cell lattices and
pairings are isomorphic by possibly different left and right
maps \cite[Corollary~3.6 and its proof]{ZJ}.
\item If all generic standards have nonzero corners with the
prescribed generic cellular labels, and a maximal-first
heredity order gives a cellular lower-ideal order in the
corner, there is a pairing identification with the restricted
standard--costandard pairing. In particular
\begin{equation}\label{eq:transfer}
 J^i\red{\Dl}_\la\simeq F(J^i\red{\mathsf\Delta}_\xi),
 \qquad D_\la\simeq F(\mathsf L_\xi)
\end{equation}
for corresponding labels, allowing zero in the second
identity \cite[Theorem~3.3]{ZJ}. Here the standard Jantzen
filtration uses the preimages of powers of the maximal ideal
times the costandard.
\end{enumerate}
Saturation here means that the quotient is torsion-free,
or equivalently that the submodule is the intersection of
its rational span with the ambient lattice.
The mechanism is saturation of the ideals inside the generic
algebra \cite[Proposition~6.5]{GGOR}, as in the comparison
of cell modules in \cite[\S\S4.4, 4.6]{CGG}, and tensor lattice
rigidity \cite[Lemma~3.1]{ZJ}. The latter says that if a
tensor of two rational isomorphisms identifies two tensor
lattices, the factors can be rescaled inversely to identify
the individual lattices. We will use the same argument over
a factorial ring.

We recall the parameters for the finite degree-$n$ affine
category of \cite[\S5]{RSVV}. Fix $M\in e\Z$ with $M,M-m$
large compared with $n$, and set
\[
 \nu=(M,M-m),\qquad N=2M-m,\qquad
 \la^\star=(\beta^\tr,\alpha^\tr).
\]
The affine root system is of type $A_{N-1}^{(1)}$.
The Levi subgroup has block sizes $\nu$, so its simple
nodes are the finite ones other than $M$. The shifted level
is $\kappa$, specializing to $-e$, and $\tau=(\tau_1,\tau_2)$
is the change of finite weight, constant in each block.
The standard of label $\gamma$ is a parabolic Verma module
induced from the finite-dimensional Levi module. Its shifted
finite coordinates are the two consecutive lists
\[
   \gamma_i^{(p)}+\nu_p+1-i+\tau_p,\qquad
                1\le i\le\nu_p,\quad p=1,2 .
\]
Here $\gamma^{(p)}$ denotes component $p$ of $\gamma$.
The costandard uses restricted duality on the weight spaces.
At fixed size the residue category is a Serre ideal, closed
under subobjects, quotients and extensions in the ambient
truncation. This follows from the lower-ideal assertion of
\cite[Lemma~5.15]{RSVV} and invariance of the sum of the
finite coordinates under affine roots. The
cyclotomic parameters for the action on the iterated vacuum
object $T_n$ are
\begin{equation}\label{eq:affparams}
 q_A=\exp(-2\pi\ii/\kappa),\qquad
 Q_{A,p}=\exp(-2\pi\ii(\nu_p+\tau_p)/\kappa).
\end{equation}
We use the following results, with the labels transported
by $\star$.  The change of presentation in
\cite[\S6.2]{RSVV}, \cite[\S4.2]{ZJ} inverts the Murphy
eigenvalues and reverses the two components before a common
scalar rescaling.  Therefore the ratio in our convention is
$Q_{A,1}/Q_{A,2}$.
\begin{enumerate}
\item The vacuum object is projective, its endomorphism
algebra commutes with base change, and the cyclotomic action
is an isomorphism onto its opposite endomorphism algebra
at the residue field. On standards the successive induction
functors add boxes with their prescribed eigenvalues. These
are \cite[Proposition~2.4(b)--(d), Lemmas~5.12, 5.15, 5.16,
Corollary~5.38, Remark~5.40 and \S8]{RSVV}. The generic
linkage and labelling argument is in the proof of
\cite[Proposition~5.22 and (5.2)]{RSVV}.
\item The residual category has the transported
highest-weight equivalence of \cite[Theorem~6.9]{RSVV}.
The Bernstein--Gelfand--Gelfand (BGG) order is generated
by putting $\xi\le\eta$ if $\mathsf L_\xi$ occurs in
$\red{\mathsf\Delta}_\eta$.  It is admissible \cite[Remark~5.9]{RSVV}. If
$\mathsf L_{\mu^\star}$ occurs in
$\red{\mathsf\Delta}_{\la^\star}$, the proof of
\cite[Lemma~6.4]{RSVV}, in the convention of
\cite[\S4.3]{ZJ}, gives a bijection of boxes $A$ of $\la$
with boxes $B$ of $\mu$ satisfying
\begin{equation}\label{eq:matching}
 c_m(A)-c_m(B)\in e\Z,\qquad
 p(A)-p(B)-2\big(c_m(A)-c_m(B)\big)/e\ge0 .
\end{equation}
\item Let $\omega_j$ be the affine fundamental weights,
dual on simple coroots. For an integral direction positive
at the omitted nodes $0,M$ and zero at the Levi nodes, the
relative-direction theorem \cite[Theorem~6.7]{ZJ} identifies
the affine standard filtration with its radical filtration
in the finite standard-Koszul truncation. In such a grading
the algebra is generated in degrees zero and one and
standards are generated by their degree-zero heads, so the
radical layers are the graded layers \cite{BGS,SVV}.
We use also the trace, derivation and duality comparison
of \cite[\S6.3]{ZJ}.  The derivation records loop degree.
The trace part consists of scalar loop matrices, whose
opposite modes of degrees $j$ and $-j$ have commutator
$jN\kappa$ for $j>0$.  This is a unit, so the oscillator
form on the trace part is perfect in each degree. For $\mu\in\B_e^{(m,0)}(n)$ the
graded multiplicity of $\mathsf L_{\mu^\star}$ in the
standard labelled by $\la^\star$ is
$d^{(m,0)}_{\la\mu}(z)$ by \cite[Theorem~7.6]{ZJ}.
The grading puts the head in degree zero.
\end{enumerate}
In particular the geometric comparison and the type $B$
cell results are inputs to our statements. For the ungraded labels and the type $A$ reduction we use
the open-chamber formula of \cite[Theorem~1.1]{ZJ} at admissible
nonintegral slopes. In that formula, when $q=\zeta(1+u)$,
$\rho=\zeta^m(1+u)^\theta$ and $m\le d<m+e$ with
$d<\theta<d+1$ rational, the surviving labels are
$\B_e^{(m,0)}(n)$ and the cellular layer polynomials are
$d^{(m,0)}_{\la\mu}$ with semisimple layers. The labelling
at $z=1$ is the triangularity argument of
\cite[Theorem~4.5]{BJ} using \cite{Ariki}.
The fixed-chamber extension to every rational
$m<\theta<m+e$ is stated in \cite[Theorem~1.1(2)]{ZJfull}.
The affine argument in Section~\ref{sec:even} below supplies
the common identification of subspaces.  In particular the
only affine results it needs from the earlier work are those
specified above.

For restriction to a line we also use the base-change
properties in \cite[Propositions~2.1 and~2.4]{RSVV}.
In a finite split highest-weight category over a local base,
a standard-filtered object is free over the base in its finite
algebra realization.  Projectivity of such an object is
detected on the closed fibre.  Hom from a projective to a
free object and Hom between a standard and the corresponding
costandard commute with specialization.  For the latter
Hom the reduction of a generator is again a generator.
These facts are applied to the analytic local rings before
completion.

\subsection{Good coefficients and leading terms}\label{subsec:geck}
For positive integral weights the scalar $f_\la$ attached
to an ordinary character is the coefficient of the lowest
power of $v$ in its Schur element for the standard trace.
This trace takes the coefficient of $T_{\id}$, where $\id$
is the identity of $W_n$.  Primes dividing
some $f_\la$ are the bad primes in Geck's construction.
For type $B$ these integers are powers of two by
\cite[Proposition~22.14]{LusztigBook}.  Thus Geck's datum
is available over $\Z[1/2,v^{\pm1}]$ under P1--P15
\cite[Theorem~3.1]{GeckFiniteCellular},
\cite[Theorem~5.5]{GeckLeading}.  It uses the asymptotic algebra $J$ with basis
$t_w$ and multiplication by the leading structure constants
of the KL basis \cite[\S\S14,18,20]{LusztigBook}. We need
three features of \cite[\S2.5, Proposition~2.6 and
Theorem~3.1]{GeckFiniteCellular}. The subspaces of $J_\C$
on two-sided cells are mutually annihilating ideals. The
basis vectors of label $\la$ are constant combinations
of $c_w$ supported where $t_{w^{-1}}$ acts nontrivially
in the corresponding simple of $J_\C$. The generic
cell module has the corresponding ordinary label, and
multiplication is cellular modulo terms of strictly larger
$\mathbf a$-value. Here $\mathbf a(w)$ is Lusztig's bound
on the degrees of the KL structure constants at $w$.
It is constant on a two-sided cell and strictly increases
on passage to a strictly lower cell by P4 and P11.
By P9, comparable elements in the left preorder that lie
in a common two-sided cell are in the same left cell.
These are the properties of the asymptotic construction
used in Corollary~\ref{cor:geck}.

\subsection{Regular surfaces and contact orders}\label{subsec:regular}
A regular local ring is factorial
\cite[Tag 0AG0]{Stacks}. For the study of curves, an ideal on a regular surface
supported at finitely many closed points, in the sense that
its quotient is so supported, becomes invertible after
finitely many point blowups \cite[Tag 0AHH]{Stacks}.
A point blowup replaces the centre by a line of tangent
directions. In local coordinates $X,Y$ its two charts use
$X,Y/X$ and $X/Y,Y$. The order of contact of a curve with
a smooth divisor is the order of a local equation along
the curve. These notions apply also to the spectrum of
$\C[[X,Y]]$.

\subsection{Initial forms and residual flags}\label{subsec:leading}
Write $S=\C[[X,Y]]$, $\mm=(X,Y)$.  A formal arc or curve is a local
map $\gamma:S\to\C[[u]]$ with at least one of $X(u),Y(u)$
nonzero.  We set $\ord_u 0=\infty$, write $h$ for the smaller
order and $[x:y]$ for the projective class of the two coefficients
in degree $h$.  For an ideal $I$ the order $\ord_\mm I$ is
the largest $b$ such that $I\subseteq\mm^b$, with the analogous
convention for $\ord_u\gamma(I)$.
For an $N\times N$ matrix $G$ over $S$ with nonzero
determinant, let $I_k(G)$ be the ideal of its $k$-rowed
minors, with $I_0=S$. Put
\[
 b_k=\ord_\mm I_k(G)=
       \min_{f\text{ a }k\text{-minor}}\ord_\mm f .
\]
Write $H_k(X,Y)$ for the degree-$b_k$ homogeneous part
of the matrix $\bigwedge^k G$ in exterior bases. Define
\begin{equation}\label{eq:bad}
 E(G)=\bigcup_{k=1}^N
  \{[x:y]\in\PP^1(\C)\mid H_k(x,y)=0\}.
\end{equation}
The zero condition means simultaneous vanishing of every
entry. This is a finite set and is invariant under invertible
left and right basis changes over $S$.

\begin{lemma}[Leading minors, {\cite[Lemma~8.6 and proof]{ZJfull}}]\label{lem:leading}
Let $a_1(\gamma)\le\cdots\le a_N(\gamma)$ be the elementary
exponents of a curve on which $\det G$ is nonzero. Then
\begin{equation}\label{eq:minors}
 \sum_{j\le k} a_j(\gamma)=
    \ord_u\gamma(I_k(G))\ \ge\ h b_k .
\end{equation}
For a given $k$ equality holds precisely when
$H_k(x,y)\ne0$. Off $E(G)$ the exponents are
$h(b_k-b_{k-1})$. If $a_k(\gamma)<a_{k+1}(\gamma)$
and equality holds at $k$, the subspace belonging to the
larger exponents is
\begin{equation}\label{eq:kernel}
 \{v'\in\C^N\mid
 H_k(x,y)(v'\wedge v_2\wedge\cdots\wedge v_k)=0
                  \text{ for all }v_2,\ldots,v_k\in\C^N\}.
\end{equation}
\end{lemma}
\begin{proof}
For the single index formulation used here, take the $k$th
exterior power as in \cite[Lemma~8.6]{ZJfull}.  The least order
of its entries is the sum of the first $k$ elementary exponents
by Smith reduction.  Its coefficient in degree $hb_k$ is
$H_k(x,y)$.  At a strict gap the leading matrix in Smith bases
is supported only on the first $k$ indices, and the two
invertible basis changes enter only through their reductions.
The contraction kernel is therefore the indicated subspace.
\end{proof}

\section{Opposite filtrations on a wall}\label{sec:split}

Fix $0\le r<n$. Let $R_0=\Z[v^{\pm1}]$,
$R_2=R_0[1/2]$ and $K_0=\Q(v)$. Specialize $V=v^r$
and take the wall basis over $R_0$. For $r>0$ give the
two independent parameters the weights
\[
   a=(1,0),\qquad b=(r,\pm1)
\]
in the lexicographic order on $\Z^2$. Projection to the first
coordinate gives the two filtrations \eqref{eq:flag}. Write
$+$ for $d=r$ and $-$ for $d=r-1$. For $r=0$ the plus
filtration has $d=0$. We describe its opposite below.
We denote the specialized cell lattices and their forms
in the two data by $\Dl_\la^\pm$ and $\phi_\la^\pm$,
using the actual generic labels after specialization.

\begin{lemma}[Generic labels on the wall]\label{lem:spectra}
Over $K_0$ and over $\F_p(v)$ for every odd prime $p$ the
wall algebra is split semisimple, and each specialized
chamber lattice of label $\la$ affords $E_\la$.
\end{lemma}
\begin{proof}
Here $\rho=-q^r$ is never a power of the transcendental
$q=v^2$. Apply \eqref{eq:semisimple}. To track labels, invert
in $\RR$ all pairwise differences in the set
\[
 \{\rho q^j,q^j\mid -n<j<n\}.
\]
The joint projectors from Section~\ref{sec:pre} have
coefficients in this localization. The shape sums act on
the universal $\Dl^d_\la$ by $1$ for the matching label
and by $0$ otherwise. These identities hold first over the
fraction field, hence over the localization by freeness.
All inverted elements remain nonzero over the indicated
fields. The joint projectors again distinguish the tableaux,
so the labels survive. This is the interpolation argument of
\cite[Lemma~4.1]{ZJ} over the integral Laurent ring.
\end{proof}

At $r=0$ let $\sigma$ fix the $T_{s_i}$ and send
$T_t$ to $-T_t$. The relation $T_t^2=1$ makes this a
$*$-preserving automorphism. By the zero-weight description
it multiplies $c_w$ by the sign $(-1)^{\ell_t(w)}$, where
$\ell_t(w)$ is the number of occurrences of $t$ in a reduced
word. Thus it preserves the wall coordinate ideals and their
quotients. Use the image of the plus basis under $\sigma$ for
the minus filtration. Since $\sigma(Y_i)=-Y_i$, the generic
label of the image of the $(\alpha,\beta)$ layer is
$(\beta,\alpha)$, also in odd characteristic. Label this
second basis by its actual generic labels. Its order is
$\unlhd_0$ transported by the component interchange. This
construction realizes reversal of the infinitesimal weight
of $t$ on the zero wall.

For $U=M_\Ga$ let $\Lambda(U)$ be the set of its generic
constituents, with multiplicities $m_{\Ga\la}$. For
$U=A_\cc$ let $\Lambda(U)=\Lambda_\cc$ be the labels in its
generic ideal quotient. The same sets and multiplicities are
read off on either side by Lemma~\ref{lem:spectra} and
\eqref{eq:flag}. For a two-sided quotient each label occurs
once as a matrix block. For $\Ga\subseteq\cc$ we have
$\Lambda(M_\Ga)\subseteq\Lambda_\cc$ by refinement.

At positive weights, the equality of symbol multisets
on a family is the criterion of
\cite[Proposition~7.4]{GeckIancu}.  The next argument reads
the multiset directly on domino moves.  We need both the
ordering consequence for the two chambers and its counterpart
at weight zero.

\begin{lemma}[An invariant of the support]\label{lem:contents}
On $\Lambda_\cc$ the multiset of charged contents
$\{c_r(A)\mid A\in\la\}$ is constant, hence so is $F_r$.
Strict
comparison in the plus order forces strict increase of
$n_1$, and strict comparison in the minus order forces
strict decrease of $n_1$.
\end{lemma}
\begin{proof}
First, for any rank $d$ the function $F_{d+1/2}$ is strictly
increasing on strict comparisons for $\unlhd_d$. Use beta
length $2N+d+1$ in the inverse quotient. Adding a first
component box of ordinary content $x$ increases an even beta
number by $2$ to $2(N+d+1+x)$. The increase in the sum of
squares is $8(N+d+x)+4$. Adding a second component box
increases an odd beta number by $2$ to $2(N+x)+1$, giving
$8(N+x)$. Thus the sum of squares differs from
$8F_{d+1/2}$ by a constant at fixed size. The decreasing
beta lists have the same sum, and strict dominance strictly
increases their sum of squares. Indeed, summation by parts
expresses the difference as the sum of the differences of
proper partial sums times consecutive drops in the sum of
the two lists. Those drops are all positive.

Now let $r>0$. Use rank $r-1$, length $l=2N+r$, and
replace every beta number $b_i$ by $\lfloor b_i/2\rfloor$,
retaining multiplicities. For an open-cycle move in the
wall description, the removed end box $(i,j)$ has
$j+l-i$ odd. Its removal does not change the rounded number.
At the added box the new beta number is again odd, with the
same consequence. The rounded multiset is therefore constant
on a wall recording class. The lengths on the two runners
are $N+r$ and $N$. Subtracting the sum of squares of the
rounded core list from that of the rounded shape gives
\begin{equation}\label{eq:rounded}
                   2F_r(\la)+(2N-1)n ,
\end{equation}
since a box of charged content $j$ moves a runner entry
from $N+j-1$ to $N+j$. In fact the number of such boxes
is the increase from the core to the final list in the
number of entries at least $N+j$. Thus the full multiset
of charged contents is constant on every wall left cell
when the label is read in the lower chamber. The same holds on right cells
by inversion. Each chamber shape fibre is connected by
alternately changing the two tableaux. The join description
therefore gives constancy on the entire wall two-sided cell.

For $r=0$ use rank zero with length $2N$, now with the odd
runner first. Both runners have length $N$ and precisely the
odd coordinate sums change in the type $D$ moves. The same
threshold count and \eqref{eq:rounded} apply. In ranks at most three
the assertion follows directly from the component interchange
in Section~\ref{sec:pre}. This proves constancy also on that
axis.

Finally $F_{r+1/2}=F_r+n_1/2$ and
$F_{r-1/2}=F_r-n_1/2$. At zero the plus function on the
interchanged label is $F_0+(n-n_1)/2$. The assertions follow.
\end{proof}

\begin{example}[The three middle labels]\label{ex:middle}
For $n=2$ use the abbreviations
\[
 A=((2),\emp),\quad B=((1,1),\emp),\quad
 C=((1),(1)),\quad A'=(\emp,(2)),\quad B'=(\emp,(1,1)).
\]
At $r=1$ the middle two-sided cell has support
$\{A',C,B\}$. Indeed the defect-one symbol of $C$ has singles
$0,1,2$ for $N=1$.  Putting $2,1,0$ in the short row gives
$A',C,B$, respectively.  The two admissible swaps in
Section~\ref{subsec:symbol} join the three labels, and
Lemma~\ref{lem:contents} excludes the others.
The two shape orders on this support are opposite. The entries below give the reason.
\[
\begin{array}{c@{\qquad}rr@{\qquad}rrr}
\toprule
 \la & n_1& c&F_{1/2}&F_1&F_{3/2}\\
\midrule
 A'&0& 1&1&1&1\\
 C &1& 0&1/2&1&3/2\\
 B &2&-1&0&1&2\\
\bottomrule
\end{array}
\]
In the order $A',C,B$ the inverse quotients of rank one
are $(2,2,1),(3,1,1),(3,2)$, increasing in dominance.
At rank zero they are $(3,1),(2,2),(2,1,1)$, decreasing
in dominance.
\end{example}

The two filtrations and the constant change of coordinates
are those of \cite[\S5]{ZS}.  We use the opposite orders to
identify their individual sections with the same intersections
inside the given wall lattice.

\begin{theorem}[Integral splitting]\label{thm:split}
For $U=A_\cc$ or $M_\Ga$ over $R_2$ put
\[
 U[\la]=U\cap (K_0\otimes_{R_2} U)_\la ,
\]
where the subscript denotes the generic isotypic component,
using bimodules for $A_\cc$. Then
\[
 U=\bigoplus_{\la\in\Lambda(U)} U[\la].
\]
For either incident datum one has
\begin{align}
 A_\cc[\la]&\simeq
       \Dl_\la^\pm\otimes(\Dl_\la^\pm)^\circ ,
       \label{eq:splitA}\\
 M_\Ga[\la]&\simeq
       (\Dl_\la^\pm)^{\oplus m_{\Ga\la}} .
       \label{eq:splitM}
\end{align}
In \eqref{eq:splitA} the product and involution are
\eqref{eq:tensor} with form $\phi_\la^\pm$. Distinct
two-sided summands annihilate one another. The summand
$A_\cc[\la]$ acts on each indicated copy in
\eqref{eq:splitM} by
$(x\otimes y)z=\phi_\la^\pm(y,z)x$ and kills all other
summands. These decompositions and formulas extend to
every $R_2$-algebra.
\end{theorem}
\begin{proof}
Order $\Lambda_\cc$ by increasing $n_1$, breaking ties
arbitrarily. By Lemma~\ref{lem:contents} this order and its
reverse extend the restricted plus and minus orders,
respectively. They can be extended to linear extensions
on all labels. Indeed, adding the chosen comparisons between
members of a subset cannot create a cycle, as the intervening
paths in the original order already give comparisons on the
subset. Use the same orders for both $A_\cc$ and $M_\Ga$.
For the moment omit the zero sections of either fixed $U$.
Let $\la_1,\ldots,\la_s$ be its remaining plus labels, and
write $F_i^+,F_j^-$ for the resulting increasing flags.

Both flags are defined by constant integer sublattices in the
wall coordinates. To see this, work first over $R_0$.
The column spans for the chamber ideals are given in those
coordinates by constant integral matrices. Intersection
with a coordinate submodule, sum and projection can be
performed over $\Z$ and then extended to $R_0$ by flatness.
Moreover each term is a direct summand as an $R_0$-module
by the freeness of its successive quotients. Evaluating
$v=1$ exhibits the corresponding integer subgroup as a
direct summand with the same rank.

Consider the map of integer lattices underlying
\begin{equation}\label{eq:opposite}
              F_i^+\oplus F_{s-i}^-\longrightarrow U,
              \qquad (x,y)\longmapsto x+y .
\end{equation}
It is square. Over $\Q(v)$ the two terms have disjoint
constituents exhausting the module. Over $\F_p(v)$ for
$p$ odd the same holds by Lemma~\ref{lem:spectra} and the
base-change statement in \eqref{eq:flag}. Thus the
nonzero integer determinant has no odd prime divisor.
It is a unit in $R_2$. For every $i$ we now have
\[
 F_i^+=F_{i-1}^+\oplus
         \big(F_i^+\cap F_{s-i+1}^-\big).
\]
The intersection projects isomorphically onto the
corresponding sections of both flags. It is saturated and
has generic fibre exactly the $\la_i$-component, so equals
$U[\la_i]$. In particular the resulting sublattices are
independent of the choices of orders. This proves the
direct sum and the asserted module identifications.

For the product, both flags on $A_\cc$ are flags of
$*$-stable ideals. Their intersections are ideals and
the product of distinct ones lies in their zero intersection.
Projection to the chamber layer in \eqref{eq:flag} gives
\eqref{eq:tensor}. The action on $M_\Ga$ factors through
$A_\cc$ on restriction to $I_\cc^+$, because any term of
$I_\cc^- I_\Ga^+$ lies strictly below $\Ga$ in the left
preorder. On the generic fibre only matching blocks act,
so this vanishing holds integrally by torsion-freeness.
For the matching block take a representative in
$I_\cc^+\cap H_j$ at the position of $\la$ in the full
chamber chain. Its image in $H_j/H_{j-1}$ acts on each
copy of the chamber module by the cellular multiplication
rule. Indeed the left section is an $\HH$-module
isomorphism in \eqref{eq:flag}, and $H_{j-1}$ annihilates
$\Dl_\la^\pm$. Projecting the two intersections onto their
sections proves the action formula. All splittings are
defined before the last scalar extension.
\end{proof}

The statement after extension of scalars refers to the
displayed summands. Two such summands can have common
composition factors in the special fibre. They need not
be cut out by central idempotents of the specialized
Hecke algebra.

\begin{example}[The prime $2$]\label{ex:prime}
In Example~\ref{ex:middle} take $\Ga=\{s,ts,sts\}$, where
$s=s_1$. Write $x,y,w$ for the images of $c_s,c_{ts},c_{sts}$
and put $k=v+v^{-1}$. Applying $\dagger$ to
\cite[Example~5.4]{ZS} gives
\[
\begin{array}{c|ccc}
 &x&y&w\\\hline
 c_s&kx&x+w&kw\\
 c_t&y&ky&y
\end{array}
\qquad
\begin{array}{ll}
 F_1^+=R_0y+R_0(x+w),&\la=C,\\
 F_1^-=R_0(x-w),&\la=B .
\end{array}
\]
Indeed $c_s c_t c_s=c_{sts}+c_s$ on the wall. On the
minus side the corrected singleton is
$c_s c_t c_s-2c_s=w-x$. The determinant of these three
generators is $\pm2$. A splitting of the plus extension
over $R_0$ would lift the class of $x$ to
$x+Ay+B_0(x+w)$ killed by $c_t$. It would require
$1+kA+2B_0=0$, impossible at $v=1$ over $\Z$.
Over $R_2$ the lift is $(x-w)/2$.

The diagram records the two complementary summands after
inverting $2$.
\begin{center}
\begin{tikzpicture}[>=Stealth, every node/.style={font=\small}]
 \node (bot) at (0,0) {$0$};
 \node (l) at (-2.45,1.1) {$R_2y+R_2(x+w)$};
 \node (r) at (2.45,1.1) {$R_2(x-w)$};
 \node (top) at (0,2.2) {$M_\Ga$};
 \draw[->] (bot)--node[above left] {$+$} (l);
 \draw[->] (l)--(top);
 \draw[->] (bot)--node[above right] {$-$} (r);
 \draw[->] (r)--(top);
 \node at (0,1.1) {$\oplus$};
\end{tikzpicture}
\end{center}
\end{example}

\section{The filtration defined by the wall action}\label{sec:intrinsic}

Let $R$ be a DVR over $R_2$ with uniformizer $u$ and split
semisimple generic Hecke algebra. We use the same letters
for the cell quotients over $R$.

The product on the quotient provides a way to fix the
relative scales of its constituents.  On the left module
we test every operator in the quotient.  On the quotient
itself we use multiplication from both sides.

\begin{definition}\label{def:intrinsic}
For a wall left cell $\Ga\subseteq\cc$ define
\[
 \begin{split}
 M_\Ga(i)&=\{x\in M_\Ga\mid A_\cc x\subseteq u^i M_\Ga\},\\
 A_\cc(i)&=\{x\in A_\cc\mid A_\cc x A_\cc\subseteq u^i A_\cc\}.
 \end{split}
\]
The wall Jantzen filtrations $J^i\red M_\Ga,J^i\red A_\cc$
are the images of these lattices under reduction. Use
$x A_\cc$ for a right cell. The second test means that
$axb\in u^i A_\cc$ for every $a,b\in A_\cc$.
\end{definition}

The action of $\HH_R$ on either side of $A_\cc$ preserves
$A_\cc$. This gives submodules and subbimodules in the
definition. For instance $a(hx)=(ah)x$ on $M_\Ga$. Using
the image under reduction is essential, since the quotient
$M_\Ga(i)/uM_\Ga(i)$ would have constant dimension.

\begin{proposition}[Reduction to ordinary forms]\label{prop:reduce}
For the splitting of Theorem~\ref{thm:split} and either choice
of chamber forms, one has
\begin{align}
 J^i\red M_\Ga&=
       \bigoplus_\la (J^i\red{\Dl}_\la)^{\oplus m_{\Ga\la}},
            \label{eq:reduce1}\\
 J^i\red A_\cc&=
 \bigoplus_{\la\in\Lambda_\cc}
 \ \sum_{\substack{b,c\ge0\\b+c=i}}
        J^b\red{\Dl}_\la\otimes(J^c\red{\Dl}_\la)^\circ .
            \label{eq:reduce2}
\end{align}
In particular the wall filtrations are finite. In
\eqref{eq:reduce2} the associated graded is the direct sum
of the tensor products of the corresponding graded pieces
in total degree $i$.
\end{proposition}
\begin{proof}
In a single copy of a left summand, the test on all tensors
$x\otimes y$ reads $\phi_\la(y,z)x\in u^i\Dl_\la$
for all $x,y$. Taking a basis vector for $x$ gives exactly
\eqref{eq:preimage}. The same argument applies coordinatewise
to multiple copies. For $X=\sum_j x_j\otimes y_j$ in a
two-sided summand the product on both sides is
\[
 (a\otimes b)X(c\otimes d)
  =\left(\sum_j\phi_\la(b,x_j)\phi_\la(y_j,c)\right)a\otimes d.
\]
Thus the relevant map is the tensor of the two Gram maps.
In Smith bases the exponents are the pairwise sums of the
original exponents. This proves the second formula.
For the associated graded, tensoring representatives gives
a natural surjection from the sum of the products of layers.
The Smith bases give equality of dimensions, proving it
is an isomorphism of bimodules.
\end{proof}

In particular, for each fixed label the elementary
exponents are independent of the side. One way to see this
directly is to identify the two presentations of the same
algebra $A_\cc[\la]$. On the generic fibre their
identification is a tensor of left and right intertwiners
because the underlying split matrix bimodule is simple.
Tensor lattice rigidity gives integral isomorphisms.
The product \eqref{eq:tensor} then identifies the pairings.
For a symmetric cellular presentation the two maps, after
identifying right modules by $*$, differ by a generic scalar.
Both are invertible over $R$, so that scalar is a unit.

\begin{corollary}[Comparison with Geck's forms]\label{cor:geck}
On a positive wall over $R_2$, Geck's cellular
sections, labelled by their generic simples, give the same
two-sided summands as \eqref{eq:splitA}. On specialization
to $R$ as above over $\C$, their pairings give the same
filtered cell modules.
\end{corollary}
\begin{proof}
We spell out this consequence of
\cite[Theorem~3.1]{GeckFiniteCellular} and
\cite[Theorem~5.5]{GeckLeading}.  The good coefficient
condition holds over $R_2$ by Section~\ref{subsec:geck}.
The support assertion there implies that
the basis vectors for a fixed Geck label are supported
in one two-sided cell. Indeed a simple of the asymptotic
algebra is supported on a single direct ideal. Since the
basis change is invertible, the vectors supported on a
given cell give a basis of its coordinate span. On passage
to $A_\cc$ the strictly larger $\mathbf a$-values occurring
in the cellular formula disappear. Both left and right
multiplication therefore preserve each Geck label span
in this quotient. It is a direct summand and its generic
bimodule is the prescribed matrix block. Saturation identifies
it with $A_\cc[\la]$. Multiplication gives the Geck form.
Apply the preceding tensor comparison over $R$.
\end{proof}

This argument also recovers the existence of a positive-wall
splitting for the left quotients.  By P9 the coordinate
span of each left cell in $A_\cc$ is a left summand.  The
generic central projections preserve the integral bimodule
by the corollary and preserve each left summand over $K_0$.
Intersecting with the coordinate lattice shows that they
preserve its integral form.  The opposite-filtration proof
in Section~\ref{sec:split} additionally identifies the two
incident pairings by the projections onto their original
sections.  It applies at $r=0$ as well.

Unless a different field is specified, the residue field
from now on is $\C$.
If $D_\mu$ runs through the surviving simples, set
\[
 p_{\la\mu}(z)=\sum_{i\ge0}
  [\grJ^i\red{\Dl}_\la:D_\mu]z^i,\qquad
 B_\la(z)=\sum_\mu(\dim D_\mu)p_{\la\mu}(z).
\]
For a single open-chamber lattice these dimension and
determinant comparisons are those of \cite[Corollary~8.3]{ZJ}.
Only the chamber calculation $p_{\la\mu}=P_{\la\mu}$
remains for the layer formulas of Theorem~\ref{thm:main}.
In fact Proposition~\ref{prop:reduce} gives them with $p$
in place of $P$ by exactness of tensor product over a field.
A tensor of two simple modules for the two factors over $\C$
is a simple bimodule. Consequently semisimplicity of the
chamber layers suffices for both assertions.

\begin{corollary}[Elementary divisors and the sum formula]\label{cor:smith}
The coefficient $[z^i]B_\la$ counts the elementary exponents
equal to $i$ in the cellular Gram matrix. The polynomials
counting the exponents of the wall action tests on
$M_\Ga$ and $A_\cc$ are respectively
\[
        \sum_\la m_{\Ga\la} B_\la(z),\qquad
        \sum_{\la\in\Lambda_\cc} B_\la(z)^2 .
\]
Here the tests are the maps $x\mapsto(a\mapsto ax)$ and
$x\mapsto(a\otimes b\mapsto axb)$ into the corresponding
free Hom spaces. In the Grothendieck group, where brackets
denote classes, one has
\[
 \sum_{i>0}[J^i\red M_\Ga]=
 \sum_{\la,\mu}m_{\Ga\la}p'_{\la\mu}(1)[D_\mu],
 \qquad
 \ord_u\det(\phi_\la)= B'_\la(1).
\]
\end{corollary}
\begin{proof}
The action tests are injective on the generic fibre.
The Smith basis argument of \eqref{eq:preimage} also applies
to these rectangular maps. Count dimensions in
\eqref{eq:reduce1}--\eqref{eq:reduce2}. Each layer in degree
$i$ occurs $i$ times in the sum of the positive terms of
the filtration. For the determinant one sums the exponents.
\end{proof}

\begin{example}[Different degrees on the same cell]\label{ex:bimodule}
Suppose a two-dimensional constituent has elementary
exponents $0,1$. On its two-sided block the two tests
of Definition~\ref{def:intrinsic} on the left and the
right combine to give $1+2z+z^2$. Testing just by left
multiplication would give $2+2z$. For this pair of exponents one can take
$\diag(1,u)$.  A cell with precisely these exponents
will occur in the rank-two calculation of
Section~\ref{sec:even}.
\end{example}

\begin{example}[The zero wall in rank one]\label{ex:rzero}
Let $n=1$ and $b=0$.  There is one cell, and both quotients
are the full algebra $R_0[T_t]/(T_t^2-1)$.  The two chamber
orders are exchanged by $T_t\mapsto-T_t$.  Their rank-one
summands over $R_2$ are generated by
\[
                e_+=(1+T_t)/2,\qquad e_-=(1-T_t)/2.
\]
The two generators $1+T_t$ and $1-T_t$ have determinant
$-2$ in the basis $1,T_t$.  Multiplication by the unit
shows directly that both filtrations on the wall have
only degree zero.  Thus the integral index and the degrees
of the residual layers are distinct pieces of information.
\end{example}

\section{A common affine cover and even root order}\label{sec:even}

The weight ratio determines the cell basis, while the
logarithmic slope of the curve specifies the deformation of
a standard module.  The radial multiplicity formula in
\cite[Theorem~1.1(2)]{ZJfull} permits independent choices
in a charge interval.  To compare the resulting filtrations
as subspaces we construct the intertwining maps over the
surface.  Their reductions will then be independent of the
line used for specialization.

\subsection{A comparison over a factorial ring}
Let $S$ be a Noetherian unique factorization domain with
fraction field $K$. The next two statements extend the
DVR comparisons of \cite[Lemma~3.1 and Theorem~3.3]{ZJ}.

\begin{lemma}\label{lem:ufd}
Suppose that two tensor presentations of a free bimodule
over a finite free $S$-algebra have products as in
\eqref{eq:tensor}, allowing different left and right
lattices. Assume the lattices are free and that generically
both presentations are the same split matrix block with
its simple left and right modules. An algebra and bimodule
identification of the presentations factors as integral
isomorphisms of the two lattices identifying their pairings.
It suffices for the identification to be given generically
and to identify the tensor lattices at all height-one
localizations of $S$.
\end{lemma}
\begin{proof}
Choose rational intertwiners $f,g$ of the simple factors.
Their tensor is the given map up to a scalar by simplicity
of the matrix bimodule. Absorb the scalar in $f$. For each
irreducible $\pi$ the local ring $S_{(\pi)}$ is a DVR.
By \cite[Lemma~3.1]{ZJ} there is an integer $b_\pi$ such
that $\pi^{-b_\pi}f$ and $\pi^{b_\pi}g$ are lattice
isomorphisms there. Only finitely many $b_\pi$ are nonzero,
as is seen from the entries of the maps and their inverses.
Rescale by $\prod_\pi\pi^{-b_\pi}$ on the left and by its
inverse on the right, taking one representative per prime.
The four matrices of the resulting maps and inverses have
entries in $\bigcap_\pi S_{(\pi)}=S$. In the multiplication
formula, cancellation of a nonzero outer tensor identifies
the two pairings.
\end{proof}

\begin{corollary}\label{cor:surface}
The pairing comparison \eqref{eq:transfer} can be made
over a regular local ring of dimension two when the same
generic-label and common-order hypotheses hold there.
The resulting maps identify the filtrations over every
DVR obtained by scalar extension for which the pairings
are generically perfect.
\end{corollary}
\begin{proof}
Choose the common chain and take corners of the heredity
ideals. Their successive quotients are tensor products of
the corner of a standard and the dual of the corner of a
costandard, free over the local ring. Thus these ideals
and the cellular ideals are saturated. They have the
same generic matrix blocks at each step and so coincide.
The product of a heredity section uses the normalized
standard--costandard map, as in the proof of
\cite[Theorem~3.3]{ZJ}. Apply Lemma~\ref{lem:ufd} to its
corner and the cellular section, using factoriality of a
regular local ring. All the modules and quotients in the
chains are free. After any indicated base change the maps
still identify the pairings. For a standard map $f$,
$\ep f(x)=f(x)$ for $x\in\ep\mathsf\Delta$, and
$u^i\mathsf\nabla\cap\ep\mathsf\nabla=u^i\ep\mathsf\nabla$.
Taking the corner therefore commutes with the preimage
test and with reduction. This proves the assertion.
\end{proof}

\subsection{The two independent parameters}
Take $e\ge2$, $m\in\Z$, and a nonnegative chamber rank $d$
satisfying
\begin{equation}\label{eq:interval}
                      m\le d<m+e .
\end{equation}
For the moment take $\zeta=\exp(2\pi\ii/e)$. Write $S_0$
for the local ring $\C\{U,W\}$ of holomorphic germs at zero.
In the notation of \eqref{eq:affparams}, put
\[
 \kappa=-e+U,\qquad \tau=(W,0),\qquad
 q=q_A,\qquad \rho=Q_{A,1}/Q_{A,2}.
\]
Near zero these have logarithmic coordinates
\begin{equation}\label{eq:logs}
 X=\log(q/\zeta)=\frac{2\pi\ii\,U}{e(e-U)},\qquad
 Y=\log(\rho/\zeta^m)=mX+\frac{2\pi\ii\,W}{e-U}.
\end{equation}
The linear part is invertible. Thus the completed ring is
$S=\C[[X,Y]]$. We choose square roots $v^2=q$, $V^2=-\rho$
with fixed constant terms, already over $S_0$.

\begin{proposition}[Simultaneous comparison]\label{prop:common}
For every $d$ satisfying \eqref{eq:interval}, the BJ
pairing over $S_0$ is identified with the corner of the
same standard--costandard pairing of label $\la^\star$.
The left and right maps can be chosen before restricting
to any curve. In particular the surviving labels are
$\B_e^{(m,0)}(n)$.
\end{proposition}
\begin{proof}
Take the finite affine category with parameters above.
The two-dimensional analytic ring and the two block sizes
meet the hypotheses in Section~\ref{sec:pre}. Choose a
projective generator $P$ containing $T_n$ as a summand.
Let $B=\End(P)^{\rm op}$ and let $\ep$ project to that
summand. The cyclotomic action gives
\[
 \HH(q_A;Q_{A,1},Q_{A,2})\longrightarrow
                \End(T_n)^{\rm op}=\ep B\ep ,
\]
where the notation on the left specifies both cyclotomic
roots. Its reduction is an isomorphism by
\cite[Corollary~5.38]{RSVV}. The source is free by the
Ariki--Koike basis and the target is finite free by
projectivity, with the required Hom base change. The map
is therefore invertible over $S_0$ by Nakayama's lemma
and equality of ranks.

For clarity, pass first to roots
$U_1'=Q_{A,2}^{-1},U_2'=Q_{A,1}^{-1}$ by the
Iwahori--Matsumoto map
\[
        g_i\longmapsto -q_Ag_i^{-1},\qquad
        X_j^{\rm aff}\longmapsto(X_j^{\rm aff})^{-1},
\]
where $X_j^{\rm aff}$ denotes the affine Murphy operator.
Then identify our algebra with the latter presentation by
$g_i\mapsto g_i$, $Y_j\mapsto (U_2')^{-1}X_j^{\rm aff}$.
The ratio of the new roots is $Q_{A,1}/Q_{A,2}$. Inversion
of contents and reversal of the components give
$\la^\star\mapsto\la$. This is the dictionary of
\cite[\S6.2]{RSVV} and \cite[\S4.2]{ZJ}.

We check the generic labels on this ring. Cross-block
expressions $W-j\kappa=je+W-jU$ are nonconstant for every
integer $j$, as are the nonzero translates within one
block involving a nonzero multiple of $\kappa$. Thus the
generic integral real roots are precisely the Levi roots.
The linkage argument of \cite[proof of Proposition~5.22]{RSVV}
gives a split semisimple category. The eigenvalues at
successive addable boxes are separated, since $q$ is
nonconstant and $\rho$ is independent of $q$ by
\eqref{eq:logs}. Applying the successive eigenvalue
functors to the vacuum gives the paths of standard
bitableaux. Their joint projectors select exactly the
generic block of the indicated shape. Every standard
is seen, and after the above identification its corner
has the required label.

For the order choose a reference number $x=d+1/2$,
independent of the curve to be studied. Then $0<x-m<e$.
In \eqref{eq:matching} the content difference is either
at most $-e$, or zero with $p(A)\ge p(B)$. Adding $x-m$
to the contents of component one gives $c_x(A)\le c_x(B)$
in both cases. Thus
\[
 [\red{\mathsf\Delta}_{\la^\star}:\mathsf L_{\mu^\star}]
       \ne0\quad\Longrightarrow\quad \la\unlhd_d\mu.
\]
An increasing linear extension of $\unlhd_d$ removes
maximal BGG weights first. Apply Corollary~\ref{cor:surface}.
In particular the simple labelling is read at the common
residue point. It agrees with $\B_e^{(m,0)}(n)$ by the
open-chamber result at slope $x$, since the residual
cellular basis, form and algebra depend only on the
constant terms for this fixed datum.
\end{proof}

\subsection{The relative direction}

\begin{theorem}[One residual flag in the charge interval]\label{thm:even}
Let $d$ satisfy \eqref{eq:interval}. For each rational
$\theta$ with $m<\theta<m+e$, use the same BJ datum of rank
$d$ and specialize
\begin{equation}\label{eq:ray}
              q=\zeta(1+u),\qquad
              \rho=\zeta^m(1+u)^\theta .
\end{equation}
The resulting subspaces $J^i\red{\Dl}^d_\la$ are independent
of $\theta$. Their layers are semisimple and
\[
 \sum_i[\grJ^i\red{\Dl}^d_\la:D_\mu]z^i
             =d^{(m,0)}_{\la\mu}(z)
       \quad\bigl(\mu\in\B_e^{(m,0)}(n)\bigr).
\]
The numerical formula and semisimplicity are those of
\cite[Theorem~1.1(2)]{ZJfull}.  The subspace assertion
includes integral $\theta$, in particular $\theta=0$ if
$m<0<m+e$.
\end{theorem}
\begin{proof}
Take integers $0<D<C$ with $D/C=(\theta-m)/e$ and put
$U=Cw$, $W=Dw$. By \eqref{eq:logs} one has $Y=\theta X$
identically, and $u=\exp(X)-1$ has order one in $w$.
The generic cyclotomic parameters are separated. Indeed
$\rho=q^j$ on this line would imply both $j=\theta$ and
$j\equiv m\bmod e$, impossible in the open interval.
On the affine side the cross-block expressions are
$je+(D-jC)w$, nonconstant for all $j\in\Z$. This verifies
generic separation also at every integral slope in question.

We detail the specialization of the comparison, since a
line in the parameter surface is a nonflat base change.
Take the analytic line ring $\C\{w\}$ first. Affine standards
are parabolically induced, hence their weight spaces and
those of their restricted duals commute with restriction
to this line by the Poincar\'e--Birkhoff--Witt basis and
finite free weight spaces. A finite standard filtration
therefore restricts to a standard filtration, with exactness
checked weight by weight. Its factors remain in the finite
ideal of \cite[Lemma~5.15 and \S5.5]{RSVV}. In particular
the restriction of $P$ is standard-filtered and has the
same projective generator at the closed point. It is a
projective generator of the line category by
\cite[Propositions~2.1 and~2.4(c)]{RSVV}. Indeed, in a finite
algebra realization the standard filtration makes it free
over the local base, and all projective covers occur by
reduction. For $P$ and the modules $P,\mathsf\Delta,
\mathsf\nabla$, the natural maps on Hom from $P$ after
restriction are isomorphisms. Both sides are free and
their reductions are the same Hom by
\cite[Proposition~2.4(b),(d)]{RSVV}, applied on the surface
and the line separately. The same argument for Hom from a
standard to its costandard identifies the generators up
to a unit. This gives exactly the line pairing in the
base-changed algebra. Completion of the finite free data is
flat. We use the idempotent and the Hecke action already
chosen on the surface throughout this restriction.

We verify the residual weight condition of
\cite[\S6.3]{ZJ}. The two lists in Section~\ref{sec:pre}
are integral at $w=0$ and strictly decreasing within each
Levi block. If the extreme entries $a'<b'$ differ by more
than $e$, replace them by $a'+e,b'-e$. This affine
translation preserves the trace and decreases the sum of
squares by $2e(b'-a'-e)$. Repeating and sorting in
nondecreasing order gives the closed antidominant alcove
at shifted level $-e$. Trace-zero projection preserves the
integral coroot pairings. Strict decrease in the two blocks
gives the required Levi regularity, while the alcove
representative may have a nontrivial stabilizer.

The finite trace-zero change is $D$ times the $M$th finite
fundamental weight, and the shifted level changes by $C$.
On the derived affine Cartan the direction is therefore
\begin{equation}\label{eq:direction}
               \eta=(C-D)\omega_0+D\omega_M .
\end{equation}
Its two non-Levi coroot values are positive integers.
By the comparison in \cite[\S6.3]{ZJ}, shifting the
derivation by a scalar series leaves the canonical map
unchanged.  Signs on the loop-degree spaces intertwine
the dualities, and the trace part contributes the perfect
form described in Section~\ref{subsec:affinput}.
These comparisons use $0<D<C$ and the nonzero residual
level. The relative-direction theorem quoted in
Section~\ref{sec:pre} gives the radical filtration of the
residual standard. A finite Serre ideal containing that
standard contains its subobjects and quotients, so computing
these radicals in the ideal gives the same subobjects.

Under the fixed residual identification of
Proposition~\ref{prop:common} we have proved the equality
of subspaces
\begin{equation}\label{eq:fixed}
 J^i\red{\Dl}^d_\la=
       \ep\,\rad^i\red{\mathsf\Delta}_{\la^\star}.
\end{equation}
The right side is independent of $C,D$. The radical
layers of the standard are semisimple and the corner
functor is exact, carrying the surviving simples to the
corresponding $D_\mu$. The labelled graded multiplicity
formula from Section~\ref{sec:pre} completes the proof
for $\zeta=\exp(2\pi\ii/e)$. For another primitive root
apply a field automorphism of $\C$ carrying this root to
the prescribed one, coefficientwise on the normalized
series \eqref{eq:ray}. The powers have rational exponents.
Square-root choices can also be transported, or fixed at
the outset by analytic square roots. All assertions about
the residual subspaces and multiplicities are preserved.
\end{proof}

\begin{corollary}[Even order on a weight wall]\label{cor:even}
If $e$ is even and $m=r-e/2$, both adjacent positive
chambers give the coefficient matrix $P$ on the wall.
For $r=0$ this holds for the plus datum and hence for the
second datum with its actual generic labels. In all cases
the direction can be taken to be $\omega_0+\omega_M$.
\end{corollary}
\begin{proof}
One has $m\le r-1<r<m+e$. At slope $\theta=r$ the
parameters are exactly \eqref{eq:sign} and $D/C=1/2$.
Choose $C=2,D=1$. Apply Theorem~\ref{thm:even} and the
pairing identification after Proposition~\ref{prop:reduce}.
\end{proof}

\begin{center}
\begin{tikzpicture}[>=Stealth, x=1.22cm,y=0.82cm,every node/.style={font=\small}]
 \draw[->] (-3.85,0)--(3.95,0) node[right] {$\theta$};
 \draw[very thick] (-3,0)--(3,0);
 \foreach \x/\txt in {-3/{m},-1/{r-1},0/{r},1/{r+1},3/{m+e}} {
    \draw (\x,.10)--(\x,-.10) node[below=2pt] {$\txt$};}
 \foreach \x in {-3,3}{\draw[fill=white] (\x,0) circle[radius=2.8pt];}
 \fill (0,0) circle[radius=2.1pt];
 \draw[->] (-1.75,1.05) node[above] {rank $r-1$} --(-.5,.16);
 \draw[->] (1.75,1.05) node[above] {rank $r$} --(.5,.16);
 \node at (0,-1.17) {$e=6,\quad \rho_0=\zeta^{r-3}$};
 \node[align=left,anchor=west] at (4.22,0)
  {Arrows indicate\\reference slopes.\\The dot marks\\the weight wall.};
\end{tikzpicture}
\end{center}

\subsection{A rank-two calculation}
In the upper chamber of Example~\ref{ex:middle} set
\[
 S_1=v-T_s,\quad T_1=V-T_t,\quad
 k=v+v^{-1},\quad l=V+V^{-1},\quad
 d_0=V/v+v/V,\quad p_0=vV+(vV)^{-1}.
\]
Then $kl=d_0+p_0$. The lower chamber is obtained by
exchanging the generators, the two parameters and the
labels $B,A'$. For the upper chamber, the basis and the
Gram matrices are
\begin{equation}\label{eq:grams}
\begin{array}{c@{\quad}l@{\qquad}c@{\qquad}c}
\toprule
\la& \text{basis elements}& G_\la&\det G_\la\\
\midrule
 A&1&1&1\\
 B&S_1&k&k\\
 C&
 \begin{pmatrix}T_1&T_1S_1\\S_1T_1&S_1T_1S_1\end{pmatrix}&
 \begin{pmatrix}l&d_0\\d_0&kd_0\end{pmatrix}&d_0p_0\\[3pt]
 A'&T_1S_1T_1-d_0T_1&-d_0 l&-d_0l\\
 B'&S_1T_1S_1T_1-d_0S_1T_1&klp_0&klp_0\\
\bottomrule
\end{array}
\end{equation}
The correction $d_0T_1$ on $tst$ is the dagger transform
of the rank-two identity in \cite[Example~10.1]{ZOrder}.
The $sts$ word needs no correction by bar invariance and
triangularity.  Compare the corresponding chamber calculation
in \cite[\S8]{ZJfull}. For the longest word use the
braid relation to interchange the two reduced expressions.
Writing $L=T_1S_1T_1-d_0T_1$ gives
$S_1L=LS_1=c_{w_0}$, $T_1L=LT_1=lL$.
Thus $L^2=-d_0lL$ modulo $c_{w_0}$.
On the lowest ideal both generators act by $k,l$,
respectively, giving $kl(kl-d_0)$.
For the middle label use $T_1S_1T_1=d_0T_1$ modulo the
two lower labels together with $S_1^2=kS_1$, $T_1^2=lT_1$.
This also recovers the wall pairing of
\cite[Example~6.14]{ZS}.

\begin{example}[Order four]\label{ex:e4}
On $V=v$ one has $l=k$, $d_0=2$ and $p_0=q+q^{-1}$.
At $\zeta=\ii$ the last factor has order one in $u$.
The exponents on $C$ are $0,1$. In its indicated basis
$e_1,e_2$ the actions are
\[
 S_1e_1=e_2,\quad S_1e_2=k e_2,\qquad
 T_1e_1=k e_1,\quad T_1e_2=2e_1 .
\]
Modulo $u$ one has $k^2=2$, so the radical is the line
$\C(e_2-ke_1)$ of type $D_A$. On the quotient the
generators act by $k,k$, identifying it with the
specialization of $B'$. Since the form on $B'$ has
order one, the complete table is
\[
\begin{array}{c|rrrr}
 &D_A&D_B&D_C&D_{A'}\\\hline
 A &1&0&0&0\\
 B &0&1&0&0\\
 C &z&0&1&0\\
 A'&0&0&0&1\\
 B'&0&0&z&0
\end{array}
\]
One can also read the two nontrivial columns from the
charge $(-1,0)$, by adding nodes of residues $3,0$ in
the two possible orders. The whole left cell
$\{s,ts,sts\}$ has degree-zero layer $D_C\oplus D_B$
and degree-one layer $D_A$.
\end{example}

\begin{example}[Order two]\label{ex:e2}
With $r=1$, $\zeta=-1$ the factor $k$ has order one and
$p_0$ is a unit. The middle form is invertible. The two
simples are $D_A$ and the two-dimensional $D_C$.
On every one-dimensional specialization $S_1,T_1$ act
by zero. The five rows for $A,B,C,A',B'$ in the two
columns are therefore
\[
           (1,0),\quad (z,0),\quad (0,1),\quad
           (z,0),\quad (z^2,0).
\]
Thus the lowest singleton lies entirely in degree two,
although its unfiltered specialization is isomorphic to
the highest singleton.
\end{example}

\section{Separated roots and odd order}\label{sec:odd}

We work over $R=\C[[u]]$. Assume that the constant term
$\rho_0$ is outside $\zeta^\Z$ and $q$ is nonconstant with
$q(0)=\zeta$. The generic $q$ is then transcendental over
$\C$. The two sets of eigenvalues $\rho q^j$ and $q^j$
have unit cross differences for all integers $j$. For the
wall these hypotheses hold at every odd $e$ on the curve
$q=\zeta(1+u)$. Wada's product formula
\cite[Theorem~3.5]{WadaJantzen} gives the factorization
of the Jantzen multiplicities for the cyclotomic Specht
modules with matching component sizes. For the BJ modules
we will need a comparison of the integral forms themselves
and a single choice of maps as the parameters vary.

\subsection{One-component forms}
For $j\ge0$ use a type $A$ cellular datum with dominance
order and the generic partition labels in which a row is
the trivial representation. Denote its cell lattices
by $S_\alpha$. It can be obtained by the quotient in the
following proof. The pairing comparison in
Section~\ref{sec:pre} makes the choice immaterial among
data with the same labels and lower order.

\begin{lemma}\label{lem:typeA}
For $e\ge2$ and $q=\zeta(1+u)$ the surviving labels in
size $j$ are $\B_e(j)$. The layer polynomials of $S_\alpha$
are $\dA_{\alpha\gamma}(z)$ and all layers are semisimple.
\end{lemma}
\begin{proof}
We give the reduction to \cite[Theorem~1.1]{ZJ} to fix
the form and the direction of dominance.  For the related
type $A$ comparison with a Schur functor, see
\cite[Lemma~3.3 and Proposition~3.4]{WadaJantzen}. Size zero is
immediate. Choose $m'>2j$ divisible by $e$ and the
auxiliary parameters
\[
    d=m',\qquad q=\zeta(1+u),\qquad
    \rho=(1+u)^{m'+1/2}.
\]
This is an asymptotic chamber in size $j$. The quotient
by $Y_1=\rho$ is $\HHt_j$ by the presentation. Generically
it retains precisely the labels $(\alpha,\emp)$, since
every shape with nonempty second component has a standard
tableau starting there. The other labels form a lower set.
Its cellular span and the kernel of the quotient are both
saturated and agree generically, so coincide. The inherited
cellular structure uses dominance of $\alpha$ and retains
the same pairings. All composition factors of its modules
factor through the quotient. A nonzero cellular simple of
a deleted label cannot do so, since its own layer acts
nontrivially on it.

Use the separated-charge observation of
\cite[\S2.5]{Fayers}. For charge $(m',0)$, project to terms with empty second
component and forget that component. Up to size $j$ all
nodes of component one have greater charged content than
all nodes of component two. The projection consequently
commutes with every $f_i$ in these degrees, since a term
involving the second component can never project back
and $m'\in e\Z$. It sends the vacuum module onto the
one-component vacuum module degree by degree, intertwining
the bars because the vacuum is fixed and the $f_i$
generate. A canonical vector with leading second component
nonempty projects to a bar-invariant vector in the
$z\Z[z]$-span of the standard vectors, hence to zero.
Indeed expansion in the triangular canonical basis gives
coefficients in $z\Z[z]$ invariant under $z\mapsto z^{-1}$,
all zero. A surviving leading term projects to the
canonical vector with that label by the same triangular
argument. Surjectivity supplies all such vectors. The
open-chamber formula now gives the assertion, including
semisimplicity.
\end{proof}

\subsection{A self-adjoint full idempotent}
Call a Murphy eigenvalue of the form $\rho q^j$ colour
$1$ and one of the form $q^j$ colour $2$. At each position
the two products of linear factors for $-n<j<n$ are
coprime over $R$, with unit resultant. Their product
annihilates the Murphy operator by the generic eigenvalue
description and freeness. The Chinese remainder theorem
therefore gives complementary integral projections onto
the two colours. Products over all positions give
orthogonal self-adjoint idempotents $e_{\mathbf i}$ indexed
by words $\mathbf i\in\{1,2\}^n$. They sum to $1$.
For $a+b=n$ put
\[
 z_a=\sum_{\#1(\mathbf i)=a}e_{\mathbf i},\qquad
 f=e_{1^a2^b},
\]
where $\#1(\mathbf i)$ counts the letters $1$.
Here $a,b$ are component sizes. The sum $z_a$ is central
by its generic action on shapes.

The following realization of the separated equivalence
\cite[Theorems~1.6 and~4.7]{DM} keeps the idempotent
self-adjoint.  We include the integral calculation so that
the same maps can be used over the formal surface.

\begin{lemma}[Sorted corner]\label{lem:sorted}
The idempotent $f$ is full in $z_a\HH_R$, meaning that
$\HH_R f\HH_R=z_a\HH_R$. The natural map
\[
  \HHt_a\otimes_R\HHt_b\ \longrightarrow\
         f\HH_R f
\]
using the generators within the two consecutive intervals
is a $*$-algebra isomorphism. On generic simple modules
the nonzero images have labels $(\alpha,\beta)$ with
$|\alpha|=a$ and are the outer tensor products of the
type $A$ simples of these shapes.
\end{lemma}
\begin{proof}
Write $x=Y_i,y=Y_{i+1}$. Equations \eqref{eq:mixed}
show that $g_i$ commutes with symmetric polynomials in
$x,y$ and with the other positions. Thus it preserves
the direct sum for a word and its adjacent swap, and it
preserves a word with identical colours at these positions.
This can also be checked on the generic joint eigenlines
and then descended by freeness. On the sum for different
colours the operator $y-x$ has an inverse which is a
polynomial in $x,y$ on each word. Indeed the two-variable
quotient by the monic spectral polynomials for the prescribed
colours is finite free, and $y-x$ is invertible there
modulo $u$ by separation. Apply this to both words. The
intertwiner
\[
       \Phi_i=g_i-\frac{(q-1)y}{y-x}
\]
interchanges $x,y$, and direct multiplication with
\eqref{eq:mixed} gives
\[
       \Phi_i^2=\frac{(qx-y)(x-qy)}{(x-y)^2}.
\]
Both numerator factors are invertible by the same argument.
Hence adjacent exchanges of unlike colours give equivalent
idempotents. Every word of count $a$ is obtained in this
way from the sorted word, proving fullness.

The within-interval generators commute with $f$, giving
the stated map. The corner of the Murphy subalgebra lies
in its image. In fact $Y_1 f=\rho f$ if $a>0$ and
$Y_{a+1}f=f$ if $b>0$, since the first box of each component
has content zero. These identities hold generically and
hence integrally. The recursion for the other $Y_i$ stays
within each interval.

We verify that the map is onto. By the Ariki--Koike basis
it suffices to treat $fg_w f$. Write $w=dh$ with
$h\in\WW_a\times\WW_b$ and $d$ of minimal length in
$w(\WW_a\times\WW_b)$, with lengths adding. A reduced
shuffle for $d$ acts from the sorted word by swaps of
unlike colours, reading the product from right to left.
If $d$ is nontrivial the product of the corresponding
intertwiners takes $f$ to a different word and is killed
on the left by $f$. Expand this product on the right of
$f$. Its leading term is $g_d f$. Every other term contains
fewer simple generators and polynomial Murphy factors.
At each step the correction can be chosen polynomial on
the prescribed intermediate word, since all intertwiners
to its right carry $f$ into that word. Move Murphy
polynomials to the left by \eqref{eq:mixed}, then reduce
the Hecke words. No length increases. Induction on length
now puts $fg_d f$ and hence $fg_w f$ in the image.

Generically the sorted weight space of $E_{(\alpha,\beta)}$
has the tableau basis with the first $a$ entries in
$\alpha$ and the rest in $\beta$. Its Murphy sequences,
after division by $\rho$ in the first interval, are
exactly the two ordinary tableau sequences. This gives
the stated labels and dimension $f^\alpha f^\beta$.
The generic corner thus has dimension
$\sum_{|\alpha|=a,|\beta|=b}(f^\alpha f^\beta)^2=a!b!$.
The surjection has torsion-free source of this rank and
zero kernel. Involution compatibility follows on the
generators.
\end{proof}

\begin{theorem}[Separated parameter formula]\label{thm:odd}
Suppose $\rho_0\notin\zeta^\Z$ and $e>1$. For any chamber
rank $d$ and $h=\ord_u(q/\zeta-1)<\infty$, the surviving
labels are the pairs of level-one labels and
\[
 p_{(\alpha,\beta),(\gamma,\delta)}(z)
 =\one_{|\alpha|=|\gamma|}
       \dA_{\alpha\gamma}(z^h)\dA_{\beta\delta}(z^h).
\]
All the layers are semisimple. If $e=1$ every form is
perfect and all degrees are zero.
\end{theorem}
\begin{proof}
The idempotent $z_a$ acts by the identity on the entire
chamber lattice with $|\alpha|=a$ and by zero on the
others, as follows by extension of the generic identities.
Take the corner by $f$ of its cellular chain. Each nonzero
section becomes
\[
    f\Dl^d_\la\otimes (f\Dl^d_\la)^\circ
\]
with the restricted form, since $f^*=f$. The factors are
free direct summands. Generic labels are those of
Lemma~\ref{lem:sorted}.

The product cellular chain of the two type $A$ algebras
can be ordered in the same way. Indeed, increasing each
partition of fixed size in dominance increases each
runner list in dominance. For the merged beta list the
sum of its $k$ largest entries is the maximum, over all
splittings $k=i+j$, of the sums of the largest $i$ entries
on one runner and the largest $j$ on the other. Thus
componentwise dominance implies $\unlhd_d$. Choose a
linear extension of the latter. The two chains have the
same saturated ideals by generic labels. Comparing the
tensor sections by Lemma~\ref{lem:ufd} identifies the
restricted pairing with the product of the pairings on
$S_\alpha,S_\beta$.

For $x\in f\Dl^d_\la$ we have
$\phi^d_\la(y,x)=\phi^d_\la(fy,x)$. Consequently the
filtration of the restricted form is precisely the image
under $f$ of the original filtration. The same holds for
the radical of the residual form. Fullness survives
reduction, and the functor given by $f$ is a Morita
equivalence on this summand. It detects simples, their
multiplicities and semisimplicity. Apply Lemma~\ref{lem:typeA}
and the tensor Smith calculation of
Proposition~\ref{prop:reduce}. Substitution of $q/\zeta-1$
for the type $A$ uniformizer multiplies all exponents by $h$,
as the invertible matrices in the Smith decomposition stay
invertible. At $e=1$ equation \eqref{eq:semisimple} is
nonzero already at the closed point.
\end{proof}

\begin{example}[A tensor product with three degrees]\label{ex:e3}
Let $e=3$, $n=6$ and take $\la=((2,1),(2,1))$ on any
of the walls $0\le r<6$. In size three the level-one
canonical vectors are, abbreviating partitions by their
parts,
\[
      G_3=|3\rangle+z|21\rangle,\qquad
      G_{21}=|21\rangle+z|111\rangle .
\]
They follow by adding residues $0,1,2$ and $0,2,1$ to the
vacuum. On the unramified wall the row of $\la$ is
\[
\begin{array}{c|cccc}
 \mu &(21,21)&(3,21)&(21,3)&(3,3)\\\hline
 p_{\la\mu}(z)&1&z&z&z^2
\end{array}
\]
with zero elsewhere. Both size-three simples have dimension
one, as follows from the two canonical vectors and the
standard tableau dimensions. The $\binom63=20$ word
idempotents are equivalent, so each displayed simple has
dimension $20$. The $80$ elementary exponents consist of
$20$ zeros, $40$ ones and $20$ twos.
\end{example}

\begin{proof}[Proof of the wall formulas in Theorem~\ref{thm:main}(2)]
The splitting was proved in Theorem~\ref{thm:split}.
Combine Corollary~\ref{cor:even} and Theorem~\ref{thm:odd}
with Proposition~\ref{prop:reduce}. For any nonconstant
wall parameter $q=\zeta(1+\xi)$ with $\ord_u\xi=h$, the
curve is obtained from the unramified one by the substitution
$u\mapsto\xi$. In a Smith basis the exponents are multiplied
by $h$ and the reducing changes of basis are unchanged.
Thus $J^i$ becomes the former $J^{\lceil i/h\rceil}$,
also for the action tests.  This proves \eqref{eq:intro-sums}
on the wall.  The right module formula follows by $*$.
The comparison of the lifts is proved in
Section~\ref{sec:lattices}.
\end{proof}

\begin{corollary}[Change of ground field]\label{cor:field}
The wall formulas and semisimplicity of the layers in
Theorem~\ref{thm:main}(2) hold over any characteristic-zero
field containing the prescribed square root $v_0$ of
$\zeta$, with $V_0=v_0^r$.
\end{corollary}
\begin{proof}
As in \cite[Corollary~8.1]{ZJ}, the unramified deformation
is defined over the power series ring of the number field
$F=\Q(v_0)$. Choose an embedding of $F$ into $\C$.
Smith bases of both action tests extend under either
residue-field extension. The cellular simples are absolutely
simple by \cite[Theorem~3.4]{GL}, and so are the simple
bimodules obtained by tensoring them. Thus labelled
multiplicities are unchanged. The radical of each residual
algebra also commutes with these extensions, since it
remains nilpotent and the quotient remains split semisimple.
Annihilation of each layer by the radical descends from
$\C$ to $F$ and extends to the given field. Substitution
of a parameter of order $h$ works there in the same Smith
bases.
\end{proof}

\section{Comparison over the two-parameter ring}\label{sec:lattices}

An equality of lattices after setting $V=v^r$ does not by
itself compare deformations off the wall. We now compare
the original chamber forms before making this substitution.
The argument also applies to non-adjacent ranks.

\subsection{Localizing the chamber pairings}

\begin{theorem}[Localization for chamber forms]\label{thm:local}
Let $0\le d<d'$. In the universal ring invert the product
\[
      L_{d,d'}=\prod_{\substack{d<j\le d'\\j<n}}(\rho-q^j),
      \qquad S=\RR[L_{d,d'}^{-1}].
\]
For every bipartition $\la$ the two chamber cell lattices
over $S$ are isomorphic as $\HH_S$-modules. There is such
an isomorphism $f_\la$ and a unit $\epsilon_\la\in S^\times$
with
\[
 \phi^{d'}_\la(f_\la x,f_\la y)=
             \epsilon_\la\,\phi^d_\la(x,y).
\]
The conclusion holds for any ordered refinements giving
the respective chamber data.
\end{theorem}
\begin{proof}
Write $K=\Frac(S)$. For a chamber datum, project its
principal lower ideal at $\la$ in $\HH_S$ to the
$\la$-matrix block of $\HH_K$. The kernel is exactly its
strict lower ideal, since this is true over $K$ and the
strict lower ideal is saturated. The image, denoted by
$L_\la^d$, is therefore the tensor lattice with product
\eqref{eq:tensor}. Taking the span of any initial segment
ending at $\la$ in a linear extension gives the same
image. Extra labels in the segment lie in earlier
sections and have zero projection to this block.
We show that $L_\la^d$ and $L_\la^{d'}$ coincide at each
height-one prime $\pr$ of $S$.

Let $\mathcal O=S_\pr$ with residue field $k$. If
\eqref{eq:semisimple} is nonzero in $k$, every cellular
form is perfect over $\mathcal O$. The tensor lattice
then has an identity by \eqref{eq:tensor}, given in a basis
by the inverse Gram matrix. This identity is the generic
block identity. Multiplying an arbitrary element of
$\HH_{\mathcal O}$ by a lift of it to the lower ideal
shows that $L_\la^d$ localized at $\pr$ is the entire
projection of $\HH_{\mathcal O}$ to this block. This
description is independent of the datum.

Otherwise partition the labels into classes by equality
of $\omega_\la$ from \eqref{eq:omega} in $k$. The sum of
generic central idempotents for each class belongs to
$\HH_{\mathcal O}$. In fact the polynomial
$\prod_\la(T-\omega_\la)$ annihilates $\Omega$ by generic
semisimplicity. The factors grouped by classes are pairwise
comaximal over $\mathcal O$ since all cross differences
are units. The Chinese remainder projectors evaluated
at $\Omega$ give the stated sums. There are two cases.

\begin{enumerate}
\item If $\pr$ divides some $[i]_q$, then $v$ becomes
algebraic over $\Q$ and $V$ remains transcendental in
$k$. Indeed an irreducible factor is a primitive
polynomial in $v$ alone. Within a class $n_1$ is fixed.
Both strict orders therefore force strict increase of
$c$ by the first calculation of Lemma~\ref{lem:contents}.
\item If $\pr$ divides $\rho-q^j$ for $-n<j<n$, then
$q$ remains transcendental and $F_j$ is fixed in each
class. The prime cannot divide a polynomial in $v$
alone, since $V^2+v^{2j}$ has unit leading coefficient
and unit constant term in the Laurent ring in $v$.
Since $j$ is outside $(d,d']$, the two numbers
$d+1/2-j$ and $d'+1/2-j$ have the same strict sign.
On a class the functions controlling the two orders
are $F_j$ plus these respective multiples of $n_1$.
They give the same ordering after an arbitrary common
choice at ties.
\end{enumerate}
These cases exhaust the prime divisors of
\eqref{eq:semisimple}. No rational prime divides that
Laurent polynomial. Each class thus admits a common
linear extension of the restricted orders.

Multiply both chains by the central projector of one
class, choosing the required extension for this class.
These chains consist of saturated submodules of the
projected algebra. After dropping zero sections their
generic ideals are identical at each step. Saturation
therefore identifies the ideals over $\mathcal O$.
For a member $\la$ of the class, projection of the
step ending at $\la$ to its generic block identifies
the two local tensor lattices, as asserted.

Now $S$ is factorial. Lemma~\ref{lem:ufd} applied to the
identity on the generic matrix block supplies global
intertwiners identifying the pairings. The two factors
become intertwiners of left modules on twisting the
right factor by $*$. They differ by a scalar over $K$,
which is a unit over $S$ since both maps and their
inverses are integral. This gives the stated formula.
\end{proof}

\begin{corollary}\label{cor:adjacent}
At the point $(q,\rho)=(\zeta,-\zeta^r)$ in characteristic
zero the two adjacent positive-chamber forms are isomorphic
up to a unit over the entire completed local ring. In
particular they give the same filtered modules on every
curve through the point on which the generic fibre is
split semisimple.
\end{corollary}
\begin{proof}
The only factor to invert for $d=r-1,d'=r$ is
$\rho-q^r$, whose value is $-2\zeta^r\ne0$. All changes
of bases in Theorem~\ref{thm:local} remain invertible.
\end{proof}

\begin{remark}[The zero wall]\label{rem:zero}
In the full parameter space the chamber opposite rank zero
is obtained from rank zero by changing $V$ to $V^{-1}$
and the corresponding generator to $-T_t$. This means
that the positive parameter $V'=V^{-1}$ has generator
$T_t'=-T_t$ in our algebra. It changes $\rho$ to
$\rho^{-1}$ and $Y_i$ to $Y_i/\rho$, interchanging the
two labels of the roots. For comparison through $V=1$
one can include this datum in Theorem~\ref{thm:local}
with controlling function $F_{-1/2}$ and index $d=-1$.
Indeed $F_{1/2}(\beta,\alpha)=F_{-1/2}(\alpha,\beta)+n/2$.
The proof is identical, with the additional factor
$\rho-1$, a unit at $\rho=-1$. Its restriction to the
wall is the automorphism used in Section~\ref{sec:split}.
\end{remark}

\subsection{Which factors must be inverted?}\label{subsec:sharp}
It suffices to follow one of the one-dimensional characters.
For a rank-one chamber lattice with label $\la$ let $g_\la^d$
be the scalar of its cellular form in a generator.  Its ideal
does not depend on that generator.  Set
\[
       H_n^-=\prod_{i=1}^n[i]_{q^{-1}},\qquad
       \la_-=\big((1^n),\emp\big),\qquad
       \eta_-=\big(\emp,(1^n)\big).
\]

\begin{proposition}[Sharpness of the localization]\label{prop:sharp}
For every $n\ge1$ and $d\ge0$ one has
\begin{equation}\label{eq:signforms}
 \begin{aligned}
     g_{\la_-}^d&\doteq H_n^-\prod_{d<j<n}(1-\rho q^{-j}),\\
     g_{\eta_-}^d&\doteq H_n^-\prod_{0\le j<n}(1-\rho^{-1}q^{-j}).
 \end{aligned}
\end{equation}
Consequently the invertibility of $L_{d,d'}$ in
Theorem~\ref{thm:local} is necessary and sufficient for a
localization of $\RR$ to identify all corresponding chamber
lattices with their pairings up to units.
\end{proposition}
\begin{proof}
For the character $\chi$ of $\la_-$ we have
$\chi(T_{s_i})=-v^{-1}$ and $\chi(T_t)=V$.
Write $K=\Frac(\RR)$ and let $e_\chi$ be the generic
primitive central idempotent of $\chi$.  The character line
has an integral generator
\[
               D=\sum_{w\in W_n}\chi(T_w)T_w .
\]
Indeed, pairing $w$ with $sw$ in the quadratic relation
gives $T_sD=\chi(T_s)D$ for each simple generator $s$,
and $D^*=D$.  The identity coefficient is one.  Thus
$\HH_{\mathcal O}\cap K e_\chi=\mathcal O D$ over any
height-one localization $\mathcal O$ of $\RR$.
The one-dimensional Schur element is
\begin{equation}\label{eq:schurminus}
        \chi(D)=\sum_w\chi(T_w)^2
             =H_n^-\prod_{j=0}^{n-1}(1-\rho q^{-j}).
\end{equation}
This is the column version of \cite[Example~2.7 and
Corollary~4.5]{MathasUnits}.  In the present normalization,
the minimal coset representatives for $W_{i-1}$ in $W_i$
without a sign change have $0,\ldots,i-1$ ordinary
letters.  Those with one change of sign have
$i-1,\ldots,2i-2$ ordinary letters.  Their squared
values give $[i]_{q^{-1}}(1-\rho q^{1-i})$ at step $i$.

As in Theorem~\ref{thm:local}, group the labels by the
residual eigenvalue of $\Omega$.  In the summand containing
$\la_-$ consider a linear extension of the restricted
cell order.  Projection to $K e_\chi$ of the step ending
at $\la_-$ has scalar ideal $(g_{\la_-}^d)$ under $\chi$.
Indeed the earlier ideal projects to zero and a generator
of the rank-one section squares to $g_{\la_-}^d$ times itself.
If $\la_-$ can be put first, saturation identifies this step
with $\mathcal O D$, so the scalar ideal is $\chi(D)\mathcal O$.
If it can be put last, this step is the entire summand and
the scalar ideal is $\mathcal O$, since its identity maps to one.

At a prime dividing $\rho-q^j$ with $-n<j<n$, the function
$F_j=c+jn_1$ is fixed in the group.  The label $\la_-$
uniquely maximizes $n_1$ there.  In fact at $n_1=n$ the
column uniquely minimizes ordinary content.  The strict
comparisons increase
\[
              F_{d+1/2}=F_j+(d+1/2-j)n_1 .
\]
Hence $\la_-$ can be put first if $d<j$ and last otherwise.
At a prime dividing $[i]_q$ the first size is fixed in the
group, so the column can be put first.  Elsewhere the form
is a unit by \eqref{eq:semisimple}.  The first equality
in \eqref{eq:signforms} follows from the height-one
valuations in the factorial ring $\RR$.

For $\eta_-$ the generator $T_t$ acts by $-V^{-1}$.
This label uniquely minimizes $F_{d+1/2}$ on the entire
label set, so it can be put first globally.  Substituting
$V^{-2}=-\rho^{-1}$ for $V^2$ in the coset calculation gives
the second equality.  Finally, for $d<d'$ the ratio of the
first two chamber scalars at $\la_-$, in the order $d,d'$,
is a unit times $L_{d,d'}$.  Identifying rank-one lattices
changes a generator only by a unit.  The necessity follows,
and Theorem~\ref{thm:local} gives sufficiency.
\end{proof}

The assertion concerns the forms.  The two rank-one
representations of any fixed label are already isomorphic
before localization.  For the reversed datum of
Remark~\ref{rem:zero} the same proof for $\la_-$ uses
$F_{-1/2}$ and includes the factor $1-\rho$.

\begin{example}[Three successive changes of scale]\label{ex:sign4}
At $n=4$ put $U_j=1-\rho q^{-j}$.  After removing $H_4^-$,
the two rows of \eqref{eq:signforms} are, up to units,
\[
\begin{array}{c|cccc}
 \toprule
 d&0&1&2&3\\ \midrule
 \la_-& U_1U_2U_3&U_2U_3&U_3&1\\
 \eta_-&\multicolumn{4}{c}{\prod_{j=0}^3(1-\rho^{-1}q^{-j})}\\
 \bottomrule
\end{array}
\]
Thus comparing $d=0$ with $d'=2$ requires $U_1,U_2$ to
be units and places no condition on $U_3$.
\end{example}

\begin{example}[Why the localization occurs]\label{ex:local}
Take $n=2$ and $d=0,d'=1$. By \eqref{eq:grams} the
two determinants at $B$ are $-d_0 k$ and $k$.
Since $d_0=(q-\rho)/(vV)$, their orders differ by
one at the prime $\rho=q$. This prime meets the
cyclotomic collision locus. At a weight-wall point
$\rho=-q$ in characteristic zero, $d_0$ is a unit.
\end{example}

\subsection{Lifting the split quotients}
The previous comparison can be made relative to the given
wall quotient, so that off-wall filtrations can be compared
inside a fixed residual space. Put
\[
      S_r=\RR[1/2,(\rho-q^r)^{-1}].
\]
The map $S_r\to R_2$ setting $V=v^r$ has the section
given by the variable $v$. For an incident datum $\sigma$
write $L^\sigma_\la$ for its chamber lattice over $S_r$,
using the reversed datum of Remark~\ref{rem:zero} for
the second choice at $r=0$. Define
\begin{equation}\label{eq:lift}
 \begin{split}
 \widetilde A^\sigma_\cc
       &=\bigoplus_{\la\in\Lambda_\cc}
          L^\sigma_\la\otimes (L^\sigma_\la)^\circ,\\
 \widetilde M^\sigma_\Ga
       &=\bigoplus_{\la\in\Lambda_\cc}
          (L^\sigma_\la)^{\oplus m_{\Ga\la}} .
 \end{split}
\end{equation}
Use the products, involution and actions of
Theorem~\ref{thm:split} with the chamber forms over $S_r$.
By that theorem we can identify the restrictions of these
objects to $R_2$ with $A_\cc,M_\Ga$ compatibly with these
structures. Call the objects with such identifications
the split lifts. They provide a specified class of
deformations of the wall action.

\begin{theorem}[Comparison fixing the wall]\label{thm:lift}
Any two split lifts are isomorphic over $S_r$ as an
algebra with involution and its module, compatibly with
the Hecke bimodule and left module structures. The
isomorphisms can be chosen to restrict to the identity
on $A_\cc,M_\Ga$ under the given identifications.
On every admissible curve through the wall point the
action tests on the lifts therefore give
well-defined subspaces of $\red A_\cc$ and $\red M_\Ga$,
independent of both the datum and the identifications.
On curves contained in the wall they agree with
Definition~\ref{def:intrinsic}.
\end{theorem}
\begin{proof}
For each label take the chamber isomorphism $f_\la$
of Theorem~\ref{thm:local} with pairing multiplier
$\epsilon_\la$, using the identity for a repeated datum.
On the tensor summand use
$\epsilon_\la^{-1}(f_\la\otimes f_\la)$ and on each
left copy use $f_\la$. Formula \eqref{eq:tensor} verifies
the product, involution and action identities.

On restriction to the wall the resulting bimodule map,
read in the two given identifications, is an algebra
automorphism of $A_\cc$. Over $K_0$ it acts by a scalar
on each matrix block, since the blocks are inequivalent
simple bimodules. The product forces each scalar to be
one. Freeness proves the identity over $R_2$.
On $M_\Ga$ the discrepancy on restriction to the wall is
a Hecke automorphism. In the target presentation it acts
only on the multiplicity spaces, by matrices in
$\GL_{m_{\Ga\la}}(R_2)$. Indeed this holds over $K_0$
by split simplicity, and the entries and those of the
inverse are integral in the indicated direct sum bases.
Lift the inverse matrices along $R_2\hookrightarrow S_r$
and act on the multiplicities of the target. This
commutes with the entire lifted algebra action and
corrects the prescribed wall map.

The isomorphisms preserve the preimage tests after
specialization to any curve. Their reductions act as the
identity in the fixed wall spaces. The last claim follows
by restricting \eqref{eq:lift} to $R_2$ before taking the
curve.
\end{proof}

We make no assertion of uniqueness among arbitrary
deformations of the underlying modules. In particular
the existence of a KL cell with the same index set off
the wall is not required. If $p^\gamma_{\la\mu}$ denotes
the layer polynomial of the chamber module on a curve
$\gamma$, the proof of Proposition~\ref{prop:reduce}
gives the two polynomials for the split lifts,
\begin{equation}\label{eq:liftedpolys}
 \sum_\la m_{\Ga\la}p^\gamma_{\la\mu}(z),\qquad
 \sum_{\la\in\Lambda_\cc}
       p^\gamma_{\la\mu}(z)p^\gamma_{\la\nu}(z).
\end{equation}
Thus it suffices to compute chamber filtrations over the
parameter surface, even for a left cell with several
generic constituents.

\begin{proof}[Completion of Theorem~\ref{thm:main}(1)--(2)]
Theorem~\ref{thm:split} and Proposition~\ref{prop:reduce}
give the summands and the action tests.  Theorems~\ref{thm:local}
and~\ref{thm:lift}, together with Proposition~\ref{prop:sharp},
give both comparisons in part~(1).  The wall calculation in
Section~\ref{sec:odd} and \eqref{eq:liftedpolys} prove part~(2).
\end{proof}

\subsection{Comparison at an individual label}\label{subsec:individual}
For a bipartition $\la$ let $\la^\star$ denote the reversed
pair of transposes, as in Section~\ref{subsec:affinput}.
Write $\mathcal C_j(\la)$ for its multiset of charged
contents $c_j$.  We need a comparison at a label even
when a factor of $L_{d,d'}$ is not invertible.

\begin{lemma}[An isolated charged content multiset]\label{lem:isolate}
Work on $S=\C[[X,Y]]$ with $q=q_0\exp X$ and
$\rho=\rho_0\exp Y$, where $q_0,\rho_0\in\C^\times$.
Fix $0\le d<n$ and a label $\la$.  Suppose that for
each $d<j<n$ with $\rho_0=q_0^j$ the multiset
$\mathcal C_j(\la)$ determines $\la$ uniquely among
the bipartitions of $n$.  Then the chamber form at $\la$
over $S$ is identified up to a unit with the Murphy form
at $\la^\star$, after twisting by \eqref{eq:twist}.
\end{lemma}
\begin{proof}
Compare $d$ with $n-1$.  Away from the height-one primes
dividing $L_{d,n-1}$ the projected tensor lattices agree by
the proof of Theorem~\ref{thm:local}.  At an omitted prime
$(Y-jX)$ one has $\rho=q^j$ and $q$ transcendental in the
residue field.  The scalar of $\sum_iY_i$ is then
$\sum_{c\in\mathcal C_j(\la)}q^c$.  By the hypothesis it
separates $\la$ from all other labels.  Interpolation in
this central element projects integrally to its single
matrix block.  By saturation the step of each projected
chain containing this label is the whole projected algebra.
The two tensor lattices therefore agree there too.
Lemma~\ref{lem:ufd} and symmetry give the required comparison
with the asymptotic chamber.

In this chamber the lower order is ordinary bipartition
dominance.  The map $\la\mapsto\la^\star$ reverses it.
Indeed, if a partition $\alpha$ has rows $\alpha_i$,
the number of boxes in its first $j$ columns is
$\min_{i\ge0}(ij+\sum_{k>i}\alpha_k)$ and the number
beyond these columns is
$\max_{i\ge0}(\sum_{k\le i}\alpha_k-ij)$.
Applying these formulas to the two dominance inequalities
gives the reversed inequalities.  Thus the twisted Murphy
chain and the asymptotic chain admit the same linear
extension with matching generic labels.  Their ideals
are saturated, so Lemma~\ref{lem:ufd} applies again.
\end{proof}

A useful sufficient test is a missing integer strictly
between the charges $0,j$ for $j>0$.  Each nonempty
diagram has a consecutive interval of contents containing
its charge.  The gap thus separates the two diagrams.
In one partition the diagonal lengths determine the
Frobenius coordinates.  In fact, if $d_i$ counts boxes
of ordinary content $i$, the number of diagonal boxes
is $d_0$ and for $i>0$ the numbers of arms and legs of
length at least $i$ are $d_i$ and $d_{-i}$, respectively.
Each list is strictly decreasing, so the diagram is recovered.

\section{Variation along curves}\label{sec:arcs}

Fix the residual parameters $v_0,V_0$ with $v_0^2=\zeta$,
$V_0=v_0^r$. Use the formal surface
\[
 S=\C[[X,Y]],\quad\mm=(X,Y),\qquad
 v=v_0\exp(X/2),\quad V=V_0\exp(Y/2).
\]
Thus $q=\zeta\exp X$, $\rho=-\zeta^r\exp Y$. A curve will
mean a local map $\gamma:S\to R=\C[[u]]$ with at least one
of $X(u),Y(u)$ nonzero. It is admissible if
\eqref{eq:semisimple} is nonzero in $\C((u))$. Write
\[
  h=\min\{\ord_u X(u),\ord_u Y(u)\},\qquad
  [x:y]=[u^{-h}X(u)\bmod u:u^{-h}Y(u)\bmod u],
\]
using order $\infty$ for zero. The number $h$ is the
multiplicity of the parametrization at the centre and
$[x:y]\in\PP^1(\C)$ is its direction. The actual weight
wall is $Y=rX$. Away from that line we use the chamber forms and,
for a whole wall quotient, the split lifts of
Theorem~\ref{thm:lift}. The condition $\rho-q^r\in S^\times$
holds automatically at this centre.

\subsection{A common flag for different directions}
For a chamber Gram matrix $G$ write $E(G)$ for the finite
set \eqref{eq:bad}.  Lemma~\ref{lem:leading} compares an arc
outside this set with its own tangent line.  Equality of
the residual flags for \emph{different} tangent lines also
uses the fixed integral comparisons in Sections~\ref{sec:even}
and~\ref{sec:odd}.

\begin{theorem}[Directions giving the wall filtration]\label{thm:good}
For fixed $n$ let $E$ be the union of \eqref{eq:bad} over
all chamber forms of the plus datum and all labels, using
the above coordinates. The other incident datum gives the
same set. The wall direction $[1:r]$ lies outside $E$.
For any admissible curve with direction outside $E$ one
has, in the fixed residual chamber module,
\begin{equation}\label{eq:sameflag}
       J_\gamma^i\red{\Dl}_\la=
       J_{\onwall}^{\,\lceil i/h\rceil}\red{\Dl}_\la,
\end{equation}
where the right side uses the unramified wall. In particular
the layers are semisimple with polynomials
$P_{\la\mu}(z^h)$. At even $e$ every direction $[1:\theta]$
with $\theta\in\Q$ and $r-e/2<\theta<r+e/2$ lies outside
$E$. At odd $e$ all nonvertical directions lie outside $E$.
The same rescaling of subspaces holds on the split lifts
of the wall quotients outside $E$.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:local} and its zero-wall extension give
the assertion comparing the two sets. Suppose first that
$e$ is even. On the straight logarithmic lines
$Y=\theta X$ in the stated interval, Theorem~\ref{thm:even}
gives identical polynomials and identical residual flags
for each $\la$. These lines are Zariski dense in the
direction line. For each $k$ the minimum $b_k$ is achieved
on some such line by \eqref{eq:minors}, as a nonzero
homogeneous polynomial cannot vanish on a dense set.
Consequently every one of these lines achieves every
minimum. This includes the weight wall.

For each strict gap among the successive differences
$b_k-b_{k-1}$, put $U_k$ equal to the subspace for the
higher exponents on the unramified wall. For fixed
$v'\in U_k$ and fixed $v_2,\ldots,v_k$, the vanishing
in \eqref{eq:kernel} holds on the dense set just considered.
The entries are polynomial, so it holds identically.
Off $E$ the dimension of the kernel is $N-k$, exactly
$\dim U_k$. Hence it is $U_k$ everywhere off $E$. These
subspaces, together with the whole space and zero, give
all filtration terms. Formula \eqref{eq:minors} supplies
the factor $h$ in \eqref{eq:sameflag}.

For odd $e>1$ the multiplicity assertion of
Theorem~\ref{thm:odd} on every nonvertical straight line
again gives all the minima there. To identify the actual
subspaces, perform the sorted-corner construction over
$S$ itself. The cross differences are units already over
$S$ and the polynomial projections and intertwiners of
Lemma~\ref{lem:sorted} are defined there. Its proof works
verbatim, since the monic spectral quotients are free
over this local ring. Take the type $A$ data over
$\C[[X]]$ from Lemma~\ref{lem:typeA}, using
$u=\exp X-1$, and extend them to $S$. The same saturated
chains and Lemma~\ref{lem:ufd} give pairing identifications
over $S$ in every sorted corner. There the Smith bases
over $\C[[X]]$ specialize with fixed reductions for all
curves with $X(u)\ne0$. The residual corner is fixed and
full on its count summand. A submodule $U'$ in that
summand is recovered as $\red{\HH}\, fU'$ by fullness.
This proves \eqref{eq:sameflag}. At $e=1$ all matrices
are invertible at the centre, so $E$ is empty. For the
split lifts use \eqref{eq:lift} and the convolution of
Proposition~\ref{prop:reduce}. In total degree $i$ the
rescaled tensor filtration uses exactly the original
terms of total degree at least $\lceil i/h\rceil$.
\end{proof}

For a vertical tangent at odd order with $X(u)\ne0$,
the same proof gives the rescaling $\ord_u X(u)$.
If $X(u)=0$ identically and the curve is admissible at
odd order, the special algebra is already semisimple.

The finite-jet construction of \cite[Theorem~8.8]{ZJ}
fixes finitely many lattices.  The all-rank construction
for a fixed chamber and prescribed slope is
\cite[Theorem~8.8]{ZJfull}.  We apply the same substitution
to both incident data and the whole wall action, including
odd root order.

\begin{corollary}[One valuation for all ranks]\label{cor:oneval}
For fixed $r,\zeta,v_0$, the following substitution gives
a single discrete valuation of $\Q(v,V)$ realizing the
unramified wall flags on the split lifts and on both
incident chamber data in
every rank $n>r$. The substitution is
\begin{equation}\label{eq:alginj}
 v=v_0(1+u)^{1/2},\qquad
 V=v^r\exp(u^2/2).
\end{equation}
The assertion compares the residual spaces after extending
the residue field to $\C$. 
\end{corollary}
\begin{proof}
The two images in \eqref{eq:alginj} are algebraically
independent. Indeed $v$ is nonconstant and algebraic over
$\C(u)$, whereas $\exp(u^2/2)$ is transcendental over
$\C(u)$. For the latter claim a polynomial relation, after
clearing denominators, gives an entire identity among
the exponentials $\exp(ju^2/2)$ with polynomial
coefficients. Division by the highest exponential and
growth on the positive real axis give a contradiction.
The $u$-adic valuation thus
restricts to the universal fraction field and has value
group $\Z$, since $q^e-1$ has order one. Completion or
residue-field extension preserves the Smith tests because
a uniformizer of the restricted DVR has order one and
the Smith operations remain invertible. The curve in \eqref{eq:alginj}
has $Y=rX+u^2$ and multiplicity one. The direction
$[1:r]$ is good in each rank by Theorem~\ref{thm:good}.
The same tangent therefore works in every rank, and
Theorem~\ref{thm:lift} compares all the split lifts there.
\end{proof}

On the one-variable wall field $\Q(v)$ itself the centre
already fixes a normalized discrete valuation. Indeed the
Laurent ring over $\Q$ localized at the minimal polynomial
of $v_0$ is a DVR. A valuation with that centre gives all
its units value zero and is determined by the value of its
uniformizer. Corollary~\ref{cor:oneval} addresses the
additional requirement of injectivity on the independent
two-parameter field.

\begin{example}[The exceptional direction in rank two]\label{ex:lineflag}
Take the cell $\Ga=\{s,ts,sts\}$ at $r=1$ and $e=4$
as in Example~\ref{ex:e4}.  Now $q=\ii\exp X$ and
$\rho=-\ii\exp Y$.  In \eqref{eq:grams} all of $k,l,d_0$
are units, while $p_0\doteq1-q\rho\doteq X+Y$.
For the mixed label $C$ the first minor ideal is the
unit ideal and its determinant generates $(X+Y)$.
The other nonunit determinant, at $B'$, has the same factor.
Thus the only exceptional direction is $[1:-1]$.
For $X=u$ and $Y=-u+u^N$ with $N\ge2$ the two exponents
of $C$ are $0,N$.  The radical line of Example~\ref{ex:e4}
is $J^i$ for $1\le i\le N$.  In particular the polynomials
of the lifted left cell at $D_B,D_C,D_A$ are $1,1,z^N$.
The weight wall has direction $[1:1]$ and gives degree
one for the last factor.
\end{example}

\section{A single collision and a labelled sum formula}\label{sec:single}

To compute the contribution of each singular divisor, we
first work at centres of the form $\rho_0=\zeta^j$, without
the restriction $\rho_0=-\zeta^r$. We keep the BJ chamber
rank $d$. We may take $0\le d\le n-1$, since the order is
constant above the last wall and Theorem~\ref{thm:local}
then has an empty product.

\subsection{Stability of the one-collision matrix}
Fix $-n<j<n$. For an integer $E$ with
\begin{equation}\label{eq:large}
          E>n,\qquad E\ge n+|j|,
\end{equation}
define
\[
  m_E=\begin{cases} j& j\le d,\\ j-E& j>d.\end{cases}
\]
Then $m_E\le d<m_E+E$. In a neighbourhood of a primitive
$E$th root $q_0$ and $\rho_0=q_0^j$, the only vanishing
factor in \eqref{eq:semisimple} is $\rho-q^j$.

For changes of charge with the quantum characteristic fixed,
see \cite[\S2.5]{Fayers} and \cite[Theorem~5.2]{YvonneStable}.
Here the quantum characteristic varies.  The finite-type
level-two canonical vectors of \cite[\S\S2 and~5.3]{LM}
give the related single-collision model.  We prove the
precise range needed for the original pairings.

\begin{lemma}[Stability at one collision]\label{lem:stable}
In degrees at most $n$, the vacuum canonical labels and
the coefficients $d^{(m_E,0)}_{\la\mu}(z)$ for root
order $E$ are independent of $E$ satisfying
\eqref{eq:large}.
\end{lemma}
\begin{proof}
Use the integer contents $c_j$ with offsets $j,0$, even
when the actual charge is $(j-E,0)$. We compare products
of creation operators on the vacuum by recording the
integer content added at each step.

Let a family of diagrams of size $k<n$ have the same
multiset $B$ of integer contents. Put $l=\min(0,j)$ and
$b=\max(0,j)$. Let $s$ be
the least and $t'$ the greatest content among all addable
and removable boxes of the family. If $s<l$, the integers
$s+1,\ldots,l$ must occur in $B$. Indeed a box southwest
of the principal diagonal forces all intermediate contents
towards the diagonal in its component, also when that
box is merely addable. Similarly if $t'>b$ then
$b,\ldots,t'-1$ occur in $B$. For $j\ne0$ the two
intervals are disjoint, while for $j=0$ they overlap in
at most one integer. Consequently
\[
       t'-s\le k+\max(1,|j|)<E .
\]
The same bound holds if only one of the two intervals
is needed. Thus, across the entire family, two possible
nodes have equal residue exactly when their integer
contents agree.

For a fixed integer content, the order within that
residue is also independent of $E$. If $j\le d$ the
ordinary component tie rule applies. If $j>d$ the
first component has been shifted down by $E$ and is
the smaller one. Thus applying an operator for a prescribed
next integer content gives the same vector in the
standard basis for every $E$. All terms again have the
same content multiset. Starting at the vacuum, induction
shows that every nonzero product of the $f_i$ for one
$E$ is realized by an identical product vector for any
other $E$, reducing its successive integer contents
modulo the new $E$. These vectors span the vacuum module
in the degrees under consideration, and the bar fixes them.
The subspaces and their semilinear bars hence coincide.
The characterization by bar invariance and leading term
modulo $z$ gives the same canonical vectors and labels.
\end{proof}

Write $P^{[j]}$ for this stable matrix in degree $n$ and
$\Dc^{[j]}$ for its column labels, keeping $d$ understood.
We call $\ord_u(\rho-q^j)$ the contact order with this
collision along an admissible curve through such a centre.

\begin{theorem}[Single collision]\label{thm:single}
At any centre satisfying \eqref{eq:large} with
$\rho_0=q_0^j$, the ideal of each size of minors of a
chamber Gram matrix in the completed local ring is a
power of $\rho-q^j$. For every admissible curve through
the point of contact order $h_j$ the layer polynomial
matrix is
\[
                            P^{[j]}(z^{h_j}).
\]
The layers are semisimple. The residual filtration is the
filtration for any transverse line, rescaled by $h_j$.
\end{theorem}
\begin{proof}
Take the Gram matrix over $\C[v^{\pm1},V^{\pm1}]$.
For each of the two possible branches choose a sign
$\epsilon\in\{1,-1\}$ and put $\pi=V-\epsilon\ii v^j$.
Let $c_k$ be the minimum exponent of $\pi$ dividing its
$k$-minors. Every $k$-minor divided by $\pi^{c_k}$ is a
Laurent polynomial, and at least one restricts to a nonzero
Laurent polynomial in $v$ on this branch. Hence outside
finitely many values of $v$ the minimum on a transverse
curve is exactly $c_k$. There are infinitely many centres
on this branch of the form in \eqref{eq:large}, as we vary
$E$ and $q_0$. At such a centre one may take the transverse
line of logarithmic slope $d+1/2$, which differs from $j$.
By Theorem~\ref{thm:even} and Lemma~\ref{lem:stable} all
these lines give identical elementary exponents. Indeed
the same ungraded matrix determines the dimensions of
the simples, since its submatrix on the surviving rows
is unitriangular and the row dimensions are $N_\la$.
Thus the partial sums on that line equal $c_k$ at every
centre satisfying \eqref{eq:large} on the branch.

At the chosen centre some normalized $k$-minor is
therefore a unit. The other factor of $\rho-q^j$ is a
unit there, proving the assertion on ideals. Along any
curve the partial sums are $h_j c_k$. At a strict gap
the reduced exterior matrix after division by
$(\rho-q^j)^{c_k}$ is fixed and nonzero, independently
of the curve. The contraction argument of
Lemma~\ref{lem:leading} identifies the filtration terms
with the transverse ones after rescaling. This proves
the assertion about modules as well as dimensions.
\end{proof}

\begin{example}[A tangency of arbitrary order]\label{ex:tangency}
Take $n=3$, $r=2$ and $e=6$. Here $\rho_0=\zeta^{-1}$
and $j=-1$ satisfies \eqref{eq:large}. With
$q=\zeta(1+u)$, $\rho=q^{-1}\exp(u^a)$, $a\ge1$,
the exponent multiplier is $a$, although the
parametrization has multiplicity one. For instance, at charge $(-1,0)$ the vector obtained by
adding residues $0,5,4$ in succession is
\[
      |((1,1),(1))\rangle+z|(\emp,(1,1,1))\rangle .
\]
It is bar invariant with the indicated leading term.
Thus the one-dimensional lowest cell specializes to
$D_{((1,1),(1))}$ entirely in degree $a$. The same
rescaling applies to all ten bipartitions.
\end{example}

\subsection{Extracting one simple at a time}
Return to the weight-wall centre of Section~\ref{sec:arcs}.
The distinct local equations of the possible singular
divisors through it are
\begin{equation}\label{eq:lines}
 \mathcal L=
 \{X\mid 2\le e\le n\}
 \ \cup\
 \{Y-jX\mid -n<j<n,\ \zeta^j=-\zeta^r\}.
\end{equation}
Here the first set is empty if its condition fails.
Indeed $[i]_q$ vanishes at $\zeta$ precisely for $e>1$
dividing $i$, with a simple zero. For a collision through
the centre, $\rho-q^j$ is a unit times $Y-jX$. This
uses the power series $\exp(Z)-1=Z$ times a unit.

Mathas \cite[Proposition~4.3]{Mathas} uses Gram determinants
on residue spaces to recover a Jantzen sum character.
Here we use a primitive idempotent so that the Smith
exponents count one simple at a time. Choose such an idempotent $\bar f_\mu$ of the
residual Hecke algebra acting with rank one on $D_\mu$
and zero on the other simples. Lift it to $f_\mu\in\HH_S$ by the
idempotent lifting argument in Section~\ref{subsec:form}.
Write $G_{\la\mu}$ for a matrix of the restricted pairing
\begin{equation}\label{eq:labelpair}
   f_\mu^*\Dl_\la \ \times\ f_\mu\Dl_\la
                \longrightarrow S .
\end{equation}
For the application to wall cells we use the plus datum.
In the next lemma $\Dl_\la$ can be any cell lattice of a
fixed cellular datum, and $D_\mu$ ranges over all residual
simples.  The two factors are free of the same rank by
generic perfection and the adjoint identity.
The zero-rank matrix has determinant one.

\begin{lemma}[Restriction to one simple]\label{lem:extraction}
The following assertions hold for any fixed cellular datum
over $S$ with the same underlying Hecke algebra.
On any admissible curve the number of elementary exponents
of $G_{\la\mu}$ equal to $i$ is
$[\operatorname{gr}_{J_\gamma}^i\red{\Dl}_\la:D_\mu]$. Moreover there are
nonnegative integers $b_{\la\mu,L}$ for which
\[
       \det G_{\la\mu}
       \ \in\ S^\times\prod_{L\in\mathcal L}L^{b_{\la\mu,L}} .
\]
\end{lemma}
\begin{proof}
For $x=f_\mu x$ the identity
$\phi(y,x)=\phi(f_\mu^*y,x)$ shows that the test against
the first factor of \eqref{eq:labelpair} is the full
pairing test on this summand. The resulting filtration
is the image under $\bar f_\mu$ of the original filtration.
The functor $\bar f_\mu(-)$ is exact and its dimension
counts occurrences of $D_\mu$. This proves the first
claim. At every height-one prime outside the list
\eqref{eq:lines}, the residual algebra is split semisimple
by \eqref{eq:semisimple}. A perfect pairing restricts to
a perfect pairing of these two summands, by the adjoint
identity. Factoriality gives the determinant assertion.
For right cell lattices the same assertions follow by
transport along the cellular anti-involution.
\end{proof}

Consequently two curves with the same list $(h_L)_{L\in\mathcal L}$
have identical labelled Jantzen sums for every fixed datum.
Indeed the coefficient at $D_\mu$ is the order of
$\det G_{\la\mu}$.  This observation uses no affine comparison.
The problem of computing its coefficients $b_{\la\mu,L}$ from
canonical vectors does use that comparison.

\subsection{Contributions of the individual divisors}
For $L\in\mathcal L$ define the following matrices
$P^L(z)$ with the same row labels as $P$.
\begin{enumerate}
\item For $L=X$ take the product of level-one coefficients
of order $e$, with the component-size condition of
Section~\ref{sec:pre}, also when $e$ is even.
\item For $L=Y-jX$ take $P^{[j]}(z)$ from
Lemma~\ref{lem:stable}, with $d=r$.
\end{enumerate}
Denote the column labels by $\Dc^L$. In the next result
$S_{(L)}$ is the localization at the prime $(L)$, a DVR
with residue field $k_L=\Frac(S/(L))$.

\begin{proposition}[The matrix at a divisor]\label{prop:divisor}
The layer matrix of the chamber lattices over $S_{(L)}$
is $P^L(z)$, with simple labels $\Dc^L$.
\end{proposition}
\begin{proof}
For $L=X$, complete this DVR to $\C((Y))[[X]]$. In the
residue field the other parameter $-\zeta^r\exp Y$ is
outside $\zeta^\Z$. The proof of Theorem~\ref{thm:odd}
applies over this coefficient field. The type $A$
calculation is just extension of scalars from $\C$, and
the sorted corner uses only unit cross differences.
Completion is unramified and all cellular simples are
absolutely simple, so the matrix is unchanged.

Now take $L=Y-jX$. In the universal Laurent ring over
$\C$ choose the branch $\pi=V-\epsilon\ii v^j$ through
the centre. Its localization at $(\pi)$ maps to $S_{(L)}$
with ramification index one. In fact the image of $v$
modulo $L$ is $v_0\exp(X/2)$, transcendental over $\C$,
and $\pi$ is a unit times $L$. Thus the residue field
extension is injective on the function field of the branch.
An extension of DVRs of index one preserves the labelled
layer matrix here. The Smith bases remain invertible.
The form radicals commute with field extension and the
nonzero quotients remain simple. We can therefore compute
the matrix at the generic point of the same branch using
any one of the centres of Theorem~\ref{thm:single}.

Let $S'$ be the completed local ring of that centre and
write $t'=\rho-q^j$. Over $S'$ all minor ideals of each
Gram matrix are powers of $t'$. Such a matrix is equivalent
over $S'$ to a diagonal matrix of powers of $t'$. To see
this, divide out the common power of its entries. One
entry is now a unit since the ring is local. Clear its row
and column. For a matrix $\diag(1,B)$ the ideal of minors
of size $k+1$ equals $I_k(B)$, so induction applies to
the remaining matrix.

It follows that the filtration defined by divisibility by
$(t')^i$ and reduction modulo $t'$ has free layers over
the DVR $S'/(t')$. Their generic fibres give the layers
at the generic point of the divisor, and their special
fibres give the layers on a transverse line. Both
assertions follow in the diagonal bases just constructed.
Likewise the quotients by the form radicals modulo $t'$
are free and specialize to the corresponding nonzero
simple quotients or zero, with ranks unchanged. Thus the
surviving labels agree at both ends. For an explicit
multiplicity comparison, lift a primitive idempotent for
each surviving closed simple to the algebra over $S'/(t')$.
Its ranks on the free form quotients are the same at
both ends, namely one on the matching simple and zero
elsewhere. Its ranks on the free filtration layers are
also constant. This identifies their labelled
multiplicities. The transverse answer is $P^{[j]}(z)$
by Theorem~\ref{thm:single}, as required.
\end{proof}

Compare the factorization by adjustment matrices and the
positive derivative formula for cyclotomic Specht modules
in \cite[Corollaries~4.15, 4.21 and~4.24]{Mathas}. Here all
specializations have characteristic zero and the coefficients
vary with orders of contact in the same parameter surface.

\begin{theorem}[Labelled contact formula]\label{thm:contact}
For each $L\in\mathcal L$ there is a unique matrix
$T^L$ of nonnegative integers satisfying
\begin{equation}\label{eq:decomp}
                     P(1)=P^L(1)T^L .
\end{equation}
For every admissible curve the matrix $p^\gamma(z)$ of
its layer multiplicities satisfies
\begin{equation}\label{eq:weighted}
 \boxed{\displaystyle
 (p^\gamma)'(1)=
       \sum_{L\in\mathcal L}\ord_u\gamma(L)\,
                         (P^L)'(1)T^L .}
\end{equation}
In particular the wall sum is
$P'(1)=\sum_L(P^L)'(1)T^L$. In the notation of Theorem~\ref{thm:main}(3),
$C^L=(P^L)'(1)T^L$.  Each contribution is determined
solely by canonical coefficients.
\end{theorem}
\begin{proof}
Write $D^L_\eta$ for the simple of label $\eta$ over $k_L$.
Set
\[
       T^L_{\eta\mu}=\dim_{k_L} f_\mu D^L_\eta
\]
using reduction at $L$ of the chosen lift. The free
$S$-module $f_\mu\Dl_\la$ has the same rank at the closed
point and at the generic point of the divisor. Counting
there by composition factors gives \eqref{eq:decomp}.
Each $P^L(1)$ has independent columns by the cellular
unitriangular submatrix on surviving labels. This proves
both uniqueness and independence of the lifts.

Apply the restricted pairing test of
Lemma~\ref{lem:extraction} over $S_{(L)}$. Here the
dimension of the image on a simple is $T^L_{\eta\mu}$.
By Proposition~\ref{prop:divisor}, summing the exponents
therefore gives
\[
        b_{\la\mu,L}=
           \big((P^L)'(1)T^L\big)_{\la\mu}.
\]
Taking the order of the factored determinant on $\gamma$
proves \eqref{eq:weighted}. The unramified weight wall
has contact one with every displayed divisor, since
$\zeta^r\ne-\zeta^r$ excludes $j=r$.
\end{proof}

\subsection{Partial sums of elementary exponents}
The same divisor calculation controls more than the
determinant. For fixed $\la,\mu$ let $N=P_{\la\mu}(1)$.
Expand polynomials as lists with repetitions, in increasing
degree, by writing
\[
 P_{\la\mu}(z)=\sum_{i=1}^N z^{a_i},\qquad
 (P^L(z)T^L)_{\la\mu}=\sum_{i=1}^N z^{a_i^L}.
\]
By Theorem~\ref{thm:contact} the two lists have the stated
common length. For $0\le k\le N$ set
\[
 s_k=\sum_{i\le k}a_i,\quad s_k^L=\sum_{i\le k}a_i^L,
        \qquad \delta_k=s_k-\sum_{L\in\mathcal L}s_k^L.
\]

\begin{theorem}[Bounds from the canonical matrices]\label{thm:bound}
All $\delta_k$ are nonnegative, with $\delta_0=\delta_N=0$.
Let $h_L=\ord_u\gamma(L)$ and
$p^\gamma_{\la\mu}(z)=\sum_{i=1}^Nz^{c_i}$ in increasing
degree. Then
\begin{equation}\label{eq:lower}
         \sum_{i\le k}c_i\ \ge\
             \sum_L h_Ls_k^L+h\delta_k .
\end{equation}
For each $k$ equality holds outside at most $\delta_k$
directions and holds for all curves if $\delta_k=0$.
If all $\delta_k$ vanish then every curve has
\[
              p^\gamma_{\la\mu}(z)
               =\sum_{i=1}^N z^{\sum_L h_L a_i^L}.
\]
\end{theorem}
\begin{proof}
For $G=G_{\la\mu}$, exactness of $f_\mu(-)$ on the generic
point of the divisor and Proposition~\ref{prop:divisor}
identify the elementary exponents over $S_{(L)}$ with
$a_i^L$. Hence the ideal $I_k(G)$ factors as
\[
              I_k(G)=\Big(\prod_L L^{s_k^L}\Big) B_k
\]
with $B_k\subseteq S$ an ideal. The minimum order of
$I_k(G)$ along curves of multiplicity one equals $s_k$.
Indeed the filtration is fixed on a dense open set of
directions by Theorem~\ref{thm:good} and remains so on
taking $f_\mu$. Apply Lemma~\ref{lem:leading}. Therefore
$\ord_\mm B_k=\delta_k\ge0$. At $k=N$ the determinant
factorization gives $B_N=S$. Substituting $\gamma$ gives
\eqref{eq:lower}. Any generator of $B_k$ of least order
has a nonzero homogeneous part of degree $\delta_k$.
Only its projective zeros can be exceptional. When
$\delta_k=0$ that generator is a unit. Taking differences
of successive equalities proves the final assertion.
\end{proof}

There is an exact count with multiplicity at a strict gap.
This observation also explains why exceptional directions
can matter even if the corresponding equation is absent
from a labelled determinant.

\begin{corollary}[The exceptional polynomial at a gap]\label{cor:gap}
If $0<k<N$ and $a_k<a_{k+1}$, the degree-$\delta_k$
parts of the normalized minors generating $B_k$ span a
one-dimensional space. For a nonzero generator of this
space, the exceptional directions in \eqref{eq:lower}
at $k$ are precisely its projective zeros.
\end{corollary}
\begin{proof}
Both residual flags of the pairing \eqref{eq:labelpair}
are fixed on the dense open set of Theorem~\ref{thm:good},
by taking respectively $f_\mu$ and $f_\mu^*$ of the same
cellular filtration. At a strict gap the leading exterior
matrix has rank one. In right and left Smith bases it is
supported on the first $k$ indices on both sides.
Consequently its bilinear form on the exterior powers
factors through the two determinant lines of the quotients
by the higher-exponent subspaces, which are fixed. It is
thus a multiple of one fixed rank-one matrix. Dividing out
the displayed divisor factors preserves this property
away from their directions. Proportionality of all the
degree-$\delta_k$ entries to a single polynomial follows
by density. The equality criterion in
Lemma~\ref{lem:leading}, applied after division, gives
the assertion.
\end{proof}

\section{Resolving the minor ideals and varying one row}\label{sec:all}

\subsection{Contact orders after point blowups}
The determinant in Theorem~\ref{thm:contact} computes the
first moment of each row and column entry. It gives the
full polynomial whenever the ungraded multiplicity is at
most one. Indeed $p^\gamma_{\la\mu}(1)=P_{\la\mu}(1)$
on every admissible curve, since the residual module is
fixed. If that number is one, then
\begin{equation}\label{eq:one}
 p^\gamma_{\la\mu}(z)=
       z^{\sum_L\ord_u\gamma(L)\,((P^L)'(1)T^L)_{\la\mu}} .
\end{equation}
For higher multiplicities we give a finite description
using all minors. Its input is the original chamber
pairing over the surface.

\begin{theorem}[All admissible curves]\label{thm:resolution}
There is a finite sequence of point blowups
$\pi:\widetilde S\to\Spec S$, depending only on the rank,
the centre and the chamber data, with the following property.
At a point above the centre let $D_1,\ldots,D_l$ be the
components through the point of the total exceptional
divisor together with the strict transforms of
\eqref{eq:lines}. One has $l\le2$. For a curve lifting to
that point let $h_a$ be its contact with $D_a$.
Write $b_{\la\mu,k,a}$ for the multiplicity of $D_a$ in
the pullback of $I_k(G_{\la\mu})$, with $b_{\la\mu,0,a}=0$.
Then
\begin{equation}\label{eq:contactfull}
 p^\gamma_{\la\mu}(z)=
 \sum_{k=1}^{\rank(f_\mu\Dl_\la)}
   z^{\,\sum_{a=1}^l
       (b_{\la\mu,k,a}-b_{\la\mu,k-1,a})h_a}.
\end{equation}
The multiplicities $b_{\la\mu,k,a}$ are fixed on the
surface before the curve is chosen.  Only the contacts
$h_a$ and the point above the centre depend on the curve.
\end{theorem}
\begin{proof}
Every nonempty minor ideal of a square matrix contains
its determinant, by expansion in minors. In $S$ divide
each such ideal by a greatest common divisor of its
generators. For the matrices of Lemma~\ref{lem:extraction}
these divisors have factors only in \eqref{eq:lines}.
The remaining ideal is either the unit ideal or
$\mm$-primary. Indeed a proper one has no prime divisor
of height one in this two-dimensional local factorial
ring.

Apply \cite[Tag 0AHH]{Stacks} as in Section~\ref{subsec:regular}
to the product of all remaining ideals and $\mm$. The
first blowup is at the origin and separates the distinct
lines. Each factor of an invertible product of nonzero
ideals in a domain is locally invertible. Indeed if $IJ=(g)$
locally, then $g^{-1}J$ is a fractional inverse to $I$.
Thus all pulled-back ideals are locally principal.
Their divisors lie on the exceptional curves and the
strict transforms of the original lines. After the first
blowup this union has simple normal crossings, meaning
that locally it is contained in one or both coordinate
axes of regular parameters. Each further point blowup
preserves this property, as the two charts show.

Every admissible curve has a unique lift at each step.
For instance the ratio of the coordinate of larger order
to one of smaller order is regular on the corresponding
chart, and two choices at equal orders agree on the overlap.
No indicated component contains the generic point of the
lifted curve. At its closed point the pulled-back minor
ideal is generated by a unit times the product of the
local equations to the powers $b_{\la\mu,k,a}$. Its
order is the sum $\sum_a b_{\la\mu,k,a}h_a$.
Successive differences give the elementary exponents by
\eqref{eq:minors}. Lemma~\ref{lem:extraction} gives exactly
\eqref{eq:contactfull}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(3)]
Theorem~\ref{thm:good} gives the common residual subspaces
away from finitely many directions.  Theorem~\ref{thm:contact}
gives the matrices $C^L$ over the original surface, and
Theorem~\ref{thm:resolution} gives the individual layer
multiplicities after point blowups.  Formula~\eqref{eq:liftedpolys}
transfers the statements to the split lifts.
\end{proof}

\begin{remark}
If the actual filtration is wanted at a point of this
surface, include also the minor ideals of the unrestricted
Gram matrices in the same product. After division of each
exterior matrix by its local ideal generator, its value
at the lifted point is nonzero. At every strict gap its
contraction kernel gives the corresponding subspace by
\eqref{eq:kernel}, since the generator contributes only
a common scalar to the leading matrix. Formula
\eqref{eq:contactfull} concerns composition factors. We do
not infer semisimplicity on arbitrary exceptional curves
from their dimensions.
\end{remark}

\begin{example}[Two independent contacts in rank two]\label{ex:two}
Return to Example~\ref{ex:e2}. Near $q=-1$, $\rho=1$
the equations are $X=0$ and $Y=0$. Put
$h_X=\ord_u X$, $h_Y=\ord_u Y$. In \eqref{eq:grams},
$k$ is a unit times $X$, $l$ a unit times $Y$, while
$d_0,p_0$ are units. Thus for every admissible curve the
complete matrix is
\[
 \begin{array}{c|cc}
  &D_A&D_C\\\hline
 A&1&0\\
 B&z^{h_X}&0\\
 C&0&1\\
 A'&z^{h_Y}&0\\
 B'&z^{h_X+h_Y}&0
 \end{array}
\]
This also follows from \eqref{eq:one}. Along $X=0$
the type $A$ contribution in the $D_A$ column is one
at $B,B'$. Along $Y=0$ the single-collision contribution
is one at $A',B'$. For the split lift of $\Ga=\{s,ts,sts\}$, with
constituents $B,C$, the two entries are $z^{h_X},1$.
The other middle left cell, with constituents $A',C$,
gives $z^{h_Y},1$. The two-sided polynomial matrix on the
middle cell is therefore
$\diag(z^{2h_X}+z^{2h_Y},1)$ by \eqref{eq:liftedpolys}.

\begin{center}
\begin{tikzpicture}[>=Stealth,x=1cm,y=1cm,every node/.style={font=\small}]
 \draw[->] (-.38,0)--(3.55,0) node[right] {$X$};
 \draw[->] (0,-.28)--(0,2.56) node[above] {$Y$};
 \draw[very thick] (0,0)--(2.12,2.12)
     node[above right] {$Y=X$};
 \draw[thick,dashed] (0,0) .. controls (1.1,0) and
       (2,.18) .. (3,1.52) node[right] {$h_Y>h_X$};
 \draw[thick,dotted] (0,0) .. controls (0,.9) and
       (.19,1.65) .. (.74,2.26) node[above] {$h_X>h_Y$};
 \fill (0,0) circle (1.7pt);
 \node[align=left,anchor=west] at (5.0,1.14)
 {$\begin{array}{c|ccc}
     (h_X,h_Y)&B&A'&B'\\ \hline
      (1,1)&1&1&2\\
      (1,3)&1&3&4\\
      (2,1)&2&1&3
   \end{array}$};
\end{tikzpicture}
\end{center}
The table gives the degrees for three pairs of contact
orders. For instance
$q=-(1+u)$, $\rho=1+u^a$ for $a\ge1$ gives degrees
$1,a,1+a$. The centre and the order of $q+1$ alone
do not determine the filtration.
\end{example}

\subsection{A change of layers with the same Jantzen sum}
We now exhibit a direction detected by smaller minors
even though the corresponding linear factor is absent
from the determinant of the entire cell form.
To abbreviate partitions we concatenate their parts, and
write a dash for the empty partition.

\begin{proposition}[A fixed row of Jantzen sums]\label{prop:B6}
Take $n=6$, $r=4$, $e=2$, so $q=-\exp X$ and
$\rho=-\exp Y$. Take the upper chamber and set
$\la=(31,2)$ and $\mu=(51,{-})$. For an admissible curve
put
\[
 h_X=\ord_u X,\qquad h_j=\ord_u(Y-jX),\qquad
 t=\min\{h_{-1},2h\},\qquad
 s=h_X+h_{-3}+h_1+h_3 .
\]
Then
\begin{equation}\label{eq:B6}
            p^\gamma_{\la\mu}(z)=z^t+z^{s-t}.
\end{equation}
In particular the curves $(X,Y)=(u,4u)$ and
$(u,-u+u^2)$ give the same class
$\sum_{i>0}[J^i_\gamma\red{\Dl}_\la]$, but the entries
for $D_\mu$ are $z+z^3$ and $2z^2$, respectively.
\end{proposition}

\begin{proof}
We calculate on a four-dimensional summand of a
$45$-dimensional cell. The calculation has three steps.

\smallskip
\noindent\emph{The residual projection.}
For charge $(3,0)$ the root residues of the two components
are $1,0$ modulo $2$. Let $f$ be the self-adjoint projection
to the residue word $101001$, where a $1$ means Murphy
eigenvalue $-1$ after reduction. We claim that $f$ has
rank two on $D_\mu$ and zero on every other simple.
In the Fock space put $f_0^{(2)}=f_0^2/(z+z^{-1})$.
The vector
\[
             f_1 f_0^{(2)} f_1 f_0 f_1|\emp\rangle
\]
is $G_\mu^{(3,0)}$ and its coefficient at $\la$ is
$z+z^3$. Here and below the empty vector has both
components empty. For details, the first three additions
give the four terms
\[
 |3,{-}\rangle+z|111,{-}\rangle+z|1,2\rangle+
                              z^2|1,11\rangle .
\]
The node rule gives the following list after the divided
power. The last column is the least degree contributed
after the final $f_1$, including the degree already present.
\[
\begin{array}{clc}
\toprule
 \text{degree}& \text{labels before the last addition}
                              &\text{least final degree}\\
\midrule
 0&(41,{-})&0\\
 1&(4,1),\ (2111,{-}),\ (21,2)&1\\
 2&(31,1)&1\\
 2&(211,1),\ (2,3),\ (21,11)&2\\
 3&(1111,1),\ (11,3),\ (2,111)&3\\
 4&(11,111)&4\\
\bottomrule
\end{array}
\]
Every listed coefficient is the indicated monomial.
Only the addition to $(41,{-})$ giving $\mu$ has degree
zero. The two contributions to $\la$ come from $(21,2)$
and $(31,1)$, of final degrees one and three.
Bar invariance proves the claim about the vector.
At $z=1$ the undivided word gives twice the column of
$\mu$.  By Section~\ref{subsec:small} the rank of $f$
on $D_\mu$ is two and on all other simples it is zero.
In particular $f\Dl_\la$ has rank four.

\smallskip
\noindent\emph{The four norms.}
For the only extra collision, at $j=5$, the contents
$\mathcal C_5(\la)=\{0,1,4,5,6,7\}$ have a gap at $2$.
By Lemma~\ref{lem:isolate} we can use the Murphy form of
shape $\xi=(11,211)$ projected to the complementary word
$010110$.  Denote this projection by $f'$.

Name the six boxes in row order $A,a,B,C,D,E$. Their
generic eigenvalues, in that order, are
\[
                \rho,\quad \rho/q,\quad 1,\quad q,\quad
                         q^{-1},\quad q^{-2}.
\]
Read a tableau as the list of boxes containing $1$ to $6$.
The four possible lists and their seminormal squared norms
are given below, up to units of $S$, with $L_j=Y-jX$.
\begin{equation}\label{eq:four}
\begin{array}{ll}
\toprule
 \text{box list}&\gamma\\
\midrule
 BAaCDE & X L_{-1}\\
 BAaDCE & L_{-1}/X\\
 BDEACa & X L_{-3}L_1^2 L_3/L_{-1}\\
 BDECAa & X L_{-3}L_3/L_{-1}\\
\bottomrule
\end{array}
\end{equation}
To obtain the table, start with
$\gamma_0=(1+q)(\rho-1)(\rho/q-1)$ and multiply by
$R(x,y)$ of \eqref{eq:norm} for each inverted pair in
the list relative to $AaBCDE$. For instance the first
norm is exactly
\[
 \gamma_1=\gamma_0 R(\rho/q,1)R(\rho,1)
          =(1+q)(\rho-q^2)(q\rho-1).
\]
The second list adds the pair $CD$. To pass to the
third list add $AD$, $AE$, $aC$, $aD$, $aE$ and $CE$.
The fourth list adds only $AC$.

The projected Murphy vectors form an integral basis
as in Section~\ref{subsec:murphy}.  Their transition to
the four selected seminormal vectors has determinant one.
Thus the integral Gram matrix $G$ has determinant a
unit times $(X L_{-3}L_1 L_3)^2$.

\smallskip
\noindent\emph{The leading matrix.}
Write $v'=m_{t^\xi}g_2g_1 f'$. The first list in
\eqref{eq:four} is the most dominant selected tableau,
so $v'$ is its seminormal vector. The next projected
Murphy vector is $v'g_4$, as the two exchanged positions
have the same residual eigenvalue. The diagonal coefficient
of $g_4$ in the first vector is
$(q-1)q^{-1}/(q^{-1}-q)=-1/(1+q)$. By the quadratic
relation the first two rows and columns of $G$ form
\begin{equation}\label{eq:minorB6}
  (\rho-q^2)(q\rho-1)
    \begin{pmatrix}1+q&-1\\-1&q^2+1\end{pmatrix}.
\end{equation}
In particular an entry is a unit times $L_{-1}$.

Put $L=L_{-1}$ and $Q=X L_{-3}L_1L_3$.
In the projected Murphy basis write
\[
        G=\begin{pmatrix}L U&B\\ B^\tr&D\end{pmatrix},
                 \qquad U\in\GL_2(S)
\]
by \eqref{eq:minorB6}. We will prove directly that its
entry ideal is $(L,X^2)$. Orthogonally project the last
two vectors off the first two over the fraction field.
Their images are $u_3,u_3g_4$, where $u_3$ is the
third seminormal vector in \eqref{eq:four}. Indeed the
third projected Murphy vector has coefficient one on
$u_3$ and earlier corrections, and the fourth is obtained
by $g_4$. The first pair is stable under $g_4$.
The norm of $u_3$ is a unit times $Q L_1/L$. The diagonal
coefficient $(q-1)q/(q-\rho)$ of $g_4$ here is a unit
times $L_1^{-1}$. The same two-vector calculation as in
\eqref{eq:minorB6} therefore gives the Schur complement
\begin{equation}\label{eq:SchurB6}
    D-L^{-1} B^\tr U^{-1}B=(Q/L)U',
                         \qquad U'\in\GL_2(S).
\end{equation}
Indeed, after factoring out $Q/L$ the top left entry
is a multiple of $L_1$, the off-diagonal entries are
units and the lower right entry is integral.

Reduce $L$ times \eqref{eq:SchurB6} modulo $L$.
In $S/(L)=\C[[X]]$ this gives
$B^\tr U^{-1}B=-Q U'$, with $Q$ of order four.
The matrix $B$ modulo $L$ is the pairing of the
first pair with the quotient by that pair, since the
first pair is totally isotropic modulo $L$. It is
contravariant for $g_4,Y_4$. In each rank-two module
the basis $b,bg_4$ gives
\[
 bY_4=x b,\qquad (bg_4)Y_4=y\,bg_4-(q-1)y b,\qquad
 (bg_4)g_4=q b+(q-1)bg_4,
\]
with $(x,y)=(q,q^{-1})$ and $(\rho,q)$, respectively.
At the closed point $x=y=-1$. The unique eigenline
of $Y_4$ is spanned by $b$, and $g_4$ moves it. Hence
both modules are irreducible for these operators at
the closed point. Divide $B$ modulo $L$ by the highest
common power $X^c$ of its entries. The reduction is a
nonzero contravariant pairing of these irreducibles,
so it is invertible. The matrix identity modulo $L$
gives $2c=4$.

We may now add integral combinations of the first pair
to the last two vectors to arrange $B=X^2B_0$ with
$B_0$ invertible. Indeed the unwanted part is divisible
by $L$, and $U$ is invertible. The Schur complement
is unchanged. Equation~\eqref{eq:SchurB6} implies
$LD\in\mm^4$ entrywise in this new basis, so
$D\in\mm^3$. This proves the assertion on the entry
ideal. The argument uses the integral Murphy form and
the ungraded simple labelling, independently of the
geometric filtration comparison.

Every layer contributes twice its $D_\mu$ multiplicity
to the projected dimension, by the first step. Thus
the four exponents are $a,a,b,b$ with $a\le b$ and
$a+b=s$. The entry ideal gives
$a=\min\{h_{-1},2h_X\}=\min\{h_{-1},2h\}$, since
$h_X>h$ implies $h_{-1}=h$. This proves
\eqref{eq:B6}.

Finally the only contact that changes between the two
stated curves is $h_{-1}$. At $\rho=q^{-1}$ the multiset
$\{-2,-1,0,0,1,1\}$ singles out $\la$. Each component
must have a box of content $1$, since repeating that
content in either component would force a box of
content $2$. Their first rows therefore have lengths
three and two. The remaining box has content $-2$,
so it lies in the first component. Thus the same central
separation argument isolates $\la$ on this divisor.
The projected algebra is a unital single cellular
section, so its form is perfect there by
\eqref{eq:tensor}. Each restricted pairing
\eqref{eq:labelpair} of this row is then perfect there
as well. The exponent of $Y+X$ in each of their
determinants is zero. By Lemma~\ref{lem:extraction} all
simple multiplicities in the Jantzen sum consequently
agree on the two curves. For the column of $\mu$ the
change of layers is recorded below.
\[
\begin{array}{c@{\quad}cccc@{\quad}cc}
\toprule
(X,Y)&h_{-1}&s&t&s-t&p^\gamma_{\la\mu}(z)&
          (p^\gamma_{\la\mu})'(1)\\
\midrule
 (u,4u)&1&4&1&3&z+z^3&4\\
 (u,-u+u^2)&2&4&2&2&2z^2&4\\
\bottomrule
\end{array}\qedhere
\]
\end{proof}

This example realizes the exceptional direction of
Corollary~\ref{cor:gap}. The wall exponents at $(\la,\mu)$
are $1,3$. By \eqref{eq:B6} the determinant for one copy
of the simple has order one along each factor of $Q$ and
zero on the other divisors. Indeed the contact with any
one line can be raised while the remaining contacts are
one. Thus every divisor list has first entry zero, so
$\delta_1=1$. The extra linear equation is $Y+X$.
In the blowup chart $Y=Xw$ the entry ideal of $G$ becomes
$X(w+1,X)$. One more blowup at $(X,w)=(0,-1)$ makes it
principal. This explains the cutoff at $2h$ in
\eqref{eq:B6}.

\begin{corollary}[A nonsemisimple layer]\label{cor:nonsimple}
In Proposition~\ref{prop:B6} suppose $h_{-1}\ge 2h$.
The degree-$2h$ layer of the chamber cell module of
label $(31,2)$ is not semisimple. In particular this
occurs in degree two for $X=u$, $Y=-u+u^2$.
\end{corollary}
\begin{proof}
We use a second projection $g$ for the word $101010$.
The Fock vector for that word is
\begin{equation}\label{eq:word}
 f_0 f_1 f_0 f_1 f_0 f_1|\emp\rangle
     =G_{(6,{-})}+G_{(42,{-})}+G_{(21,21)}
\end{equation}
at charge $(3,0)$, and its coefficient at $(31,2)$ is
$2z^2$. We include the node calculation. Starting with
the four terms after the first three additions in the
preceding proof, the next two additions give the following
list. An entry repeated at different degrees contributes
at both, and a prefactor denotes multiplicity.
\[
\begin{array}{cl}
\toprule
 \text{degree}& \text{labels after }10101\\
\midrule
 0&(5,{-}),\ (32,{-})\\
 1&2(311,{-}),\ 2(3,2),\ (2,21)\\
 2&2(3,11),\ (221,{-}),\ (11111,{-}),\
     2(111,2),\ (11,21),\ (1,4)\\
 3&2(111,11),\ (1,31),\ (2,21),\ (1,211)\\
 4&(11,21),\ (1,1111)\\
\bottomrule
\end{array}
\]
The last $f_0$ lowers a degree only on $(2,21)$,
by one. Its degree-zero output and those from the first
line give precisely the three leading terms in
\eqref{eq:word}. Only $2(3,2)$ contributes to $(31,2)$,
giving $2z^2$. Since the vector is bar invariant and has
no negative degrees, the three leading terms determine
it. As in the proof of Proposition~\ref{prop:B6},
specialization at $z=1$ determines the ranks of $g$ on
the simples. In particular $gD_\mu=0$.

In the Murphy calculation let $g'$ be the corresponding
projection to $010101$. The two lists are $BAaDEC$
and $BDEAaC$. By \eqref{eq:norm} the first norm is the
second norm of \eqref{eq:four} times $R(q,q^{-2})$, and
the second is the third norm there divided by
$R(q,\rho/q)$. Their product is a unit times
$X^2 L_{-3}L_1$. The first selected tableau is
the more dominant one. In the projected Murphy basis
the first diagonal entry is thus its norm, a unit times
$X L_{-1}$. Denote the off-diagonal entry by $b$.
Modulo $X$ the determinant identity implies $X\mid b$.
Modulo $L_{-1}$ it gives order two in $X$ for $b$.
It follows that $b\in\mm^2$. The determinant identity
then puts the other diagonal entry in $\mm^2$ as well.
Since $h_{-1}\ge 2h>h$, we have $h_X=h$ and
$h_j=h$ for every $j\ne-1$. The entries therefore
have order at least $2h$, and the determinant has
order $4h$. Both exponents are $2h$. The exponents in
the first projection are all $2h$ by
Proposition~\ref{prop:B6}. Both projected residual
spaces are therefore entirely in degree $2h$.

Work with right modules in the Murphy presentation.
The vector $w'=v'g_4$ from \eqref{eq:minorB6} satisfies
\[
                       w'g_5 g'=u_{BAaDEC}.
\]
In fact $w'$ is the second seminormal vector of
\eqref{eq:four} plus a multiple of the first. The first
has entries $5,6$ in the same column, so contributes
nothing after projection. Swapping them in the second
gives the less dominant tableau $BAaDEC$, with coefficient
one by \eqref{eq:norm}. The right side is integral by
the displayed identity and has a unit leading Murphy
coefficient. Its residue is therefore nonzero in
degree $2h$. But on a semisimple layer every
operator from the $f'$-space to the $g'$-space given by
right multiplication followed by projection would be
zero. Only the simple corresponding to $D_\mu$ meets
the first space, and that simple misses the second.
This proves the assertion.
\end{proof}

\begin{corollary}[The whole wall quotient in rank six]\label{cor:whole}
Let $\cc$ be the wall two-sided cell containing the
shape $\la$ of Proposition~\ref{prop:B6}, and let
$\Ga\subseteq\cc$ be any wall left cell. The two curves
there give equal Jantzen sums for the split lifts of
both $M_\Ga$ and $A_\cc$. For $M_\Ga$ the two polynomials
at $D_\mu$ are $z+z^3$ and $2z^2$. For $A_\cc$ the
polynomials at $D_\mu\otimes D_\mu^\circ$ are
$z^2+2z^4+z^6$ and $4z^4$. On the second curve the
indicated modules have nonsemisimple layers in degrees
two and four, respectively.
\end{corollary}
\begin{proof}
Here $\mathcal C_4(\la)=\{0,1,3,4,5,6\}$ has a gap at
$2$.  The test following Lemma~\ref{lem:isolate} and
Lemma~\ref{lem:contents} give $\Lambda_\cc=\{\la\}$.
At rank $r-1$ there is exactly one recording tableau
of each occurring shape in the class, by the wall input
in Section~\ref{sec:pre}. Hence $m_{\Ga\la}=1$.

Apply \eqref{eq:liftedpolys}. The two curves give the
same row at $z=1$ and the same row derivative by
Proposition~\ref{prop:B6}, hence equal derivatives also
on all two-sided entries. In the convolution the tensor
square, with right twist, of the degree-two layer is a
direct summand of the degree-four layer. It is already
nonsemisimple on restriction to the left action by
Corollary~\ref{cor:nonsimple}. A semisimple bimodule would
restrict to a semisimple left module, since each simple
bimodule over the split algebra is an outer tensor product.
\end{proof}

\begin{corollary}[Two valuations with the same sum]\label{cor:val6}
The conclusions of Corollary~\ref{cor:whole} hold for
two discrete valuations of $\Q(v,V)$ with the same
centre on $\RR$, the same residue field $\Q(\ii)$,
and $\ord(q+1)=1$ for both.
\end{corollary}
\begin{proof}
Use the two substitutions
\[
  v=\ii(1+u)^{1/2},\qquad
  V=(1+u)^{\theta/2}\exp(u^2/2),\qquad
  \theta=4,\ -1 .
\]
The injectivity argument in Corollary~\ref{cor:oneval}
applies to both. Restrict the $u$-adic valuation.
The centre is the kernel of evaluation at $(\ii,1)$,
the residue field lies in $\Q(\ii)$ and contains $\ii$,
and $q+1=-u$ has order one. In logarithmic coordinates
$X=\log(1+u)$ and $Y=\theta X+u^2$.
The two contact lists are the ones in
Proposition~\ref{prop:B6}. Its formula and determinant
argument therefore apply, and the second substitution
satisfies $h_{-1}=2h$. The Smith tests, simple labels and
semisimplicity are preserved and detected by extension
to $\C$ as in Corollary~\ref{cor:field}.
\end{proof}

In the rank-one valuation example of
\cite[Proposition~8.9]{ZJ} the sum changes. Here even the
sum for the entire specified quotient agrees. The two
valuations act on the field with independent parameters.
On the field of the wall itself one must impose $V=v^4$,
and only the unramified wall answer applies for the
normalized valuation at the prescribed centre.

\begin{example}[A row distinguishing the two curves]\label{ex:rowgap}
The conclusion of Proposition~\ref{prop:B6} concerns the
entire row of $(31,2)$.  To see what happens elsewhere
in the matrix, take $\eta_-=(\emp,(1^6))$.  The second
formula of \eqref{eq:signforms} gives
\[
 \ord_u g^4_{\eta_-}=3h_X+h_{-1}+h_{-3}+h_{-5}.
\]
Indeed the three even quantum integers contribute $3h_X$,
and the odd indices in the remaining product give the other
three orders.  For $X=u$ and $Y=4u$ this row has a single
entry $z^6$.  For $Y=-u+u^2$ it has $z^7$ in the same
column.  Thus the full matrices of derivatives differ.
\end{example}

\section{The first rank with varying layer multiplicities}\label{sec:first}

In Example~\ref{ex:rowgap} a singular line still distinguishes
the two curves.  We now fix the contact with \emph{every}
singular line.  The change of layers can already be seen
on a single Murphy lattice, without assuming the KL cell
or affine comparison theorems.  We first prove that assertion
and then identify the corresponding wall cell.

\subsection{Two transverse directions}\label{subsec:transverse}
Use $q=-\exp X$, $\rho=-\exp Y$ and $S=\C[[X,Y]]$.
In any rank the singular lines at this point are $X=0$
when $n\ge2$ and $Y=jX$ for odd $j$ with $-n<j<n$.
In particular $Y=0$ is not among them.  Set
\begin{equation}\label{eq:newarcs}
       \gamma_4:(X,Y)=(u,4u),\qquad
       \gamma_0:(X,Y)=(u,0).
\end{equation}
Every singular line has contact one with both curves.
Lemma~\ref{lem:extraction} therefore gives identical Jantzen
sums on these curves for all rows of any fixed cellular
datum.  In rank six let $M$ be the right Murphy lattice of
shape $\xi=((2,1),(2,1))$, of rank $\binom63\,2^2=80$.
Let $f=e(101001)$, using the binary convention of
Section~\ref{subsec:murphy}.  We use the same letter $f$
for its reduction.  For an admissible curve put
\begin{equation}\label{eq:st6}
  t=\min\{\ord_uY,2\ord_uX\},\qquad
  s=\sum_{j\in\{-3,-1,1,3\}}\ord_u(Y-jX).
\end{equation}

\begin{theorem}[All original contact orders fixed]\label{thm:contactsix}
Exactly one isomorphism class $D_*$ of composition factors of
$\red M$ satisfies $D_*f\ne0$.  It has $\dim D_* f=2$ and
multiplicity two.  On every admissible curve,
\begin{equation}\label{eq:change6}
                 p^\gamma_{M,D_*}(z)=z^t+z^{s-t}.
\end{equation}
If every original singular line has contact $k\ge1$,
this entry takes exactly $k+1$ different values,
\[
                 z^{k+j}+z^{3k-j},\qquad 0\le j\le k .
\]
In particular it is $z+z^3$ on $\gamma_4$ and $2z^2$ on
$\gamma_0$.  The degree-two layer on $\gamma_0$ is not
semisimple.
\end{theorem}

\begin{proof}
Name the boxes in row order $A,B,C$ in the first diagram
and $D,E,F$ in the second.  Their Murphy eigenvalues are
\[
\begin{array}{c|ccc|ccc}
\text{box}&A&B&C&D&E&F\\ \hline
\text{eigenvalue}&\rho&\rho q&\rho/q&1&q&q^{-1}\\
\text{residue}&1&0&0&0&1&1
\end{array}
\]
The first box in each component must precede the other two.
The first letter of $101001$ forces $A$.  The second box
must be $D$, since $B$ or $C$ would leave no possible
third box of residue one.  This gives exactly the four lists
\begin{equation}\label{eq:fournew}
         ADEBCF,\quad ADECBF,\quad ADFBCE,\quad ADFCBE .
\end{equation}
Write $m$ for the initial Murphy vector $ABCDEF$ and
$g_\pi=g_3g_2g_4g_3$.  By Section~\ref{subsec:murphy}
an integral basis of $Mf$, in the order \eqref{eq:fournew}, is
\[
      m g_\pi f,\qquad m g_\pi g_4 f,\qquad
      m g_5 g_\pi f,\qquad m g_5 g_\pi g_4 f .
\]

\smallskip
\noindent\emph{The integral pairing.}
Write $d_q=1+q$, $a_q=-1/d_q$, $b_q=q(1+q+q^2)$ and
$\pi_j=\rho-q^j$.  Define
\[
 A_+=q^4\pi_0\,\frac{\pi_{-2}}{\pi_2}\pi_1\pi_3,\qquad
 A_-=q^4\pi_0\,\frac{\pi_2}{\pi_{-2}}\pi_{-1}\pi_{-3}.
\]
The factors $\pi_{\pm2}$ are units.  The Gram matrix in
the indicated basis is
\begin{equation}\label{eq:newgram}
 \begin{aligned}
 G&=H\otimes U,\\
 H&=\begin{pmatrix}
   d_qA_+&-A_+\\-A_+&(A_++b_q A_-)/d_q
   \end{pmatrix},&
 U&=\begin{pmatrix}d_q&-1\\-1&1+q^2\end{pmatrix}.
 \end{aligned}
\end{equation}
Here $\det U=b_q$ is a unit.  The last entry of $H$ is
integral since $A_+=A_-$ and $b_q=-1$ at $q=-1$
with $\rho$ free.

To derive \eqref{eq:newgram}, apply \eqref{eq:norm}.
For the within-component pairs $(B,C)$ and $(E,F)$ the
diagonal coefficient and norm ratio are $a_q$ and
$b_q/d_q^2$.  In applying $g_\pi$ to either $ABCDEF$
or $ABCDFE$, all four swaps are necessary.  The box $D$
must pass $B,C$, and then $E$ or $F$ must pass both.
Any diagonal choice leaves a vector killed by $f$, even
after a final $g_4$, since positions four and five of
the word have the same residue.  Thus the transition,
with the projected Murphy vectors as rows in seminormal
coordinates, is
\begin{equation}\label{eq:unitri}
         T\otimes T,\qquad T=\begin{pmatrix}1&0\\a_q&1\end{pmatrix}.
\end{equation}
The initial norm is $d_q^2\pi_0\pi_{-1}\pi_1$.
For a cross swap, with $j=t'-s'$,
\[
             R(\rho q^{s'},q^{t'})
                =q\pi_{j-1}\pi_{j+1}/\pi_j^2 .
\]
The four differences $j$ form the multiset $\{-1,1,0,2\}$
when $E$ moves, and $\{-1,1,-2,0\}$ when $F$ moves.
Multiplying the ratios and allowing the two within-component
swaps gives the diagonal of norms
\[
          d_q^2 A_+,\qquad b_q A_+,\qquad
          b_q A_-,\qquad b_q^2 A_-/d_q^2 .
\]
Congruence by \eqref{eq:unitri} gives \eqref{eq:newgram}.

\smallskip
\noindent\emph{The two elementary exponents of $H$.}
We claim that
\begin{equation}\label{eq:ideals6}
               \det H=b_q A_+A_-,\qquad I_1(H)=(Y,X^2).
\end{equation}
The determinant follows by expansion.  The initial terms of
$A_\pm$ are $-2(Y\mp X)(Y\mp3X)$.  As
$d_q=-X+O(X^2)$, the lower right entry of $H$ is
$-16Y$ modulo $\mm^2$.  The off-diagonal entry is $6X^2$
modulo $\mm(Y,X^2)$.  All entries belong to $(Y,X^2)$,
and their classes span $(Y,X^2)/\mm(Y,X^2)$.  Nakayama's
lemma proves the second assertion.
Now $\pi_j\doteq Y-jX$ for odd $j$.  Thus $H$ has
exponents $t,s-t$ and $G$ has exponents $t,t,s-t,s-t$.
Since $f^*=f$, these are the degrees of the projected layers.
For both curves of \eqref{eq:newarcs} we have $s=4$,
while $t=1$ for $\gamma_4$ and $t=2$ for $\gamma_0$.

\smallskip
\noindent\emph{The simple in the projection.}
There is no one-dimensional subquotient of $\red M f$
over $f\red{\HH}_6 f$.  Indeed $g_4$ preserves the selected
space by equality of the adjacent residues.  On such a
subquotient $g_4$ would act by $-1$ and $Y_4,Y_5$ by $1$,
contradicting $g_4Y_4g_4=-Y_5$.  Thus any simple $D_*$ seen
in the projected degree one on $\gamma_4$ has $\dim D_* f=2$.
It must occur in degree three as well.  Otherwise its
coefficient in the Jantzen sum would be one, whereas on
$\gamma_0$ this coefficient is even since the projection
is concentrated in degree two.  This would contradict
Lemma~\ref{lem:extraction}.  These two copies exhaust the
projection.  Exactness of restriction to the corner proves
\eqref{eq:change6} for every admissible curve.

\smallskip
\noindent\emph{The action on the middle layer.}
The operator $L=Y_5+Y_6$ commutes with $f$ and is nilpotent
on $\red M f$, since the two commuting generalized eigenvalues
there are $1,-1$.  In \eqref{eq:unitri}, $Y_6$ acts on the
first factor and $Y_5$ on the second.  The respective
diagonal pairs in seminormal coordinates are $(q^{-1},q)$
and $(\rho q^{-1},\rho q)$.  A diagonal pair $(x,y)$
conjugated by $T$ has lower left entry $a_q(x-y)$.
After reduction, in row coordinates,
\begin{equation}\label{eq:nil}
 \begin{split}
 L&=2N\otimes I-2I\otimes N,\qquad
             N=\begin{pmatrix}0&0\\1&0\end{pmatrix},\\
 L^2&=-8N\otimes N\ne0 .
 \end{split}
\end{equation}
On $\gamma_4$ the projected filtration has two
two-dimensional factors.  On $\gamma_0$ the same residual
space is the projection of the entire degree-two layer.
If that layer were semisimple, so would be its projection.
The first filtration would split over the corner algebra.
On each two-dimensional factor the nilpotent $fLf$
has square zero, contrary to \eqref{eq:nil} on their
direct sum.

Finally suppose every $h_L=k$.  Then $\ord_u X=k$,
$\ord_u Y\ge k$ and $s=4k$.  Thus $k\le t\le2k$.
Every value $t=k+j$ occurs by taking $X=u^k$ and
\[
            Y=4u^k\quad(j=0),\qquad
            Y=u^{k+j}\quad(1\le j\le k).
\]
The claimed list follows from \eqref{eq:change6}.
\end{proof}

\begin{example}[The point missed by the singular lines]\label{ex:blowchart}
In the blowup chart $Y=XZ$, the strict transforms of
$Y=jX$ are $Z=j$ for odd $j$.  The transform of $X=0$
is in the other chart.  These branches are now separated,
but the pullback of $I_1(H)$ is $X(Z,X)$.  A second blowup
is needed at $(X,Z)=(0,0)$, away from all the strict transforms.

\begin{center}
\begin{tikzpicture}[>=Stealth,every node/.style={font=\small},x=1cm,y=1cm]
 \begin{scope}
 \draw[thick] (0,-1.32)--(0,1.32) node[above] {$X=0$};
 \foreach \j in {-1,1,-3,3,-5,5}{
  \draw[black!65] ({-1.21/\j},-1.21)--({1.21/\j},1.21);}
 \draw[very thick,dashed] (-1.75,0)--(1.75,0) node[right] {$Y=0$};
 \fill (0,0) circle (1.6pt);
 \node at (0,-1.84) {$I_1(H)=(Y,X^2)$};
 \end{scope}
 \draw[<-] (3.23,0)--(4.90,0) node[midway,above] {$Y=XZ$};
 \begin{scope}[shift={(7.17,0)}]
  \draw[thick] (0,-1.32)--(0,1.32) node[above] {$X=0$};
  \foreach \j in {-1,1}{
    \draw[black!65] (-1.52,\j)--(1.52,\j) node[right] {$Z=\j$};}
  \draw[very thick,dashed] (-1.52,0)--(1.52,0) node[right] {$Z=0$};
  \fill (0,0) circle (2.2pt);
  \draw[->] (-1.3,.5) node[above right] {centre}--(-.09,.05);
  \node at (0,-1.84) {$X(Z,X)$};
 \end{scope}
\end{tikzpicture}
\end{center}
The dashed line is the exceptional tangent for the entry
ideal.  In the chart $Z=XZ'$ the ideal is $(X^2)$,
and in the chart $X=ZX'$ it is $(Z^2X')$.  For instance
the following curves all have $X=u^3$ and all the original
contact orders equal to three.
\[
\begin{array}{c|cccc}
\toprule
Y&4u^3&u^4&u^5&u^6\\ \midrule
t&3&4&5&6\\
p^\gamma_{M,D_*}&z^3+z^9&z^4+z^8&z^5+z^7&2z^6\\
(p^\gamma_{M,D_*})'(1)&12&12&12&12\\ \bottomrule
\end{array}
\]
The last three curves lift to the same point on the
first exceptional divisor, with different orders in
the ideal $(Z,X)$.  The last projected layer is again
nonsemisimple by \eqref{eq:nil}.
\end{example}

\subsection{The corresponding chamber and wall lattices}

\begin{corollary}[The upper chamber at the fourth wall]\label{cor:label6}
For $n=6$, $r=4$, $e=2$, $d=4$, take
$\la=(21,21)$ and $\mu=(4,2)$ in the partition notation
of Section~\ref{sec:all}.  Then
\[
                        p^\gamma_{\la\mu}(z)=z^t+z^{s-t}
\]
with $s,t$ as in \eqref{eq:st6}.  All chamber rows have
the same Jantzen sums on $\gamma_4$ and $\gamma_0$.
On $\gamma_0$ the split lifts of the wall left cells with
this label have a nonsemisimple second layer.  The split
lift of their two-sided quotient has a nonsemisimple fourth
layer.
\end{corollary}
\begin{proof}
The only extra prime in Lemma~\ref{lem:isolate} occurs
at $j=5$.  The multiset
$\mathcal C_5(\la)=\{-1,0,1,4,5,6\}$ has a gap at $2$.
The reversed transpose fixes $\la$, and the word of
Theorem~\ref{thm:contactsix} becomes $010110$ in the
chamber convention.  The integral comparison therefore applies over $S$ and
on every admissible curve through the point.

For the name of the simple, take charge $(3,0)$.  We claim
\begin{equation}\label{eq:F6}
 \pow{010110}= f_0 f_1^{(2)} f_0 f_1 f_0\vv{\emp}
                    =\G_{(4,2)}.
\end{equation}
After $010$ the terms are $(2,1),(11,1),(-,3),(-,111)$
of degrees $0,1,1,2$, respectively.  Formula~\eqref{eq:wordrule}
gives the following table after the divided power.  The last
column includes the degree already present.
\[
\begin{array}{clc}
\toprule
\text{Degree}&\text{Labels after }01011&\text{Least final degree}\\ \midrule
0 &(3,2)&0\\
1 &(3,11),\ (111,2),\ (1,4)&1\\
2 &(2,21)&1\\
2 &(111,11),\ (1,31),\ (1,211)&2\\
3 &(11,21),\ (-,41),\ (1,1111)&3\\
4 &(-,2111)&4\\\bottomrule
\end{array}
\]
Only $(4,2)$ occurs in degree zero after the last addition.
The two paths to $\la$ through $(2,21)$ and $(11,21)$
give degrees one and three.  The bar criterion in
Section~\ref{subsec:small} proves \eqref{eq:F6}.
At $z=1$ the undivided word gives twice the column of
$\mu$.  Hence the projector has rank two on $D_\mu$
and vanishes on all the other simples.  Apply
Theorem~\ref{thm:contactsix} and Lemma~\ref{lem:extraction}.

Finally $\mathcal C_4(\la)=\{-1,0,1,3,4,5\}$ again has a
gap at $2$.  Lemma~\ref{lem:contents} gives a singleton
two-sided support.  Every left cell there has one copy
of $\la$ by the recording-tableau description in
Section~\ref{subsec:cellinput}.  As in
Corollary~\ref{cor:whole}, the second layer tensored
with its right twist is a direct summand in degree four.
Restriction to the left action proves nonsemisimplicity.
\end{proof}

The upper bound of Theorem~\ref{thm:bound} on the number
of exceptional directions is attained here.  The exponents
on the wall are $1,3$.  By \eqref{eq:st6} the restricted
determinant has order one on each of $Y=\pm X,Y=\pm3X$
and order zero on all other branches.  This follows by
increasing one contact while leaving the others equal to one.
Thus $s_1^L=0$ for every $L$ and $\delta_1=1$.
The single exceptional direction of Corollary~\ref{cor:gap}
is $Y=0$.  It is outside the open charge interval $3<\theta<5$
of Theorem~\ref{thm:even}.  Both directions are being tested
on the same chamber lattice.

\begin{example}[Two valuations with identical contact orders]\label{ex:valuations}
For $\theta=4,0$ set
\[
    v=\ii(1+u)^{1/2},\qquad
    V=(1+u)^{\theta/2}\exp(u^2/2).
\]
The argument of Corollary~\ref{cor:oneval} gives two
discrete valuations of $\Q(v,V)$ with centre $(v^2+1,V-1)$
on $\RR$, residue field $\Q(\ii)$ and $\ord_u(q+1)=1$.
Here $X=\log(1+u)$ and $Y=\theta X+u^2$.  The original
contacts are still all one and the two values of $t$ are
one and two.  Thus the change in \eqref{eq:change6}
persists for valuations of the field of independent
parameters.  Imposing $V=v^4$ would instead leave only
the prescribed one-variable wall valuation.
\end{example}

\subsection{The lower bound on the rank}
The bound concerns the polynomials for a single generic
label.  It does not assert a lower bound for changes of
subspaces or of extension classes.

\begin{proposition}[Minimal rank]\label{prop:min}
At a complex wall point $q=\zeta$, $\rho=-\zeta^r$,
let $n\le5$.  Fix a free cell lattice affording a generic
simple module.  Every constituent of its reduction occurs
at most once.  In particular equality of its labelled
Jantzen sums on two admissible curves implies equality of
its layer multiplicities.
\end{proposition}
\begin{proof}
By the trace argument in Section~\ref{subsec:form}, we
may compute the multiplicities on the ordinary cyclotomic
Specht lattices.  A simple occurring once contributes a
monomial whose degree is its coefficient in the Jantzen sum.

For $e=1$ the algebra is semisimple.  For odd $e>1$ the
cyclotomic orbits are disjoint, so the decomposition numbers
are products of type $A$ decomposition numbers by \cite{DM}.
In size at most five each type $A$ block has weight at most
one since $e\ge3$.  Use \cite[Theorems~4.1 and~4.2]{FWeight}.

For even $e$ choose $m$ with $\zeta^m=-\zeta^r$.  Use the
counts $c_i$ and the weight $w$ of \eqref{eq:blockweight}.
The bound for $w\le3$ is \cite[Theorems~1.1 and~2.7]{FP}.
Suppose first $e\ge4$ and put $M_0=\max_i c_i$.
For $M_0\le1$ the bound $w\le3$ is immediate.  If $M_0=2$
the counts cannot all be two, so the subtracted term of
\eqref{eq:blockweight} is at least one.  If $M_0\ge3$ the
two neighbours of a maximum have sum at most $5-M_0$.
The two corresponding squared differences, after division
by two, contribute at least
$(M_0-(5-M_0)/2)^2$.  In all cases $w\le3$.

For $e=2$ choose $m=0$ or $1$.  The subtracted term is
$(c_0-c_1)^2$.  With $n\le5$ the only cases of weight
greater than three are
\[
 (n,m,c_0)=(4,0,2),\ (4,1,2),\ (5,0,3),\ (5,1,3),\ (5,1,2).
\]
We give the short canonical-basis calculation for these
blocks.  In each row of the table $V$ is bar invariant
and has no negative powers in the standard basis.  The
third column is its single term modulo $z$.  For
$v_\eta=([\eta]V)|_{z=1}$ the last column gives the
common value
\[
                         \sigma=\sum_\eta v_\eta=\sum_\eta v_\eta^2 .
\]

\begin{center}\small\renewcommand\arraystretch{1.02}
\begin{tabular}{@{}clcr@{}}
\toprule
$(n,m,c_0)$ & $V$ & $V\bmod z$ & $\sigma$\\\midrule
$(4,0,2)$&$\pow{0011}$&$(2,2)$&6\\
&$\pow{0110}$&$(31,-)$&8\\
&$\pow{0101}-\pow{0011}$&$(4,-)$&14\\\midrule
$(4,1,2)$&$\pow{0101}$&$(3,1)$&12\\
&$\pow{0110}$&$(2,2)$&9\\
&$\pow{1001}$&$(31,-)$&9\\
&$\pow{1010}$&$(4,-)$&12\\\midrule
$(5,0,3)$&$\pow{00101}$&$(4,1)$&16\\
&$\pow{00110}$&$(3,2)$&14\\
&$\pow{01100}$&$(32,-)$&12\\
&$\pow{01010}-\pow{00110}-\pow{01100}$&$(5,-)$&22\\\midrule
$(5,1,3)$&$\pow{01001}$&$(31,1)$&5\\
&$\pow{01100}$&$(2,3)$&9\\
&$\pow{10100}$&$(41,-)$&12\\
&$\pow{01010}-\pow{01100}$&$(4,1)$&13\\\midrule
$(5,1,2)$&$\pow{01011}$&$(3,2)$&12\\
&$\pow{01110}$&$(2,21)$&5\\
&$\pow{10011}$&$(32,-)$&9\\
&$\pow{10101}-\pow{10011}$&$(5,-)$&13\\\bottomrule
\end{tabular}
\end{center}

For clarity, compute each row by \eqref{eq:wordrule},
dividing at the end of each run.  For the first row one
gets
\[
\begin{aligned}
 \pow{0011}={}&\vv{2,2}+z\vv{21,1}
       +z^2(\vv{11,2}+\vv{2,11})\\
    &{}+z^3\vv{1,21}+z^4\vv{11,11}.
\end{aligned}
\]
This gives $\sigma=6$.  In block $(5,0,3)$ the constant
terms of $\pow{01010}$ are $(5,-),(3,2),(32,-)$.
Removing the latter two by their indicated columns gives
the fourth row of this block.  For the last column one
can set $z=1$ at the outset, count tableaux separately
for each shape, divide by the run factorials, and perform
the indicated subtractions before taking squares.
The other nonzero words with the indicated residue counts
give
\[
\begin{array}{ll}
m=0:&\pow{01001}=\pow{00101},\\
m=1:&\pow{10001}=\pow{01001},\quad\pow{10110}=\pow{01110},\\
&\pow{10010}=\pow{10100}+\pow{01001},\quad
\pow{01101}=\pow{01011}+\pow{01110}.
\end{array}
\]
Thus the rows span the indicated weight spaces.  Their
distinct constant terms identify all canonical columns
by Section~\ref{subsec:small}.  For every integer $v$,
$v^2-v\ge0$ with equality only at $0,1$.  The equality
of the two sums in each row proves that every coefficient
at $z=1$ is zero or one.  Apply Ariki's theorem \cite{Ariki}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(4)]
Theorem~\ref{thm:contactsix} and Proposition~\ref{prop:min}
give existence and minimality for a single generic row.
Corollary~\ref{cor:label6} supplies the chamber labels
and identifies the split lifts.
\end{proof}

\section{Layer multiplicities on a wall cell with two constituents}\label{sec:merged}

In the two rank-six calculations the two-sided support is
a singleton.  We now use both the splitting and the variation
of the forms inside one wall left cell.  We work with the
fixed split lifts of Section~\ref{sec:lattices}, at $n=8$,
$r=4$ and $e=2$.  In particular this section uses the
positive-weight cell hypotheses and the canonical
multiplicity formula of Theorem~\ref{thm:even}.

\begin{theorem}[A common residual simple]\label{thm:merged}
There is a wall left cell $\Ga$ with generic character
$E_\la+E_\nu$, where
\[
   \la=(22,31),\qquad \nu=(2,51).
\]
Write $\cc$ for its two-sided cell.  The reductions of both
summands contain $D_\mu$ for $\mu=(42,2)$.
Suppose all the original contacts are equal to $k\ge1$.
Put $t=\min\{\ord_uY,2k\}$ and $B(z)=z^{k+t}+z^{5k-t}$.
Then the two split lifts have polynomials
\begin{equation}\label{eq:merged}
 \begin{aligned}
 p^\gamma_{M_\Ga,D_\mu}(z)&=z^{2k}+B(z),\\
 p^\gamma_{A_\cc,D_\mu\otimes D_\mu^\circ}(z)
                      &=z^{4k}+B(z)^2+z^{8k}.
 \end{aligned}
\end{equation}
All labelled Jantzen sums of both lifts depend only on $k$
in this family.  When $t=2k$ the left module has a
nonsemisimple layer in degree $3k$, and the two-sided
quotient has one in degree $6k$.
\end{theorem}

\begin{proof}
\emph{The support.}
The symbol \eqref{eq:symbolrows} of $\la$ has rows
$(7,6,3,2,1,0)$ and $(4,1)$.  The entry $1$ is double
and the singles are $0,2,3,4,6,7$.  Pair $4,6$ and fix
the four remaining singles.  The resulting $4$-admissible
involution gives precisely $\la,\nu$ as the two choices
for the short row.  The constructible-character formula of
Section~\ref{subsec:symbol} gives a left cell with the
indicated character.

Each consecutive pair in the list of singles gives another
such link.  Since each generic simple belongs to a unique
two-sided cell, the six possibilities for the short-row
single lie in one two-sided cell.  There are no further
labels by Lemma~\ref{lem:contents}.  Indeed the charged
contents determine the union of the rows with multiplicities
by the threshold count preceding \eqref{eq:rounded}.
If both rows are first padded to admit more partitions,
the extra entries are all double.

\roomfor{6}
The following diagram records the five pairings.  The
numbers at the vertices are the short-row singles.
The heavy edge is $\Ga$.
\begin{center}
\begin{tikzpicture}[x=1.96cm,y=1cm,every node/.style={font=\small}]
 \foreach \j/\a/\b in {0/7/{(1,61)},1/6/{(2,51)},2/4/{(22,31)},3/3/{(221,21)},4/2/{(2211,11)},5/0/{(221111,{-})}}{
   \node[circle,draw,inner sep=1.9pt,minimum size=16pt] (v\j) at (\j,0) {$\a$};
   \node at (\j,-.63) {$\b$};
 }
 \draw (v0)--(v1);
 \draw[line width=1.5pt] (v1)--node[above=1pt] {$\Ga$}(v2);
 \draw (v2)--(v3)--(v4)--(v5);
\end{tikzpicture}
\end{center}

\smallskip
\noindent\emph{A projected form.}
In passing from $d=4$ to the asymptotic chamber the only
extra nonunit factors are at $j=5,7$.  In both cases
\[
             \mathcal C_j(\la)=
             \{-1,0,1,2,j-1,j,j,j+1\}.
\]
The gap at $3$ allows us to apply Lemma~\ref{lem:isolate}.
The reversed transpose is $\xi'=(211,22)$.
Name the boxes of the first and second diagrams in row
order $A,B,C,D$ and $E,F,G,H$, respectively.  For the
word $10100101$ in the Murphy convention the lists are
\[
      AEFBCGHD,\quad AEFCBGHD,\quad AEGBCFHD,\quad AEGCBFHD .
\]
Indeed, $A$ is first, and $H$ has residue zero and must
follow both $F,G$.  It must therefore be seventh, forcing
$F,G$ into positions three and six and $E$ into position
two.  The remaining box of residue one, $D$, comes last.

In lexicographic order in $(\epsilon,\eta)$ the four
projected Murphy vectors come from the reduced products
\[
        g_6^\epsilon(g_4g_3g_2g_5g_4g_3g_6g_7)g_4^\eta,
                   \qquad \epsilon,\eta\in\{0,1\}.
\]
All eight swaps in parentheses are needed to reach the
selected lists.  The two optional swaps still give
$T\otimes T$ in \eqref{eq:unitri}.  Recall $d_q=1+q$,
$\pi_j=\rho-q^j$ and $G=H\otimes U$ from the proof of
Theorem~\ref{thm:contactsix}.  Compared with
\eqref{eq:fournew}, the initial norm has acquired the
factor $d_q q^{-2}\pi_2$ in the notation of
\eqref{eq:newgram}.  The box $D$ passes all four boxes
of the second diagram.  The four additional differences
$2,3,1,2$ give a product of ratios
$q^4\pi_0\pi_4/\pi_2^2$.  Thus the projected Gram matrix
is exactly
\begin{equation}\label{eq:gram8}
                     d_q q^2(\pi_0\pi_4/\pi_2)\,G.
\end{equation}
The scalar has order $k$.  The projected exponents are
$k+t,k+t,5k-t,5k-t$.  The computation of $Y_5+Y_6$ in
\eqref{eq:nil} is unchanged, since the eigenvalues in
positions five and six and the transition matrix are
unchanged.

\smallskip
\noindent\emph{The common simple.}
In the original chamber the word is $01011010$.  With
charge $(3,0)$ one obtains
\begin{equation}\label{eq:F8}
 \begin{aligned}
  \pow{01100110}&=\G_{(42,2)},\\
  \pow{01011010}&=\G_{(6,2)}+\G_{(42,2)}
                             +(z+z^{-1})\G_{(41,21)} .
 \end{aligned}
\end{equation}
Here are the terms in nonpositive degree from
\eqref{eq:wordrule}.  Put
$\mathcal T=\{(4,31),(211,31),(2,51)\}$.
\[
\begin{array}{c|cc}
\toprule
 w&\text{degree }-1&\text{degree }0\\ \midrule
 01100110&\emp&\{(42,2)\}\\
 10110100&\emp&\{(41,21)\}\\
 01011010&\{(41,21)\}&\mathcal T\cup\{(6,2),(42,2)\}\\
 \bottomrule
\end{array}
\]
There are no terms below degree $-1$, and the degree-one
terms of $\pow{10110100}$ are precisely $\mathcal T$, each
once.  Subtract $(z+z^{-1})\pow{10110100}$ from the third
row and apply the bar criterion of Section~\ref{subsec:small}.
This gives \eqref{eq:F8}.  The same recurrence for the
first word gives the following coefficients on the support
of $\cc$.
\begin{equation}\label{eq:sixlabels}
 \begin{array}{c|cccccc}
 \toprule
 \text{Short-row single}&7&6&4&3&2&0\\ \midrule
 \alpha&(1,61)&(2,51)&(22,31)&(221,21)&(2211,11)&(221111,-)\\
 P_{\alpha\mu}&0&z^2&z^2+z^4&0&z^4&0\\
 \bottomrule
 \end{array}
\end{equation}
At $z=1$ the \emph{undivided} word $01011010$ gives twice
the second vector in \eqref{eq:F8}.  Its projector therefore
has rank two on $D_\mu$.  This simple occurs twice in the
reduction of $\Dl_\la$ by \eqref{eq:sixlabels}.  These
copies exhaust the four-dimensional projection, so
\eqref{eq:gram8} gives $p^\gamma_{\la\mu}=B(z)$.

Every other entry of \eqref{eq:sixlabels} has multiplicity
at most one.  Its value on the wall is given by
Theorem~\ref{thm:even}.  Consequently \eqref{eq:one}
replaces $z$ by $z^k$ in each such entry when every
contact is $k$.  Summing over $\la,\nu$ and summing the
squares over all six labels gives \eqref{eq:merged}.
Theorem~\ref{thm:contact} fixes every derivative,
and \eqref{eq:liftedpolys} does so for both split lifts.

If $t=2k$, the entire projection occurs in degree $3k$.
The residual corner module has the same filtration with
two two-dimensional factors obtained on $\gamma_4$.
The nilpotent square in \eqref{eq:nil} rules out
semisimplicity as in Theorem~\ref{thm:contactsix}.
This nonsemisimple layer survives as a direct summand
in the left module.  Its tensor product with its right
twist is a direct summand of the degree-$6k$ layer of
the bimodule.  This proves the last assertion.
\end{proof}

\begin{example}[The two transverse curves]\label{ex:eight}
For the two curves of \eqref{eq:newarcs} one has $k=1$
and $t=1,2$, respectively.  The last line uses the simple
bimodule $D_\mu\otimes D_\mu^\circ$.  All other lines count
$D_\mu$.
\[
\begin{array}{lccc}
\toprule
 &\gamma_4&\gamma_0&\text{derivative at }1\\ \midrule
 \Dl_\la & z^2+z^4&2z^3&6\\
 \Dl_\nu & z^2&z^2&2\\
 M_\Ga &2z^2+z^4&z^2+2z^3&8\\
 A_\cc &2z^4+2z^6+2z^8&z^4+4z^6+z^8&36\\
 \bottomrule
\end{array}
\]
The label $(2211,11)$ contributes $z^8$ to the last
row and is absent from the left cell.  The failure of
semisimplicity occurs within the summand of $\la$.
The two generic labels still give a direct sum over the
whole parameter surface in the chosen split lift.  This example and
Theorem~\ref{thm:merged} prove Theorem~\ref{thm:main}(5).
\end{example}

\section{The axis of zero transposition weight}\label{sec:axis}

We finish with $a=0$, $b>0$. Now $v=1$ identically and
the permutation subalgebra is the group algebra of
$\WW_n$. Let $t_i$ be the sign change in coordinate $i$
and set
\[
  b_i=V-T_{t_i},\qquad K=V+V^{-1},\qquad
  b_{I,\pi}=\Big(\prod_{i\in I} b_i\Big)T_\pi
       \quad(I\subseteq\{1,\ldots,n\},\ \pi\in\WW_n).
\]
By the semidirect-product description in
Section~\ref{sec:pre} these are the dagger basis up to
permutation signs, which do not affect the coordinate
ideals. The $b_i$ commute, $b_i^2=Kb_i$, and the permutations
permute their indices. Hence
\begin{equation}\label{eq:axis}
 b_{I,\pi}b_{J,\sigma}
       =K^{|I\cap\pi J|}b_{I\cup\pi J,\pi\sigma}.
\end{equation}
For a finite group $G$ let $\C[G]$ denote its regular
representation. For $0\le d\le n$ put
$G_d=\WW_d\times\WW_{n-d}\subseteq\WW_n$ and write
$\diag G_d$ for its diagonal copy in $\WW_n\times\WW_n$.

\begin{proposition}\label{prop:axis}
Let $V\in\C[[u]]^\times$ with $K\ne0$ and put
$h=\ord_u K$. The two-sided cells on this axis have
fixed $d=|I|$, and the left cells have fixed $\pi^{-1}I$.
The entire residual left cell occurs in degree $dh$,
and the two-sided cell in degree $2dh$.
If $h>0$ these layers, with the sign-change generators
acting by the scalar $V(0)$, are respectively
\[
 \C[\WW_n],\qquad
 \Ind_{\diag G_d}^{\WW_n\times\WW_n}\one .
\]
Here the two permutation actions on the bimodule use
left multiplication and inverse right multiplication.
In particular all layers are semisimple.
\end{proposition}
\begin{proof}
By \eqref{eq:axis} the support size cannot decrease
under multiplication. At fixed size, left multiplication
preserves $\pi^{-1}I$, and permutations act transitively
on the elements with this value. Right multiplication
preserves $I$ in the same way. This proves the cell
statements. In the quotient of size $d$ the product is
zero unless $I=\pi J$, in which case it is $K^d$ times
the basis element of the composite. Think of $\pi$ as
an arrow from $\pi^{-1}I$ to $I$. Choosing a permutation
from a fixed $d$-set to each $d$-set identifies the
quotient with matrices of size $\binom nd$ over the
group ring of $G_d$, with product multiplied by $K^d$.
A left cell is one column. In the ordinary matrix algebra
the identity detects all entries. In the scaled algebra
the corresponding test on a column is divisibility
after multiplication by $K^d$, and testing the algebra
on both sides uses $K^{2d}$. This proves the degrees.

When $h>0$ each $b_i$ acts by zero after reduction, since
adjoining $i$ either increases size or contributes $K$.
Each column is freely permuted by $\WW_n$. On the full
basis of size $d$ the two permutation actions are
transitive, with stabilizer $\diag G_d$ at the identity
arrow of the fixed set. This gives the displayed modules
and semisimplicity in characteristic zero. If $h=0$ the
closed algebra is split semisimple by
\eqref{eq:semisimple}, since $q=1$ and $\rho\ne1$.
\end{proof}

\begin{example}[Three sign coordinates]\label{ex:axis}
For $n=3$, $V=\ii(1+u)$ and $d=2$ one has $h=1$.
Each left cell has six basis elements in degree two.
The two-sided cell has $3\cdot6=18$ basis elements in
degree four, the index of $\diag G_2$ in
$\WW_3\times\WW_3$. At the origin $a=b=0$ all generators
have weight zero. The basis is the group basis up to
signs, with one cell and unit action, so only degree zero
occurs.
\end{example}

\begin{remark}[Other signs of the weights]
For a class of generators whose weights are to be
negated, invert its parameter and send each new generator
to the negative of the old one, fixing the other class.
This is the sign isomorphism recalled in
Section~\ref{sec:pre}. It respects $*$ and $\dagger$ and
sends $c'_w$ to $c_w$ times the sign of the number of
letters of that class in a reduced word. Thus it transports
the coordinate quotients and both action tests.
For the transposition class one has $q'=q^{-1}$,
$Y'_i=Y_i$, so both component partitions transpose.
For the sign-change class $\rho'=\rho^{-1}$ and
$Y'_i=Y_i/\rho$, so the components interchange.
These identifications follow on the generic Murphy
eigenlines and give the respective coordinate changes
$X\mapsto-X$ and $Y\mapsto-Y$ at the transported centre.
The preceding formulas apply with the transported
parameters and labels.
\end{remark}


\begin{thebibliography}{99}

\bibitem{ArikiSS}
S.~Ariki, On the semi-simplicity of the Hecke algebra of $(\Z/r\Z)\wr\WW_n$, J.~Algebra 169 (1994), 216--225.

\bibitem{Ariki}
S.~Ariki, On the decomposition numbers of the Hecke algebra of $G(m,1,n)$, J.~Math. Kyoto Univ. 36 (1996), 789--808.

\bibitem{AK}
S.~Ariki and K.~Koike, A Hecke algebra of $(\mathbb Z/r\mathbb Z)\wr\mathfrak S_n$ and construction of its irreducible representations, Adv. Math. 106 (1994), 216--243.

\bibitem{BGS}
A.~Beilinson, V.~Ginzburg and W.~Soergel, Koszul duality patterns in representation theory, J.~Amer. Math. Soc. 9 (1996), 473--527.

\bibitem{BonnafeAsym}
C.~Bonnaf\'e, Two-sided cells in type $B$ (asymptotic case), J.~Algebra 304 (2006), 216--236.

\bibitem{BonnafeSemi}
C.~Bonnaf\'e, Semicontinuity properties of Kazhdan--Lusztig cells, New Zealand J.~Math. 39 (2009), 171--192, \href{https://arxiv.org/abs/0808.3522}{arXiv:0808.3522}.

\bibitem{BGIL}
C.~Bonnaf\'e, M.~Geck, L.~Iancu and T.~Lam, On domino insertion and Kazhdan--Lusztig cells in type $B_n$, in Representation Theory of Algebraic Groups and Quantum Groups, Progr. Math. 284, Birkh\"auser, 2010, 33--54.

\bibitem{BI}
C.~Bonnaf\'e and L.~Iancu, Left cells in type $B_n$ with unequal parameters, Represent. Theory 7 (2003), 587--609.

\bibitem{BJ}
C.~Bonnaf\'e and N.~Jacon, Cellular structures on Hecke algebras of type $B$, J.~Algebra 321 (2009), 3089--3111, \href{https://arxiv.org/abs/0712.3662}{arXiv:0712.3662}.

\bibitem{Bowman}
C.~Bowman, The many integral graded cellular bases of Hecke algebras of complex reflection groups,
\href{https://arxiv.org/abs/1702.06579v9}{arXiv:1702.06579v9} (2026).

\bibitem{BK}
J.~Brundan and A.~Kleshchev, Graded decomposition numbers for cyclotomic Hecke algebras,
Adv. Math. 222 (2009), 1883--1942, \href{https://arxiv.org/abs/0901.4450}{arXiv:0901.4450}.

\bibitem{CGG} M. Chlouveraki, I. Gordon and S. Griffeth,
Cell modules and canonical basic sets for Hecke algebras from Cherednik algebras,
Contemp. Math. 562 (2012), 77--89, \href{https://arxiv.org/abs/1104.4070v2}{arXiv:1104.4070v2}.

\bibitem{Ciubotaru}
D.~Ciubotaru, Jantzen filtrations for graded affine Hecke algebras,
preprint (2026), \href{https://arxiv.org/abs/2609.03651v2}{arXiv:2609.03651v2}.

\bibitem{DJMSchur}
R.~Dipper, G.~James and A.~Mathas, Cyclotomic $q$-Schur algebras, Math. Z. 229 (1998), 385--416.

\bibitem{DJM}
R.~Dipper, G.~James and G.~Murphy, Hecke algebras of type $B_n$ at roots of unity, Proc. London Math. Soc. (3) 70 (1995), 505--528.

\bibitem{DM}
R.~Dipper and A.~Mathas, Morita equivalences of Ariki--Koike algebras, Math. Z. 240 (2002), 579--610, \href{https://arxiv.org/abs/math/0004014}{arXiv:math/0004014}.

\bibitem{FTwo}
M.~Fayers, \href{https://doi.org/10.1016/j.jalgebra.2006.05.006}{Weight two blocks of Iwahori--Hecke algebras of type $B$},
J.~Algebra 303 (2006), 154--201.

\bibitem{FWeight}
M.~Fayers, \href{https://webspace.maths.qmul.ac.uk/m.fayers/papers/weight.pdf}{Weights of multipartitions and representations of Ariki--Koike algebras},
Adv. Math. 206 (2006), 112--144.

\bibitem{Fayers}
M.~Fayers, An LLT-type algorithm for computing higher-level canonical bases,
J. Pure Appl. Algebra 214 (2010), 2186--2198,
\href{https://arxiv.org/abs/0908.1749v3}{arXiv:0908.1749v3}.

\bibitem{FP}
M.~Fayers and L.~Putignano,
\href{https://doi.org/10.5802/alco.446}{Decomposition numbers for weight $3$ blocks of Iwahori--Hecke algebras of type $B$},
Algebr. Comb. 8 (2025), 1251--1284.

\bibitem{GarfinkleI}
D.~Garfinkle, On the classification of primitive ideals for complex classical Lie algebras, I, Compositio Math. 75 (1990), 135--169.

\bibitem{GeckMurphy}
M.~Geck, Kazhdan--Lusztig cells and the Murphy basis, Proc. London Math. Soc. (3) 93 (2006),
635--665, \href{https://arxiv.org/abs/math/0504217v2}{arXiv:math/0504217v2}.

\bibitem{GeckRelative}
M.~Geck, Relative Kazhdan--Lusztig cells, Represent. Theory 10 (2006), 481--524.

\bibitem{GeckFiniteCellular}
M.~Geck, Hecke algebras of finite type are cellular, Invent. Math. 169 (2007), 501--517.

\bibitem{GeckLeading}
M.~Geck, Leading coefficients and cellular bases of Hecke algebras, Proc. Edinburgh Math. Soc. 52 (2009), 653--677.

\bibitem{GeckIancu}
M.~Geck and L.~Iancu, Ordering Lusztig's families in type $B_n$,
J.~Algebraic Combin. 38 (2013), 457--489, \href{https://arxiv.org/abs/1205.3762v2}{arXiv:1205.3762v2}.

\bibitem{GIP}
M.~Geck, L.~Iancu and C.~Pallikaros, Specht modules and Kazhdan--Lusztig cells in type $B_n$, J.~Pure Appl. Algebra 212 (2008), 1310--1320.

\bibitem{GeckJacon}
M.~Geck and N.~Jacon, Representations of Hecke Algebras at Roots of Unity, Algebra and Applications 15, Springer, 2011.

\bibitem{GGOR}
V.~Ginzburg, N.~Guay, E.~Opdam and R.~Rouquier, On the category $\mathcal O$ for rational Cherednik algebras, Invent. Math. 154 (2003), 617--651.

\bibitem{GL}
J.~J.~Graham and G.~I.~Lehrer, Cellular algebras, Invent. Math. 123 (1996), 1--34.

\bibitem{HM}
J.~Hu and A.~Mathas, Graded cellular bases for the cyclotomic Khovanov--Lauda--Rouquier
algebras of type $A$, Adv. Math. 225 (2010), 598--642,
\href{https://arxiv.org/abs/0907.2985}{arXiv:0907.2985}.

\bibitem{Jacon}
N.~Jacon, Crystal graphs of irreducible $U_v(\widehat{\mathfrak{sl}}_e)$-modules of level two and Uglov bipartitions, J.~Algebraic Combin. 27 (2008), 143--162, \href{https://arxiv.org/abs/math/0607251}{arXiv:math/0607251}.

\bibitem{JM}
G.~James and A.~Mathas, The Jantzen sum formula for cyclotomic $q$-Schur algebras, Trans. Amer. Math. Soc. 352 (2000), 5381--5404.

\bibitem{Jantzen}
J.~C.~Jantzen, \href{https://doi.org/10.1007/BFb0069521}{Moduln mit einem h\"ochsten Gewicht},
Lecture Notes in Math. 750, Springer, Berlin, 1979.

\bibitem{KL}
D.~Kazhdan and G.~Lusztig, Representations of Coxeter groups and Hecke algebras, Invent. Math. 53 (1979), 165--184.

\bibitem{KN}
M.~K\"unzer and G.~Nebe, Elementary divisors of Gram matrices of certain Specht modules,
Comm. Algebra 31 (2003), 3377--3427, \href{https://arxiv.org/abs/math/0203129v3}{arXiv:math/0203129v3}.

\bibitem{LLT}
A.~Lascoux, B.~Leclerc and J.-Y.~Thibon, Hecke algebras at roots of unity and crystal bases of quantum affine algebras, Comm. Math. Phys. 181 (1996), 205--263.

\bibitem{LM}
B.~Leclerc and H.~Miyachi, Constructible characters and canonical bases,
J.~Algebra 277 (2004), 298--317, \href{https://arxiv.org/abs/math/0303385}{arXiv:math/0303385}.

\bibitem{LusztigBook}
G.~Lusztig, Hecke Algebras with Unequal Parameters, CRM Monograph Series 18, American Mathematical Society, 2003. Revised edition (2014), \href{https://arxiv.org/abs/math/0208154v2}{arXiv:math/0208154v2}.

\bibitem{MZ}
E.~Marberg and Y.~Zhang, Gelfand $W$-graphs for classical Weyl groups,
J.~Algebra 609 (2022), 292--336, \href{https://arxiv.org/abs/2012.13868v2}{arXiv:2012.13868v2}.

\bibitem{MathasUnits}
A.~Mathas, Matrix units and generic degrees for the Ariki--Koike algebras, J.~Algebra 281 (2004), 695--730, \href{https://arxiv.org/abs/math/0108164}{arXiv:math/0108164}.

\bibitem{MathasSeminormal}
A.~Mathas, Seminormal forms and Gram determinants for cellular algebras, with an appendix by M.~Soriano, J.~Reine Angew. Math. 619 (2008), 141--173, \href{https://arxiv.org/abs/math/0604108v4}{arXiv:math/0604108v4}.

\bibitem{Mathas}
A.~Mathas, Positive Jantzen sum formulas for cyclotomic Hecke algebras, Math. Z. 301 (2022), 2617--2658, \href{https://arxiv.org/abs/2106.15486v2}{arXiv:2106.15486v2}.

\bibitem{PietrahoConstruct}
T.~Pietraho, Cells and constructible representations in type $B$, New York J.~Math. 14 (2008), 411--430.

\bibitem{PietrahoRelation}
T.~Pietraho, A relation for domino Robinson--Schensted algorithms, Ann. Comb. 13 (2010), 519--532, \href{https://arxiv.org/abs/math/0603654}{arXiv:math/0603654}.

\bibitem{PietrahoModules}
T.~Pietraho, Module structure of cells in unequal-parameter Hecke algebras, Nagoya Math. J. 198 (2010), 23--45.

\bibitem{Rouquier}
R.~Rouquier, $q$-Schur algebras and complex reflection groups, Mosc. Math. J. 8 (2008), 119--158, 184.

\bibitem{RSVV}
R.~Rouquier, P.~Shan, M.~Varagnolo and E.~Vasserot, Categorizations and cyclotomic rational double affine Hecke algebras, Invent. Math. 204 (2016), 671--786, \href{https://arxiv.org/abs/1305.4456v2}{arXiv:1305.4456v2}.

\bibitem{Shan}
P.~Shan, Graded decomposition matrices of $v$-Schur algebras via Jantzen filtration, Represent. Theory 16 (2012), 212--269, \href{https://arxiv.org/abs/1006.1545}{arXiv:1006.1545}.

\bibitem{SVV}
P.~Shan, M.~Varagnolo and E.~Vasserot, Koszul duality of affine Kac--Moody algebras and cyclotomic rational double affine Hecke algebras, Adv. Math. 262 (2014), 370--435.

\bibitem{Stacks}
The Stacks Project Authors, The Stacks Project, \href{https://stacks.math.columbia.edu/tag/0AG0}{Tag 0AG0} and \href{https://stacks.math.columbia.edu/tag/0AHH}{Tag 0AHH}.

\bibitem{Suzuki}
T.~Suzuki, Rogawski's conjecture on the Jantzen filtration for
the degenerate affine Hecke algebra of type $A$,
Represent. Theory 2 (1998), 393--409,
\href{https://arxiv.org/abs/math/9805035}{arXiv:math/9805035}.

\bibitem{TangDomino}
Q.~Tang, Domino insertion and cells in type $B$, Hexagon preprint \href{https://hexagonmath.org/2611.00405v1}{2611.00405v1} (2026).

\bibitem{TangP}
Q.~Tang, Lusztig's conjectures for $B_n$, $\widetilde B_n$, and $\widetilde C_n$, Hexagon preprint \href{https://hexagonmath.org/2611.00205v3}{2611.00205v3} (2026).

\bibitem{Uglov}
D.~Uglov, Canonical bases of higher-level $q$-deformed Fock spaces and Kazhdan--Lusztig polynomials, in Physical Combinatorics, Progr. Math. 191, Birkh\"auser, 2000, 249--299, \href{https://arxiv.org/abs/math/9905196v1}{arXiv:math/9905196v1}.

\bibitem{WadaJantzen}
K.~Wada, On decomposition numbers with Jantzen filtration of cyclotomic $q$-Schur algebras, Represent. Theory 14 (2010), 417--434, \href{https://arxiv.org/abs/0707.1753v1}{arXiv:0707.1753v1}.

\bibitem{Williamson}
G.~Williamson, Local Hodge theory of Soergel bimodules, Acta Math. 217 (2016), 341--404, \href{https://arxiv.org/abs/1410.2028}{arXiv:1410.2028}.

\bibitem{Yvonne}
X.~Yvonne, A conjecture for $q$-decomposition matrices of cyclotomic $v$-Schur algebras, J.~Algebra 304 (2006), 419--456, \href{https://arxiv.org/abs/math/0505379v3}{arXiv:math/0505379v3}.

\bibitem{YvonneStable}
X.~Yvonne, Canonical bases of higher-level $q$-deformed Fock
spaces, J. Algebraic Combin. 26 (2007), 383--414,
\href{https://arxiv.org/abs/math/0606212}{arXiv:math/0606212}.

\bibitem{ZRows}
Y.~Zhang, Levi restriction and cells in the Gelfand $S_n$-graphs,
\href{https://arxiv.org/abs/2503.21215v8}{arXiv:2503.21215v8} (2026).

\bibitem{ZDomino}
Y.~Zhang, Domino insertion and Kazhdan--Lusztig molecules in types $B$ and $D$,
Hexagon preprint \href{https://hexagonmath.org/2612.03884v2}{2612.03884v2} (2026).

\bibitem{ZOrder}
Y.~Zhang, The Kazhdan--Lusztig order, recursive induction and alternating paths,
Hexagon preprint \href{https://hexagonmath.org/2612.03881v2}{2612.03881v2} (2026).

\bibitem{ZS}
Y.~Zhang, Integral and Hecke-algebra semicontinuity of Kazhdan--Lusztig cells in type $B$, Hexagon preprint \href{https://hexagonmath.org/2612.03882v2}{2612.03882v2} (2026).

\bibitem{ZJ}
Y.~Zhang, Jantzen filtrations and canonical bases in type $B$, Hexagon preprint \href{https://hexagonmath.org/2612.03878v2}{2612.03878v2} (2026).

\bibitem{ZJfull}
Y.~Zhang, Jantzen filtrations and canonical bases in type $B$,
revised manuscript (2026), Theorems~1.1 and~8.8 and Lemma~8.6.

\end{thebibliography}
\end{document}